%% file: paper.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.12in,vmargin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,tabularx,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[round,authoryear]{natbib}
\usepackage{url,needspace}
\definecolor{ink}{RGB}{24,62,99}
\definecolor{pine}{RGB}{0,96,86}
\usepackage[colorlinks,linkcolor=ink,citecolor=pine,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Identification with Continuous Latent Variables: Generic Failure and Recovery through Repeated Measurements},pdfauthor={Xuyang Peng}}
\setlist{itemsep=.22em,topsep=.45em,leftmargin=*}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Law}{\mathcal L}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Gr}{Gram}
\DeclareMathOperator{\Var}{Var}

\title{\bfseries Identification with Continuous Latent Variables\\[.3em]
  \large Generic Failure and Recovery through Repeated Measurements}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Three conditionally independent measurements can have the same joint law under different strictly increasing latent regressions, even with a known continuous prior, mean calibration and completeness in both directions. We construct a counterexample to Theorem~1 of Hu and Schennach (2008). The observable quotient in its proof has no closed extension. In spaces of entire and smooth models, local nonidentification is generic in the sense of Baire category. With a uniform prior and a binary outcome, a typical model admits a comeager set of nearby responses preserving two moments. The responses identified for every complete proxy pair are exactly the affine curves in the entire class and the fractional linear curves in the smooth class. Under two-proxy completeness, the joint law of a hypothetical repeat indexes all solutions. For ordered continuous measurements and atomless full-support populations, two auxiliary readings per person guarantee identification throughout the class exactly when the main latent law has a square-integrable density relative to the auxiliary law. Otherwise three suffice. If the second proxy allows approximation in every $C^r$ norm, the sharp criterion allows polynomial weighting. With a uniform main prior, a pair restores identification on one comeager set for all auxiliary densities proportional to $|t|^\alpha$, $\alpha\ge0$, even without nontrivial exact bridges. We give strongly consistent estimators and study six applications.
\end{abstract}
\begingroup
\makeatletter
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0em}{1.85em}{#1}{#2}}
\makeatother
\setlength{\parskip}{1.5pt}
\tableofcontents
\endgroup
\clearpage
\input{introduction}
\input{counterexample}
\input{targets}
\input{generic}
\input{reconstruction}
\input{repeats}
\input{implications}
\clearpage
\appendix
\part*{Technical appendix}
\input{finite}
\input{category}
\input{design}
\clearpage
\part*{Applications appendix}
\input{applications}
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\small
\setlength{\bibsep}{.5\baselineskip}
\bibliographystyle{plainnat}
\bibliography{references,applications}
\end{document}

%% file: introduction.tex
\section{Introduction}

Suppose we have three measurements of a continuous characteristic. The first reports its value correctly on average. The second is an instrument. The third is a binary outcome whose success probability increases strictly with the characteristic. All three are independent given the characteristic. Each of the first two instruments is so informative that, were its measurement law known, one could recover an arbitrary mixing distribution from a single marginal. Does their joint distribution identify the response curve when the measurement laws are unknown?

The answer is negative, even when the distribution of the characteristic is given. Two strictly increasing response curves, different almost everywhere, can generate exactly the same observations with positive analytic measurement densities. This contradicts the uniqueness conclusions of \citet[Theorem~1]{HS2008}, including the formulation conditional on the instrument. We show further that, in two natural spaces of smooth kernels, a generic model admits a continuum of different responses in every neighborhood. For example, even if one knows the response is quadratic, the data may leave the curvature undetermined. A repeated reading of the calibrated instrument changes the identification problem. We determine the minimum number of readings needed in a second population.

\subsection{The missing information}

Write $T$ for a standardized latent variable and $q(T)$ for the success probability. If $f(X)$ and $b(Z)$ are tests of the first two measurements, put $a_f(T)=\EE[f(X)\mid T]$ and $c_b(T)=\EE[b(Z)\mid T]$. The observations tell us
\[
   \EE[f(X)b(Z)]=\ip{a_f}{c_b},\qquad
   \EE[f(X)Y b(Z)]=\ip{a_f}{q c_b}.
\]
Both families can be dense in the latent $L^2$ space. Yet the pairings between them leave open the inner products $\ip{a_f}{a_g}$ within the first family. They also leave open what happens when multiplication by $q$ is applied twice. An independent repetition $X'$ of the same measurement, conditional on $T$, supplies precisely $\ip{a_f}{a_g}=\EE[f(X)g(X')]$.

This distinction is easy to miss in a finite-dimensional analogy. For a finite mixing law, linear independence of the conditional measures in three groups gives identification up to labels \citep[Theorem~8]{AMR2009}. Kernel methods can use second moments to normalize a finite collection of components before a third-order decomposition \citep[Sections~4--5]{Song2014}. In the continuous model the inverse that aligns two families may be defined on a dense range only. Theorem~\ref{thm:graph} exhibits a stronger failure than an unbounded inverse. Two sequences of inputs to the observable quotient approach the same limit while the output limits have different integrals. The gap is exactly the difference between the two latent second moments $\EE[q(T)^2]$. Thus the quotient has no closed extension. Corollary~\ref{cor:graph} shows that generically the graph is dense in the entire product space in both directions. Even for a fixed response identified at every kernel pair, the quotient is generically nonclosable. The one equation that survives in the closure of the forward graph then identifies the curve.

The counterexample works by building two polynomial bases for each representation. Every time a new row is introduced, only finitely many pairings with old columns have to be matched, and conversely for a new column. The order in which the two representations lead the construction ensures that both retain completeness. Small common coefficients then encode the lists in strictly positive
densities without losing uniqueness of the coefficients of infinite
expansions. Matching the arrays proves equality of the two observable
laws. The graph calculation separately explains why the spectral
argument fails. Section~\ref{sec:generic} gives an identified response
for which a vertical graph limit also has nonzero integral.

\subsection{What can still be learned?}

Table~\ref{tab:scope} organizes the results by what is fixed in the
comparison. A claim about the whole model class and a claim about a
particular observed law use different comparisons.

\begin{table}[htbp]
\caption{What is held fixed in the identification results}\label{tab:scope}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}p{.21\linewidth}p{.30\linewidth}X@{}}
\toprule
Question & Fixed objects & Scope of the conclusion\\
\midrule
Universal functionals\newline Corollary~\ref{cor:targets}
& A class of calibrated binary models with specified injectivities.
& In the HS class, equal values of three moments link targets via an intermediate target. With two complete proxies the relation spaces must also agree.\\
Local alternatives\newline Theorems~\ref{thm:generic} and~\ref{thm:fixed}
& The entire observable law, calibration and, in the basic case, the uniform prior.
& Take category over models, or over proxy pairs for a fixed response. The latter comparison has exceptions for affine or fractional linear responses.\\
Auxiliary design\newline Theorems~\ref{thm:design} and~\ref{thm:polycoverage}
& Two atomless full-support priors and a class of ordered complete kernels.
& The guarantee is over the whole class. The threshold changes when the second proxy also approximates derivatives.\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Across the class.}
In the calibrated binary interval model with the injectivities printed in HS, every universally identified functional of the latent law and the response factors through three numbers, $\EE[X],\EE[Y],\EE[XY]$. The proof gives a finite-dimensional criterion for a collection of targets to admit one common observed law. Requiring the two latent-to-proxy operators to be injective, as in \citet[Theorem~8]{Schennach2021}, adds one observable space of linear relations.

\paragraph{At a typical model.}
Fix the uniform latent law. A nearby response must preserve two moments. For a generic model a comeager set of nearby curves satisfying these two restrictions actually occurs at the same observed law. This remains true with strict likelihood ratio order, with completeness in both directions, and after fixing any finite collection of repeat moments. The result is local even in the topology of uniform convergence on complex compact sets for entire kernels. We also prove it in the smooth topology. The key step is a simultaneous approximation theorem for data and targets, followed by an exact realization argument in complete metric spaces. A separate counterexample permits arbitrarily many distinct complete instruments and a continuous response that itself defines a complete measurement.

The statistical consequences distinguish density from category. Models with unique solutions are dense, and no test can consistently decide uniqueness at every model. Our testing argument uses closeness in total variation as in \citet{CSS2013}, who study identification in models with endogeneity. The category result uses equality at one observed law. For any fixed estimator the class where it consistently recovers the response is meager.

\paragraph{For a fixed curve.}
Holding the true response fixed before taking category over the proxy kernels gives an exact division. With complete proxies, the responses identified for every kernel pair are exactly the affine functions in the entire class and the fractional linear functions in the smooth class. Each remaining admissible response has local alternatives for a generic kernel pair. Even prior knowledge of a quadratic specification can leave its curvature undetermined.

\subsection{How can identification be restored?}

We give observable conditions under which conditional moment equations can be iterated, and a second reconstruction based on regularization. We then parameterize all solutions by the inner products of a hypothetical repeat and appropriate response-weighted forms. When both proxies are complete, only the repeat law is free. In particular, distinct solutions must have repeat quadratic forms that are incomparable up to constant factors.

For actual repeats the latent distribution may change across samples. In the ordered interval model two auxiliary readings per person give a class-wide guarantee precisely when the main latent law has a square-integrable density relative to the auxiliary one. Three suffice even across mutually singular full-support populations. The lower bounds permit known priors. With unknown priors the main proxy marginal and the auxiliary pair law together reveal whether the density ratio is square integrable, yet no test of this dichotomy is consistent at every model. A random subsample of diverging size can supply the third reading, even if its share tends to zero.

The same models that exhibit generic failure also show how much one pair can add. Let the main population be uniform and the auxiliary density proportional to $|t|^\alpha$. The class-wide two-reading guarantee ends at $\alpha=1$. Yet on one comeager set of models in each topology, the main law alone admits local alternatives and the pair restores full identification for \emph{every} finite $\alpha\ge0$. The estimator works without knowing $\alpha$. Theorem~\ref{thm:polycoverage} gives a sharp threshold for the smooth subclass behind this result.

The key is to approximate a conditional moment equation in the norm supplied by the pair. The two sides can have infinite dual norm separately while the error tends to zero. Generically no nontrivial exact equation is available. For estimation we reverse the approximation and control the norms of the fitted tests directly. Section~\ref{sec:transfer} gives another use of cancellation. Centering the response can recover a hypothetical pair of the other proxy in a new population.

The quantifiers differ from rigidity of an exchangeable sequence. \citet[Theorem~1.9 and Remark~1.11]{Newman2026} considers repeated draws from one random probability law, with completeness imposed on a reference representation. The example comparing a two-point Bernoulli mixing law with a diffuse competitor matches three moments. The diffuse representation there lacks completeness. Here the negative results allow distinct instruments and impose completeness on both representations. The three-reading population step for an actual repeated kernel also follows from \citet[Lemma~2.2 and the discussion preceding it]{Newman2026}. The isometry obtained from the pair is onto when both representations are complete on their latent spaces. The compression identity from the triple then gives intertwining. The issue in our auxiliary design is when a pair from a different population suffices, why it can fail, and how to construct consistent estimators in both regimes.

Sections~\ref{sec:failure}--\ref{sec:generic} establish the failure and its extent. Sections~\ref{sec:repair} and~\ref{sec:design} give the reconstruction and design results. Section~\ref{sec:applications} highlights two implications. In a factor model the fourth moment of the factor can change under identical observations. In a stationary dynamic model the transition can change even if every finite observation window is known. The technical appendix contains the longer constructions and estimation proofs. The applications appendix checks each model against its own assumptions.

%% file: counterexample.tex
\section{Three measurements and two regressions}\label{sec:failure}

Write $U$ for the true value, $X$ for its calibrated measurement, $Z$ for a proxy, and $Y$ for a response. We observe the law of $(X,Y,Z)$. The three are independent conditional on $U$. We identify laws up to null sets. In particular, identifying a response means that all admissible representations give the same conditional response at the calibrated latent value, almost surely.

\subsection{The claim under examination}

For two variables $V,W$ with conditional densities let
\[
 (L_{V\mid W}h)(v)=\int f_{V\mid W}(v\mid w)h(w)\,dw .
\]
Integrals use the indicated reference measures. In the notation of \citet[Assumptions 1--5, Theorem 1]{HS2008}, abbreviated HS, the latent variable is $x^*$. The assumptions require bounded joint, marginal and conditional densities, conditional independence as above, injectivity of $L_{X\mid U}$ and $L_{Z\mid X}$, separation of latent points by the response densities, and a known functional of $f_{X\mid U}(\cdot\mid u)$ equal to $u$. The injectivity may be imposed on $L^1$ or on its bounded elements. For a binary outcome strict monotonicity of the success probability gives separation. We take the functional to be the mean.

The two uniqueness claims concern the representations
\begin{align}
 f_{YX\mid Z}(y,x\mid z)
   &=\int f_{Y\mid U}(y\mid u) f_{X\mid U}(x\mid u) f_{U\mid Z}(u\mid z)\,du ,
       \label{eq:HSconditional}\\
 f_{YXZ}(y,x,z)
   &=\int f_{YU}(y,u)f_{X\mid U}(x\mid u)f_{Z\mid U}(z\mid u)\,du .
       \label{eq:HSjoint}
\end{align}
Table~\ref{tab:complete} distinguishes the two pairs of injectivity conditions. Each version requires the calibrated proxy to distinguish latent mixtures. The second operator tests a different input in the two versions. The distinction affects which response curves are identified in Section~\ref{sec:targets}. Our counterexample satisfies both pairs.

\begin{table}[htbp]
\caption{Injectivity assumptions for the three-measurement problem}\label{tab:complete}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
Formulation & Required injectivities & Second input\\
\midrule
HS, Assumption~3 & $L_{X\mid U},\ L_{Z\mid X}$ & Measured $X$\\
\citet[Section 3.5.2, Theorem~8]{Schennach2021} &
$L_{X\mid U},\ L_{Z\mid U}$ & Latent $U$\\
\bottomrule
\end{tabularx}
\par\smallskip
\begin{minipage}{\linewidth}
\footnotesize
HS discuss the second formulation after Assumption~3.
\citet[Theorem~8, footnote~2]{Schennach2021} treats the formulations
as equivalent. The example in Section~\ref{sec:distinction} has both
latent-to-proxy injectivities but $\EE[P_2(X)\mid Z]=0$ for a nonzero
test, so the second row can hold without the first.
\end{minipage}
\end{table}

Let $I=[-1,1]$, let $\mu$ be uniform probability on $I$, and set $\delta=1/12$. Write $U=\delta T$. We take $X,Z,T$ in $I$ and write their densities relative to $\mu$. In particular $F(x,t)$ and $G(z,t)$ are the densities of $X$ and $Z$ given $T=t$. A binary $Y$ has success probability $q(t)$ given $T=t$. Calibration reads
\begin{equation}\label{eq:cal}
                  \int xF(x,t)\,d\mu(x)=\delta t .
\end{equation}
The supports of $U$ and $X$ differ, as permitted in HS. Using Lebesgue densities on the respective intervals changes coordinates and normalization constants only.

\begin{theorem}[Failure of uniqueness]\label{thm:counter}
With $T\sim\mu$ there exist two such models, $s=1,2$, with
\begin{equation}\label{eq:responses}
 q_1(t)=\tfrac12+e^t/16,\qquad
 q_2(t)=q_1(t)+(t^2-1/3)/256 .
\end{equation}
All joint densities extend analytically in the continuous coordinates and are bounded above and away from zero on their supports. For every distinct ordered pair $V,W$ among $X,U,Z$, $L_{V\mid W}$ is injective on $L^1$. The two observable laws coincide pointwise, including the conditional laws in \eqref{eq:HSconditional}. Both responses are strictly increasing and differ except at two points. One may require $\|G_s-1\|_\infty\le 1/16$. There is also an example with a continuous response and different strictly increasing conditional means.
\end{theorem}

The construction separates two tasks. We first impose exact equalities between infinite arrays of integrals. We then choose the sizes of the terms representing each array in a density. The first task ensures observational equivalence. The second ensures positivity and injectivity, including in the reverse direction.

\subsection{Matching two arrays}

For a probability $\nu$ on $I$ write $\ip{f}{g}_\nu=\int fg\,d\nu$ for real functions. The responses in \eqref{eq:responses} take values strictly between zero and one. Their derivatives are at least $1/(16e)-1/128$. They have identical integrals against $1,t$. Neither agrees with a rational function on any open interval, since a polynomial relation $A+Bq_s=0$ would continue to the entire real line and exponential growth would force $B=0$.

\begin{lemma}[Matched bases]\label{lem:paired}
There are algebraic bases $(f_{i,s})_{i\ge0}$ and $(g_{j,s})_{j\ge0}$ of $\R[t]$ for each $s$, with
$f_{0,s}=g_{0,s}=1$ and $f_{1,s}=t$, for which
\begin{equation}\label{eq:pair}
     \int f_{i,1}g_{j,1}q_1^l\,d\mu
      =\int f_{i,2}g_{j,2}q_2^l\,d\mu
           \qquad(i,j\ge0,\ l=0,1).
\end{equation}
\end{lemma}
\begin{proof}
For independent polynomials $p_1,\ldots,p_k$ the functions $p_j,q_s p_j$ are jointly independent by nonrationality. Hence the map on polynomials
\[
 h\longmapsto \left(\int hp_j q_s^l\,d\mu\right)_{j\le k,\ l=0,1}
\]
is onto $\R^{2k}$. A nonzero linear functional annihilating the image would give a nontrivial continuous combination orthogonal to every polynomial, contradicting uniform polynomial approximation. The kernel has infinite dimension.

The prescribed initial lists match. Given matched finite lists, extend the first $f$ list by its lowest missing monomial, meaning the first monomial outside its span. Its integrals against all old $g_{j,1},q_1g_{j,1}$ specify a vector. Solve for a polynomial with this vector against the second list $g_{j,2},q_2g_{j,2}$. The solution space has infinite affine dimension, so one can avoid the span of the second $f$ list. Append this solution to that list. All previous entries remain fixed.

Cycle through the four choices of the side to extend and the model that goes first. Each list gets infinitely many opportunities to insert its first missing monomial. Every finite rectangular entry is settled when the later of its indices is inserted. This gives the two bases on each side.
\end{proof}

\subsection{Encoding the arrays in densities}

Let $P_i$ denote the Legendre polynomial of degree $i$ with $P_i(1)=1$. Thus $\|P_i\|_{\infty,I}=1$ and $\int P_i^2\,d\mu=1/(2i+1)$. We give the elementary bound that will also be used for more general lists.

\begin{lemma}[Control of the tail]\label{lem:tail}
For each of finitely many models let $(h_{i,s})$ be a linearly independent list of continuous real functions on $I$. Suppose a nonempty finite initial segment of coefficients $a_i>0$ has been fixed. The remaining $a_i>0$ can be chosen in common so that
\[
       K_s(v,t)=\sum_{i\ge0}a_iP_i(v)h_{i,s}(t)
\]
converges uniformly and integration against $K_s$ separates finite signed measures in the $v$ variable. In the $t$ variable it separates measures whenever the span of the $h_{i,s}$ is uniformly dense in $C(I)$. For entire lists the sum can be made entire, with the free part arbitrarily small on any prescribed compact set.
\end{lemma}
\begin{proof}
Take nondecreasing finite $D_n\ge1$ valid for all models such that
\[
     \max_{i\le n}|c_i|
       \le D_n\left\|\sum_{i=0}^n c_i h_{i,s}\right\|_{\infty,I}.
\]
These are norms of coordinate functionals on finite-dimensional spaces. For each free index $i\ge1$ require
\begin{equation}\label{eq:damping}
        a_i\max_s\|h_{i,s}\|_{\infty,I}\le 2^{-i-4}/D_{i-1}.
\end{equation}
Also bound the corresponding entire term by an arbitrarily small summable sequence on polydiscs of radii tending to infinity. If a measure $\xi$ on the $v$ interval annihilates the kernel, let $b_i=\int P_i\,d\xi$. For $n$ past the fixed segment,
\[
 \max_{i\le n}|a_i b_i|
 \le D_n\left\|\sum_{i>n}a_i b_i h_{i,s}\right\|_{\infty,I}
 \le \|\xi\|_{\rm TV}\sum_{i>n}2^{-i-4}.
\]
Sending $n$ to infinity at fixed $i$ gives $b_i=0$. Thus $\xi=0$. In the other direction, orthogonality extracts each integral against $h_{i,s}$. The density assertion follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counter}]
Apply Lemma~\ref{lem:tail} separately to the two families in Lemma~\ref{lem:paired}, with coefficients $a_i$ for $F_s$ and $b_j$ for $G_s$. Use $a_0=b_0=1$ and $a_1=3\delta$. All free terms on each side have total uniform norm at most $1/16$. This yields strictly positive densities since the extra fixed term in $F_s$ is $3\delta xt$. Orthogonality gives normalization and \eqref{eq:cal}.

The joint subdensity at $Y=1$ and the marginal density of $(X,Z)$ are
\begin{equation}\label{eq:subdens}
 \int F_s(x,t)G_s(z,t)q_s(t)^l\,d\mu(t),\qquad l=1,0,
\end{equation}
respectively. Expanding both series gives products of the same coefficients and the same integrals \eqref{eq:pair} in the two models. Absolute uniform convergence justifies all integrations. Subtraction gives equality at $Y=0$, and division by the positive $Z$ marginal gives the conditional version.

Lemma~\ref{lem:tail} proves injectivity for the two kernels and their transposes. Bayes' rule introduces only multiplications by densities or reciprocals bounded above and away from zero. Between $X$ and $Z$ the operators are compositions through $T$. This proves all six injectivities. All marginal and conditional density bounds follow from the joint bounds on the compact product. Thus the assumptions hold in the two versions of the claim, even with the larger input space $L^1$. Mean calibration fixes the labels. The difference in \eqref{eq:responses} persists on a set of full measure, addressing the null-set convention in HS, footnote~4.

For a continuous outcome take the conditional density $1+(2q_s(t)-1)y$ relative to $\mu(dy)$. Its mean is $(2q_s(t)-1)/3$. The observable density is a linear combination of the same two integrals. This also exhibits the problem for the conditional-mean formulation of HS, p.~203.
\end{proof}

\subsection{Where the spectral argument fails}\label{sec:quotient}

Fix $Y=1$. For this subsection use density operators in the normalized coordinates. Put $A_s=L_{X\mid T,s}$, $R_s=L_{T\mid Z,s}$ and let $M_q$ denote multiplication by $q$. The observable operators are
\[
        C=A_sR_s,\qquad D=A_s M_{q_s}R_s .
\]
Their kernels are the conditional density of $X$ and the corresponding subdensity at $Y=1$ given $Z$. Since $A_s$ is injective, $\ker C\subset\ker D$, so there is a well-defined operator
\begin{equation}\label{eq:quot}
     S(Cb)=Db,\qquad S=(A_s M_{q_s} A_s^{-1})|_{\ran C}.
\end{equation}
This is the range identity at HS (9) and (17). Injectivity of the reverse operator $L_{Z\mid X}$ gives density of the range in $L^1$ under the bounds in our example. Indeed, if a bounded $a$ annihilates the range, $L_{Z\mid X}(a f_X)=0$ by Bayes' rule. The additional assertion after (17) on p.~210 extends the operator to the whole space. A bounded extension would require $\|Db\|_1\le K\|Cb\|_1$. Boundedness of $q_s$, used on p.~211, controls the output by a multiple of $\|R_sb\|_1$. The intervening smoothing by $A_s$ matters.

\paragraph{Three operator questions.}
Boundedness would control all output norms by the input norm. Closability requires only that a sequence of inputs tending to zero cannot have outputs tending to a nonzero limit. For instance, the diagonal operator $a_n\mapsto n a_n$ on its maximal domain in $\ell^2$ is closed and unbounded. Existence of eigenvectors is a separate issue. Even bounded multiplication by $t$ on $L^2(\mu)$ has no eigenvectors, since its level sets are null.

\begin{theorem}[Nonclosability]\label{thm:graph}
In Theorem~\ref{thm:counter}, the closure of the graph in \eqref{eq:quot} contains $(0,v)$ with $\int v\,d\mu\ne0$. In particular $S$ has no closed extension. The same holds in the opposite direction and in $L^2$.
\end{theorem}
\begin{proof}
$\ran R_s$ contains all polynomials. Applying $R_s$ to $P_j$ times the marginal density of $Z$ returns a nonzero multiple of $g_{j,s}$. Choose bounded $b_{s,n}$ with $R_s b_{s,n}\to q_s$ uniformly. Then
\[
       (Cb_{s,n},Db_{s,n})\longrightarrow
              (A_s q_s,A_s q_s^2).
\]
Both limiting first coordinates equal $D f_Z$, because $R_s f_Z=1$. The integrals of the second coordinates differ. With $p(t)=t^2-1/3$, integration by parts gives
$\int e^t p(t)\,d\mu(t)=(e-7/e)/3$ and $\int p^2\,d\mu=4/45$. Since $e^2>7$,
\[
 \int(q_2^2-q_1^2)\,d\mu
 =\frac{e-7/e}{6144}+\frac{4}{45\cdot256^2}
 \simeq 2.46515\times10^{-5}>0 .
\]
Subtract the two graph sequences. The other direction uses the $f$ bases.
\end{proof}

There are two further domain checks. The column $F_s(\cdot,t_0)$ belongs to $L^1$, but membership in $\ran A_s$ would give an absolutely continuous measure with the same polynomial integrals as the point mass at $t_0$. Thus $A_s^{-1}$ does not act on the column. Indeed $S$ has no nonzero eigenvector on its specified domain, since $S(Cb)=\lambda Cb$ implies $(q_s-\lambda)R_sb=0$ and all level sets are null. This addresses HS, footnote~6.

For $\Lambda=\{q_s(t_0)\}$, conjugating multiplication by $\ind_{\{q_s\in\Lambda\}}$ gives zero, whereas the column span in HS (19) contains $F_s(\cdot,t_0)$. Even for a band with latent preimage $[-1,a]$, $-1<a<1$, the conjugated projection on $\ran A_s$ has no bounded extension $P$ to $L^1$. Otherwise $A_s^*P^*1$ would equal $\ind_{[-1,a]}$ almost everywhere, although the former is continuous. Thus a uniqueness argument based on bounded spectral projections lacks the requisite projections here.

\paragraph{Full real-line supports.}
The same example addresses the single-hidden-variable specialization of \citet[Lemma~1 and Theorem~1]{Guo2026}. Their Appendix~A invokes the proof of HS Theorem~1. Take
\[
 H=\operatorname{arctanh} T,\qquad
 (W_1,W_2,W_3)=(\operatorname{arctanh} X,\operatorname{arctanh} Z,Y).
\]
The continuous variables have support $\R$ and the Jacobian factors in the new joint density are bounded. Values at the original endpoints are immaterial. There are no other variables, so Assumptions~2--4 reduce to conditional independence. The two completeness requirements of Assumption~5 are invariant under these Borel changes of coordinates, and Assumption~6 follows from strict monotonicity. For their Assumption~7, normalize the slice at $H=h$ to a probability and return $\operatorname{arctanh}(\EE[\tanh W_1\mid H=h]/\delta)=h$. The discrepancy in $\int q_s^2\,d\mu$ in Theorem~\ref{thm:graph} even rules out equivalence by a permutation of hidden labels, since the second moment of the conditional success probability is invariant under relabeling.

\subsection{Additional measurements}\label{sec:more}

The failure persists when every reading is itself informative enough to distinguish arbitrary mixtures. We say that a kernel is \emph{complete in both directions} on a compact interval if integration in either variable separates all finite signed measures in that variable. With positive continuous densities this implies both $L^1$ injectivities. We use strict monotone likelihood ratio (MLR) in its differential form $\partial_v\partial_t\log K(v,t)>0$ when the kernels are smooth.

\begin{theorem}[Finitely many distinct instruments]\label{thm:many}
For every $d\ge2$ there are two models with uniform $T$, $d$ continuous proxies and a continuous response, all conditionally independent given $T$. The readings have positive entire densities on the box, strict MLR and completeness in both directions. The observable laws agree, the first proxy is mean calibrated and the response means differ almost everywhere. One can require either of the following strengthenings.
\begin{enumerate}[label=(\roman*)]
\item For any fixed $\ell\ge1$, all proxies are mean calibrated and have the same first $\ell$ conditional moments across proxies and models.
\item The density operator from any nonempty group of readings to any disjoint nonempty group is injective on $L^1$. The same holds between the latent variable and each group, in either direction.
\end{enumerate}
\end{theorem}

The proof in Appendix~\ref{sec:finite} pairs products of functions across several lists. The distinction between the two strengthenings is necessary. Two calibrated proxies provide a difference of readings with zero conditional mean given $T$, ruling out reverse injectivity for that group. With countably many independent calibrated readings in $I$ the average of the first $n$ has mean squared error at most $1/n$ for $U$. Section~\ref{sec:design} shows how a common measurement kernel changes the answer even for a finite number of readings.

%% file: targets.tex
\section{What is identified throughout the model?}\label{sec:targets}

The example changes a curve while fixing its average and its first moment. We now ask whether this leaves room for any further universally identified functional. Two quantifiers matter. We can choose new measurement kernels for each collection of targets in this section. Section~\ref{sec:generic} holds an entire observable law fixed.

\subsection{A finite-dimensional compatibility criterion}\label{sec:distinction}

Let $T$ have a continuous strictly positive density relative to $\mu$ and let its law be $\nu$. Suppose $Y$ takes $k$ values and $q(t)$ is the vector of its conditional probabilities, continuous, strictly positive and injective in $t$. The proxy densities are strictly positive and continuous on $I^2$ and satisfy \eqref{eq:cal}. Write
\[
     A_X h=\EE[h(T)\mid X],\qquad A_Z h=\EE[h(T)\mid Z].
\]
We use two classes, with all injectivities in this section on $L^1$ under the respective probability laws.
\begin{itemize}
\item The \emph{HS class} requires $A_X$ and $b\mapsto\EE[b(X)\mid Z]$ to be injective.
\item The \emph{two-proxy class} requires $A_X$ and $A_Z$ to be injective.
\end{itemize}
By the density bounds these are the two pairs of conditions in Section~\ref{sec:failure}. Injectivity of $A_X,A_Z$ alone does not ensure injectivity from $X$ to $Z$. For instance, take a uniform prior and an $X$ kernel
$1+xt/4+\sum_{i\ge3}a_iP_i(x)t^{i-1}$ with sufficiently small positive coefficients. It separates all latent measures, but $\EE[P_2(X)\mid T]=0$. For any complete $Z$ kernel independent of $X$ given $T$, iterated
expectations give $\EE[P_2(X)\mid Z]=0$. Thus $L_{Z\mid X}$ annihilates
the nonzero integrable density input $P_2 f_X$.

Given a finite collection of targets $(\nu_s,q_s)$, let
\begin{align*}
 J_s(a,b)(t)&=(a+tb)^\top q_s(t),&
 R_s&=\ker J_s,\\
 L_s&=\{a:a^\top q_s=0\},&
 M_s&=\left(\int q_s\,d\nu_s,\int tq_s\,d\nu_s\right),\\
 E&=\{(\alpha\ind,\beta\ind):\alpha,\beta\in\R\},&
 W&=\sum_s R_s .
\end{align*}
Here $a,b\in\R^k$ and $\ind$ is the vector of ones. Call the targets compatible if kernels can be chosen so that all models have the same law of $(X,Y,Z)$.

\begin{theorem}[Compatibility]\label{thm:targets}
In the HS class, compatibility is equivalent to equality of all $M_s$, equality of all $L_s$, and $W\cap E=\{0\}$. In the two-proxy class it is equivalent to equality of all $M_s$ and equality of all $R_s$. In the HS class every compatible realization satisfies
\[
               \dim\ker A_{Z,s}\ge \dim W-\dim R_s ,
\]
and equality can be attained simultaneously. In both assertions one can take entire proxy kernels with strict MLR for $X$ and reverse injectivity for both proxies. The realizations in the two-proxy class also satisfy the HS requirements.
\end{theorem}
\begin{proof}[Necessity]
The entries of $M_s$ are observed as $\PP(Y=j)$ and $\delta^{-1}\EE[X\ind_{\{Y=j\}}]$. The space $L_s$ is determined by $\EE[a_Y\mid X]=0$ by injectivity of $A_X$. Also the observed space
\[
 N=\{(a,b):\EE[a_Y+b_Y X/\delta\mid Z]=0\}
       = J_s^{-1}(\ker A_{Z,s})
\]
contains $W$. In the HS class $N\cap E=0$ by injectivity from $X$ to $Z$. Since $J_s W\subset\ker A_{Z,s}$, rank-nullity gives the bound. In the two-proxy class $N=R_s$. We prove sufficiency in Appendix~\ref{sec:targetproof}.
\end{proof}

\subsection{The binary answer}

For binary $Y$ write $q(t)$ for the scalar probability of success and assume it is strictly increasing. Let
\[
 \mathcal R(q)=\{(a,b,c,d):a+bt+(c+dt)q(t)=0\text{ on }I\}.
\]
This is $R_s$ after a fixed invertible change of coordinates. It is zero unless $q$ is fractional linear, in which case it is a line determining the entire curve. Indeed a nontrivial relation expresses $q$ as a ratio of affine functions. A common zero of the numerator and denominator would give a constant curve, and the reduced representation is unique up to scale.

\begin{corollary}[Universal functionals]\label{cor:targets}
A functional of $(\nu,q)$ is identified throughout the binary HS class if and only if it factors through
\begin{equation}\label{eq:three}
     \left(\int t\,d\nu,\int q\,d\nu,\int tq\,d\nu\right)
        =\big(\EE[X]/\delta,\EE[Y],\EE[XY]/\delta\big).
\end{equation}
In the two-proxy class the corresponding list consists of \eqref{eq:three} and $\mathcal R(q)$. With a fixed prior the first coordinate may be dropped.
\end{corollary}
\begin{proof}
In the two-proxy class use Theorem~\ref{thm:targets}. In the HS class any two targets with the same three moments are compatible if at least one relation space is zero. Indeed the $L_s$ vanish and a single relation line intersects $E$ trivially. If both curves are fractional linear, perturb the first by a small nonzero polynomial orthogonal to $1,t$ under its prior, of degree at least two. A strictly increasing nonconstant fractional linear function has derivative bounded below on $I$. The new curve is admissible, has the same two response moments and is not fractional linear. Pair it separately with the two original targets. Universal identification forces the same value along both pairs. The reverse implication follows by observability.
\end{proof}

Thus the question about \emph{functionals} involves chains of compatible pairs. Requiring a single common law for an entire collection is stronger. For a given data set even a nonlinear curve can sometimes be recovered by the procedure of Section~\ref{sec:bridge}.

%% file: generic.tex
\section{Generic nonidentification}\label{sec:generic}

How much of the ambiguity survives at a given model? A dense set of counterexamples would leave open the possibility that another dense set of models accounts for almost all cases in the sense of category. We settle the question in two topologies. We also separate variation in the response from variation in the nuisance parameters by asking the question for each fixed true response.

\subsection{Spaces and perturbations}

Keep the binary model, all strict density bounds and mean calibration. For the moment fix $T\sim\mu$. Require $q'>0$ and completeness of both proxies in both directions, in the measure sense of Section~\ref{sec:more}. One may impose strict MLR on both proxies throughout. We consider two choices of $\mathcal E$, with the corresponding two-variable space for the kernels.
\begin{enumerate}[label=(\roman*)]
\item Entire functions, real on $I$, with uniform convergence on every compact subset of the complex domain.
\item $C^\infty(I)$, with uniform convergence of every derivative on $I$.
\end{enumerate}
Write $\mathcal M$ for the resulting space of models, $P_m$ for the observed law of model $m$, and $q_m$ for its response. A generic point has a stated property on a comeager set, that is, a set whose complement is a countable union of nowhere dense sets. Our spaces are completely metrizable and separable, as verified in Appendix~\ref{sec:category}. Every comeager set contains a dense $G_\delta$. This is a topological statement, with no probability distribution imposed on models.

Set
\[
     H=\{p\in\mathcal E:\int p\,d\mu=\int tp\,d\mu=0\}.
\]
Every response difference at a common law lies in $H$. We allow a finite list of additional observations, specified in advance, of the form
\begin{equation}\label{eq:finiteRep}
             \EE[a(X')b(X'')],
\end{equation}
where $X',X''$ are conditionally independent readings from $F$ for the same draw of $T$. All tests in finite lists are bounded and measurable. Include these numbers in $P_m$ when specified.

\paragraph{One direction first.}
Fix a single nonzero $p_0\in H$, for instance $p_0(t)=t^2-1/3$.
For a generic model and in every neighborhood of it, there is an
$\epsilon>0$ such that a comeager set of $a\in(-\epsilon,\epsilon)$
gives the same observed law with response $q_m+a p_0$ and adjusted proxy
kernels in that neighborhood. The same can be required for every rational
$a$ in the interval. The direction is chosen before taking the generic set
of models. The following theorem also allows an infinite-dimensional set
of directions.

\begin{theorem}[Local ambiguity]\label{thm:generic}
Fix any comeager $\mathcal C\subset\mathcal M$ and any nonzero closed linear subspace $L\subset H$. For generic $m\in\mathcal M$, $m\in\mathcal C$ and the following holds in every neighborhood $V$ of $m$. There is a neighborhood $W$ of zero in $L$ such that for a comeager set of $p\in W$ one can find $\widetilde m\in V\cap\mathcal C$ with
\begin{equation}\label{eq:amb}
         P_{\widetilde m}=P_m,\qquad q_{\widetilde m}=q_m+p .
\end{equation}
Given any countable $S\subset L$ in advance, one can also require \eqref{eq:amb} for every $p\in S\cap W$.

The result holds relative to any nonempty slice obtained by fixing finitely many values of $\EE[a(X)b(Z)c(Y)]$ and \eqref{eq:finiteRep}, taking both genericity and $\mathcal C$ relative to the slice. In the closure of the realizable laws, a generic observed law has a nonempty fiber, and the same conclusion holds at generic points of that fiber. Here the laws have the indicated density topology and the recorded numbers have their ordinary topology.
\end{theorem}

The one-direction statement takes $L=\R p_0$ and $S=\mathbb Q p_0$. For $L=H$ the only restrictions defining the perturbation space are the two moment equations. The exceptional set of models can depend on $L,S,\mathcal C$. The theorem gives a continuum of alternatives in every model neighborhood. Prescribing any generic restriction on both representations still leaves this conclusion in force.

\paragraph{Unknown latent law.}
Let $\rho=d\nu/d\mu$ also be unknown, strictly positive in $\mathcal E$, and use the joint topology. Write $s=(s_1,s_2,s_3)$ for \eqref{eq:three}, and let $\Pi_H$ subtract the $L^2(\mu)$ projection onto $1,t$. Free coordinates for the target at fixed $s$ are
\begin{equation}\label{eq:coords}
               \theta=(\Pi_H\rho,\Pi_H q)\in H\times H .
\end{equation}
Indeed $\rho=1+3s_1t+\Pi_H\rho$, and the two remaining entries of $s$ determine $q-\Pi_Hq$ by the positive definite Gram matrix of $1,t$ in $L^2(\nu)$. This is a homeomorphism onto an open set of coordinates. Theorem~\ref{thm:generic} holds for this class with $\theta$ in place of $q$ in the difference in \eqref{eq:amb} and $L\subset H\times H$. When retaining \eqref{eq:finiteRep}, use $L\subset H_2\times H$, where
$H_2=\{p\in H:\int t^2p\,d\mu=0\}$. The construction then also fixes $\EE[X'X'']=\delta^2\EE[T^2]$.

\Needspace{24\baselineskip}
\subsection{A classification for each true curve}

The next result takes category only over the kernel pair, for an arbitrary fixed true curve. Let $\mathcal K$ be the space of admissible pairs $(F,G)$ with the uniform prior, without fixing numerical values for the summaries. One may still record any finite list \eqref{eq:finiteRep}.

\begin{theorem}[Fixed true response]\label{thm:fixed}
Let $q_0$ be any admissible true curve.
\begin{enumerate}[label=(\roman*)]
\item The table lists exactly the responses identified for every pair in $\mathcal K$ among all models in $\mathcal M$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Class & Responses identified for every pair\\
\midrule
Entire & $q_0(t)=a+bt$\\
$C^\infty(I)$ & $q_0(t)=(a+bt)/(c+dt)$, with $c+dt\ne0$ on $I$\\
\bottomrule
\end{tabular}
\end{center}
\item Otherwise fix $L$ as in Theorem~\ref{thm:generic}, a comeager kernel class $\mathcal K_0\subset\mathcal K$, and a sequence $q_n\to q_0$ preserving the two response moments. For a generic pair $(F,G)\in\mathcal K$, in every neighborhood of $(F,G,q_0)$ the local conclusion \eqref{eq:amb} holds with competing kernels in $\mathcal K_0$. In that neighborhood the same observed law also admits representations with response $q_n$ and kernels in $\mathcal K_0$ for every sufficiently large $n$.
\end{enumerate}
For every fixed $q_0$, including the curves in (i), a generic kernel
pair has the following property. In every neighborhood the linear span
of the differences $(\widetilde F-F,\widetilde G-G)$ attainable with
both $q_0$ and the observed law fixed is infinite-dimensional.
\end{theorem}

The distinction in (i) follows from the identity theorem. An entire
$q_0$ satisfying $(c+dt)q_0=a+bt$ on $I$ satisfies it everywhere.
If $d\ne0$, evaluation at $-c/d$ forces the numerator to vanish there
as well, giving a constant. Thus a strictly increasing entire solution
is affine. Within the affine family the intercept and slope equal
$\EE[Y]$ and $3\EE[XY]/\delta$. To establish that the true curve is
affine even among unrestricted alternatives, the data also supply the
relation
\begin{equation}\label{eq:condrel}
              \EE[a+bX/\delta-cY-dXY/\delta\mid Z]=0 .
\end{equation}
Completeness of the $Z$ proxy makes this equivalent to
$a+bt=(c+dt)q(t)$, as in Corollary~\ref{cor:targets}.

In the smooth class the two moments alone do not even distinguish all
fractional linear curves. Start from an admissible affine curve and fit
$(a_\lambda+b_\lambda t)/(1+\lambda t)$ to its two moments.
For $|\lambda|<1$ the two equations have the positive definite Gram
matrix of $1,t$ under $d\mu/(1+\lambda t)$. For small $\lambda$ the
solutions stay admissible, and distinct denominators give distinct
curves. Equation~\eqref{eq:condrel} determines the denominator together
with the numerator up to common scale.

For (ii), consider the one-parameter family
\[
        q_\gamma(t)=a+bt+\gamma(t^2-1/3)
\]
on the open set of parameters where the probability bounds and strict derivative condition hold. For every fixed $\gamma\ne0$ in this set, generic kernels allow a comeager set of nearby values of $\gamma$ even if the quadratic specification is known. Thus the freedom can reside in a single curvature parameter. Appendix~\ref{sec:fixedproof} proves the last assertion by varying conditional moments of $X$ at fixed $q_0$.

\subsection{Which response functionals can be constant?}

\begin{corollary}\label{cor:linear}
With a fixed uniform prior, for generic $m$ the continuous linear functionals of $q$ that are constant among representations of $P_m$ in some neighborhood of $m$ are exactly
\[
                   q\longmapsto\int (\alpha+\beta t)q(t)\,d\mu .
\]
This classification holds simultaneously for all such functionals. The response at every point and the variance of $q(T)$ vary in every neighborhood at the same law.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:generic} with $L=H$. The difference set is dense in a neighborhood of zero in $H$. A continuous linear functional vanishing there annihilates $H$, so it is a combination of the two moment functionals. A point mass cannot have an affine density. At fixed mean the variance is strictly convex along every nonzero direction.
\end{proof}

More generally, at a generic model with unknown prior, every continuous functional of $(\rho,q)$ that is constant on the local observational fiber must be constant on a relative neighborhood in the slice with the three moments \eqref{eq:three} fixed. When repeat summaries are retained, intersect that slice with the constraint fixing $\int t^2\rho\,d\mu$. Both claims follow by continuity on the same dense set.

\subsection{Generic failure of the observable quotient}

Theorem~\ref{thm:graph} exhibited one nonzero vertical vector in a graph closure. The local ambiguity in Section~\ref{sec:generic}
already forces such a direction at a typical model. In fact the
vertical space is generically as large as possible.

\begin{corollary}[Generic nonclosability]\label{cor:graph}
In the fixed-prior model of Theorem~\ref{thm:generic}, generically in
both proxy orientations,
\[
   \overline{\{(Cb,Db): b\in C(I)\}}^{\,\|\cdot\|_\infty}
                         =C(I)\times C(I),
\]
where $C,D$ are the observable density operators of
Section~\ref{sec:quotient}. The quotient thus has dense graph in
$L^2(\mu)\times L^2(\mu)$ and in $L^1(\mu)\times L^1(\mu)$.
The assertions hold also on the finite slices of
Theorem~\ref{thm:generic}.
\end{corollary}

\begin{proof}
First consider any two representations with different response second
moments, available generically by Corollary~\ref{cor:linear}. In the
notation of Section~\ref{sec:quotient}, $R_s C(I)$ is dense in
$L^2(\mu)$. Indeed, a vector orthogonal to this range gives a signed
latent measure annihilated by $G_s$, after cancelling the positive
$Z$ marginal. Choose $R_s b_{s,n}\to q_s$ in $L^2$. The bounded
continuous $X$ kernel maps $L^2$ continuously to $C(I)$. As in
Theorem~\ref{thm:graph}, the graph pairs tend uniformly to
$(D f_Z,A_s q_s^2)$. Subtraction gives a vertical vector of nonzero
integral. This proves nonclosability directly from observational
ambiguity.

For the full assertion, let two finite signed measures $\xi_0,\xi_1$
annihilate every graph pair. The same range density forces
\[
            \int F(x,t)\,d\xi_0(x)
             +q(t)\int F(x,t)\,d\xi_1(x)=0
\]
almost everywhere in $t$ and hence everywhere. By
Lemma~\ref{lem:both}, condition~\eqref{eq:doublemeasure} generically
forces both measures to vanish. The dual characterization of uniform
density proves the claim. Interchange $F,G$ and intersect the two
comeager sets. Uniform density implies the stated product-space
densities by density of continuous functions.
\end{proof}

\paragraph{What changes when the true response is fixed?}
Take the kernel space $\mathcal K$ of Theorem~\ref{thm:fixed},
without imposing numerical summaries. For \emph{each} fixed admissible
$q$, both quotient operators are nonclosable for a generic kernel
pair. More precisely, the reverse graph (output on $Z$) is uniformly
dense in $C(I)^2$. The forward graph (output on $X$) has closure of
codimension $\dim\mathcal R(q)$. For a fractional linear response
the closure is the hyperplane
\begin{equation}\label{eq:graphplane}
 \int (a+bx/\delta)u(x)\,d\mu(x)
    =\int(c+dx/\delta)v(x)\,d\mu(x)
          \qquad ((u,v)\in C(I)^2),
\end{equation}
where $(a,b,-c,-d)$ is any nonzero member of $\mathcal R(q)$, so
$a+bt=(c+dt)q(t)$. This single constraint is exactly the
relation identifying the response. It leaves infinitely many possible
vertical limits $(0,v)$.

To prove the assertion fix the ordinary Legendre basis, with no
summaries. On the $G$ side the two prescribed initial functions are
$1,q$, which are independent. On the $F$ side begin with the four
functions $1,3\delta t,q,3\delta tq$. Keep an independent sublist
spanning these functions, including $1,3\delta t$. For every later
index keep both columns. As in the fixed-response construction of
Appendix~\ref{sec:fixedproof}, the successive perturbations in
Lemma~\ref{lem:both} give dense lists with these reduced prefixes
independent. Use its tail bound on the reduced prefixes. In any
annihilating pair of measures, rewrite the initial four terms in
the chosen sublist before applying the bound. Every coefficient at
index $i\ge2$ must then vanish, and the initial coefficients must
give a relation among the initial four functions. Ordinary completeness
holds by the same bound for a single measure and the density of the
undoubled latent lists. Thus the annihilator on the $X$ side has
dimension at most $\dim\mathcal R(q)$, since the Legendre moments
determine both measures. Every relation supplies such a pair via
\eqref{eq:graphplane} by calibration. On the $Z$ side there is no
initial relation.

These closure statements hold on a dense set by the construction.
For a fixed $q$ the proposed closed spaces are fixed, and every graph
lies in its proposed space. Approximating a countable dense subset of
that space to each positive rational tolerance by graph points is a
$G_\delta$ condition, since a fixed continuous input gives outputs
continuous in the kernels. This proves genericity. The corresponding
$L^2$ closures follow by density, with a correction along one fixed
continuous pair to enforce \eqref{eq:graphplane} when needed.

\paragraph{A nonzero vertical integral with an identified response.}
Take a smooth nonaffine fractional linear response
$q(t)=(a+bt)/(c+dt)$ with $c+dt\ne0$ on $I$. Both $c$ and $d$ are
nonzero. For a generic kernel pair put
\[
 v(x)=x-\frac{d}{3\delta c}.
 \qquad
 \int(c+dx/\delta)v(x)\,d\mu(x)=0,\qquad
 \int v\,d\mu=-\frac{d}{3\delta c}\ne0 .
\]
Thus $(0,v)$ lies in the forward graph closure by \eqref{eq:graphplane}.
Yet \eqref{eq:condrel} identifies $q$. In Theorem~\ref{thm:counter}
the two admissible representations were constructed by matching
the two arrays. The vertical vector in Theorem~\ref{thm:graph}
diagnoses a failure of the operator argument in that construction.

\subsection{Consistency and category}
The next conclusion takes category in the two function-space topologies
specified above. It makes no choice of a probability law on the space of
models.

\begin{corollary}[Small consistency sets]\label{cor:est}
With a fixed uniform prior, let the target be $q$, any specified point value, any continuous linear functional outside the preceding span, or $\Var(q(T))$. Any subclass with the Baire property on which the target is identified is meager. For any sequence of Borel estimators based on independent observations, the set of models at which it is consistent in probability is meager. Even a fixed randomized Borel rule given the population law has probability zero of returning the exact target at a generic model. Finite additional summaries \eqref{eq:finiteRep} are allowed throughout.
\end{corollary}
\begin{proof}
A nonmeager set $A$ with the Baire property is comeager in a nonempty open set $O$. In Theorem~\ref{thm:generic} use $\mathcal C=A\cup(\mathcal M\setminus O)$ and a neighborhood contained in $O$. This gives two members of $A$ with different targets and the same law. Consistency is Borel, by considering expected loss in a compatible metric truncated at one. The target must be identified on the consistency set.

For the last claim, the models with positive success probability form a Borel set, by integrating the indicator of equality with the target against the output kernel. If nonmeager, the same argument with a single direction along which the target varies gives uncountably many target values at one law, each an atom of the same output distribution. For a linear target choose a direction it does not annihilate. For the variance strict convexity along a line suffices.
\end{proof}

\subsection{Density and testing}

Genericity is compatible with density of the exceptional set. In particular it cannot justify a test that would work at every fixed model.

\begin{theorem}[Dense exceptions]\label{thm:dense}
In the fixed uniform prior model, even on each of the finite slices of Theorem~\ref{thm:generic}, models whose full latent law is identified by the main sample alone are dense. Uniqueness at these points holds also among representations with unknown prior, mean calibration, response separation and $L^1$ injectivity of $A_X$.
\end{theorem}

We prove this by inserting exact conditional moment equations at arbitrarily high indices of a kernel. Theorem~\ref{thm:generic} shows that the ambiguous models are dense on the very same slices. For every fixed sample size the rejection probability of a bounded test is continuous along sequences of models whose densities converge uniformly and whose reported summaries stay fixed. Thus a level-$\alpha$ test with either side of uniqueness as the null has power at most $\alpha$ everywhere on the other side. This includes tests that see the exact finite summaries, by working on their common slice. In detail, approximate any alternative by null models in its slice. Total variation convergence of the single-observation densities implies total variation convergence of every fixed product law, so the rejection probability at the alternative is bounded by the same level.

There is also no test consistent at every point. Otherwise on any such nonempty slice the rejection probabilities would converge pointwise to the indicator of one of two dense complementary sets. This indicator is discontinuous everywhere, whereas a pointwise limit of continuous real functions on a nonempty completely metrizable space has a point of continuity. The conclusions apply equally to uniqueness of $q(t_0)$ for a specified $t_0$.

\subsection{Why the generic statement holds}

We give the argument linking approximation to exact observational equivalence here. The estimates that make the argument work for complete smooth kernels are in Appendix~\ref{sec:category}.

Let $d(m)$ record the two densities in \eqref{eq:subdens} and, if necessary, a finite matrix of repeat moments containing the requested summaries. Let $\theta(m)$ be the free coordinates, $\Pi_Hq$ in the fixed-prior case. Write $\mathcal D$ for the affine space of data coordinates with the specified linear restrictions and $\mathcal T$ for the linear space of free coordinates. These spaces are made explicit in Section~\ref{sec:lift}. The key map is
\begin{equation}\label{eq:Phi}
      \Phi(m)=(d(m),\theta(m))\in\mathcal D\times\mathcal T .
\end{equation}

\begin{lemma}[Interior of the joint image closure]\label{lem:interior}
For every nonempty open $O\subset\mathcal M$, the closure of $\Phi(O)$ has nonempty interior in $\mathcal D\times\mathcal T$.
\end{lemma}

\paragraph{From an approximate fit to an exact fiber.}
There are three steps with different quantifiers.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Exact matching in an auxiliary space.}
By Lemma~\ref{lem:both}, choose a model in $O$ satisfying the
independence conditions \eqref{eq:doubled}. Truncate both kernels
at a sufficiently large common degree. The
low rows and columns can be corrected continuously when the data
and target coordinates move independently near this center.
Lemmas~\ref{lem:conditionpair}--\ref{lem:extend} match every remaining
entry of both data arrays. The resulting functions meet the finite
independence conditions \eqref{eq:doubled} defining the auxiliary
space $\mathcal X$ in Appendix~\ref{sec:category}.
\item \emph{Completeness by approximation.}
Lemma~\ref{lem:both} replaces this fit by complete kernels in $O$.
The response, prior and prescribed finite summaries can stay fixed,
but the full data densities may change. Thus the product neighborhood
constructed in (i) lies in $\overline{\Phi(O)}$. This is the content of
Lemma~\ref{lem:interior}, proved in Section~\ref{sec:lift}.
\item \emph{Exact realization in the original model.}
Lemma~\ref{lem:category} below uses nested open sets in $\mathcal M$
to realize a comeager set of pairs in the interior of that closure.
A section argument then holds $d(m)$ fixed and moves only $\theta(m)$.
This order matters because an exceptional set of pairs can contain
an entire section at one data value.
\end{enumerate}

\begin{lemma}\label{lem:category}
Let $f:Y_0\to X_0$ be continuous between Polish spaces, and suppose the image of each nonempty open set has closure with nonempty interior. Preimages of comeager sets are comeager. If $B\subset Y_0$ is comeager and $O\subset Y_0$ is open, $f(B\cap O)$ contains a comeager subset of $I(O)=\operatorname{int}\overline{f(O)}$.
\end{lemma}
\begin{proof}
The inverse image of a dense open set meets every nonempty open set. For the second claim take dense open $B_n$ with $\bigcap B_n\subset B$, and a compatible complete metric on $Y_0$. Start a countable tree at $O$. For a node $U$, form its children at step $n$ from all basic open sets $V$ of diameter below $2^{-n}$ with closure in $U\cap B_n$. The union of $I(V)$ over its children is open dense in $I(U)$. Indeed, for nonempty open $A\subset I(U)$ choose a child inside $U\cap f^{-1}(A)$. Its image has closure with nonempty interior meeting $A$.

Discard the relatively nowhere dense exceptions at every node. Each remaining $x\in I(O)$ belongs to $I(V)$ all along some branch. The nested closures give a point $y\in B\cap O$. Continuity and the shrinking diameters give $f(y)=x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:generic} given Lemma~\ref{lem:interior}]
For each member $V$ of a countable base put $I_V=\operatorname{int}\overline{\Phi(V)}$. By Lemma~\ref{lem:category} there is a dense $G_\delta$ set $B_V$ in the product such that
\[
            I_V\cap B_V\subset\Phi(\mathcal C\cap V).
\]
A generic $m\in V$ maps into $I_V$, by avoiding the boundary of the closure. The map $\Psi(m,p)=(d(m),\theta(m)+p)$ on $\mathcal M\times L$ also satisfies the hypothesis of Lemma~\ref{lem:category}. Inside any open rectangle, fix a single $p$ and translate \eqref{eq:Phi}. Thus $\Psi^{-1}(B_V)$ is comeager. For generic $m$ its section is comeager in $L$. Indeed, for any open dense subset of $\mathcal M\times L$, intersect with $\mathcal M\times W$ for each nonempty basic $W\subset L$ and project onto the first factor. These projections are open dense, and a countable intersection gives the assertion. Each fixed $p\in S$ also yields a map satisfying Lemma~\ref{lem:category} by translation. We can therefore include every such $p$ in the section.

Intersect over the base and with $\mathcal C$. For each remaining $m$ and each basic neighborhood $V$ of $m$, $\Psi(m,0)\in I_V$. On a neighborhood of zero in $L$ the required points land in $I_V\cap B_V$, giving the desired exact realizations.

Finally let $P$ retain just the actual data, with codomain $\mathcal P=\overline{P(\mathcal M)}$. Dropping free targets and unrecorded repeat coordinates is an open projection onto a closed affine image. The only restrictions on the projection concern finitely many coordinates. Thus $P$ satisfies Lemma~\ref{lem:category} as well. Its image is comeager in $\mathcal P$. If $A$ is open dense in $\mathcal M$, apply the lemma to $P(A\cap V)$ for each basic $V$. Avoiding the exceptional sets and the boundaries of $\overline{P(V)}$ ensures that every basic set meeting the fiber also meets $A$ within that fiber. Hence $A$ restricts to an open dense subset of a generic fiber. Apply this countably often to the generic model assertion already proved. Fibers are closed in $\mathcal M$ and thus completely metrizable.
\end{proof}

%% file: reconstruction.tex
\section{Reconstructing the latent law}\label{sec:repair}

The two arrays in \eqref{eq:arrays} describe pairings between different families of functions. If we knew the inner products within one family we could complete its span in the correct norm. We first give a way to recover the required moments directly, then determine how the missing inner product indexes the possible solutions.

Here the spaces are standard Borel and the measurements need not have densities. Write $P_U$ for the latent law. For a countable generating algebra of outcome events let $\phi_j$ be their indicators and put
\[
        q_j(U)=\EE[\phi_j(Y)\mid U],\qquad Q(U)=(q_j(U))_{j\ge1}.
\]
Assume $Q$ is one-to-one on a Borel set of full latent measure. A binary response requires only $\phi(Y)=Y$. Let $\mathfrak m$ be a known Borel functional of the conditional law of $X$ with $\mathfrak m(P_{X\mid U=u})=u$ almost surely. Define conditional expectation operators
\[
 \begin{aligned}
 F_X f&=\EE[f(X)\mid U],& F_Z b&=\EE[b(Z)\mid U],\\
 A h&=\EE[h(U)\mid X],& B h&=\EE[h(U)\mid Z].
 \end{aligned}
\]
These act on the corresponding probability spaces. On $L^2$, $A=F_X^*$ and $B=F_Z^*$. The data give
\begin{equation}\label{eq:KD}
 \begin{aligned}
 Kb&=\EE[b(Z)\mid X]=A F_Z b,\\
 D_jb&=\EE[\phi_j(Y)b(Z)\mid X]=A M_{q_j} F_Z b .
 \end{aligned}
\end{equation}
These are conditional expectation operators on tests, in contrast to the density operators in Section~\ref{sec:quotient}.

\subsection{Observable moment equations}\label{sec:bridge}

For a word $w=(j_1,\ldots,j_k)$ let $q_w=\prod_i q_{j_i}$, with empty product one. Start with $\mathcal B_\varnothing=L^1(P_Z)$ and define recursively
\begin{equation}\label{eq:bridge}
 \mathcal B_{jw}
  =\overline{\{b\in L^1(P_Z):D_j b=Kc
                          \text{ for some }c\in\mathcal B_w\}}^{\,L^1(P_Z)}.
\end{equation}
We call $c$ a bridge because it replaces one multiplication by an observable test. The closure permits approximation of inputs at each step. Measurement bridges also appear in \citet{FG2026}, where a transformed measurement is required to match a benchmark conditional mean. Here each equation transfers a multiplication by a response coordinate. Iterating the equations can identify the full law even if the individual bridge functions are nonunique.

\begin{theorem}[Observable bridges]\label{thm:bridge}
Suppose $A$ is injective on $L^1(P_U)$. If $1\in\mathcal B_w$ for a collection of words whose monomials span a uniformly dense subspace of continuous functions on the response coordinate cube, then the joint law of $(U,X,Y,Z)$ is identified. In particular it suffices to have one ordering for each monomial. The analogous statement holds throughout in $L^2$.
\end{theorem}
\begin{proof}
For $b\in\mathcal B_w$ we claim the data determine $H_w b=A M_{q_w} F_Z b$. For the empty word use $K$. If $D_jb=Kc$ then injectivity gives $q_jF_Z b=F_Z c$. Thus $H_{jw}b=H_wc$ for any qualifying $c$. The bound $\|H_{jw}b\|_1\le\|b\|_1$ extends this determination to the closure. The same contraction holds in $L^2$.

Taking $b=1$ gives the required mixed moments with every bounded function of $X$. Polynomial approximation on the compact countable product determines the law of $(X,Q)$. The measurable inverse on the image of a Borel injection gives $\sigma(U)=\sigma(Q)$ up to completion. Thus
\begin{equation}\label{eq:label}
                    U=\mathfrak m(P_{X\mid Q}) \quad\text{a.s.}
\end{equation}
This identifies $(X,U)$ and $A$. For each event $E$ in a countable determining class for $(Y,Z)$, the observable conditional probability given $X$ equals $A h_E$ for $h_E=\PP((Y,Z)\in E\mid U)$. Injectivity determines $h_E$. Conditional independence completes the proof.
\end{proof}

For the conditional formulation \eqref{eq:HSconditional} one can equip $Z$ with any fixed probability law equivalent to the original marginal and use the resulting joint law. Under the bounded conditional densities of HS the latent signed density to which injectivity is applied at one bridge step is
\[
     \int [q_j(u)b(z)-c(z)] f_{U\mid Z}(u\mid z)\,dP_Z(z).
\]
It is integrable and bounded. The last inversion likewise uses a bounded latent density times a bounded function. Thus in this setting the bounded-input version of HS injectivity suffices.

\paragraph{How to check the condition.}
For binary $Y$, starting from $b_0=1$, solve
\[
                       Kb_{n+1}=D b_n,\qquad n\ge0 .
\]
Then $F_Z b_n=q^n$. For example, conditional moments of $Z$ that are polynomials of the corresponding degrees in a common coordinate $v(U)$, with nonzero leading coefficients, allow this construction whenever $q$ is polynomial in $v$ and the tests are integrable. A different observable condition is solvability of $(K+sD)b_s=1$ along distinct real $s\to0$, $|s|<1$. It gives $F_Z b_s=(1+sq)^{-1}$, so $Kb_s$ identifies the conditional power series at zero and all its coefficients. In either case finitely many equations can be strictly weaker than the full sequence, as quantified in Proposition~\ref{prop:depth}.

In $L^2$ let $\mathcal D_j=\{b:D_j b\in\ran K\}$. If each $\mathcal D_j$ is dense, induction gives $\mathcal B_w=L^2$ for all words. There is a direct graph interpretation. The orthogonal complement of the closed linear relation
\[
     \mathcal G_j=\overline{\{(K^*f,D_j^*f):f\in L^2(P_X)\}}
\]
consists of the pairs $(-c,b)$ with $Kc=D_jb$. The vertical part $\{v:(0,v)\in\mathcal G_j\}$ of the relation equals $\mathcal D_j^\perp$. Thus when $K^*$ is injective, density is equivalent to closability of the reverse quotient. In the interval model, the conditional expectation graph and its density-operator counterpart differ by invertible marginal-density multipliers. In fact $Kb=C(f_Zb)/f_X$ in the notation of Section~\ref{sec:quotient}, with the corresponding equality for the response-weighted operator. Corollary~\ref{cor:graph} therefore implies that generically the only square-integrable solution of $Db=Kc$ is $b=c=0$ in either orientation. This uses the orientation for which completeness of $A$ justifies cancellation.

\subsection{A comparison theorem for two representations}

In the rest of this section use real $L^2$ spaces. Write
\begin{equation}\label{eq:W}
         W=F_X^* F_X,\qquad
       \ip{f}{Wg}=\EE[f(X)g(X')]
\end{equation}
where $X'$ is an independent draw from the same kernel conditional on $U$. The operator $W$ acts on the common observable space $L^2(P_X)$. It is a positive contraction. An additional reading need not be available to define it. Each proposed representation makes a prediction about the joint distribution of such a pair.

\citet[Assumption~6 and eq.~(33)]{Hu2025} interprets a related
operator as the joint law of two readings of a transformed
measurement and assumes this law determines its kernel and mixing
distribution. Here we use the pair together with the main law. We
can even compare two proposed pair laws without decomposing either
one in isolation.

\begin{theorem}[Comparison]\label{thm:comparison}
Suppose $A,B$ are injective in both representations of a given law. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item The calibrated joint laws agree.
\item $W_2\le cW_1$ or $W_1\le cW_2$ in quadratic-form order for some finite $c$.
\item One of the actual ranges $\ran A_1,\ran A_2$ contains the other.
\end{enumerate}
The result holds also with the roles of the two proxies reversed, keeping the same calibration.
\end{theorem}
\begin{proof}
Agreement implies equal Gram operators. If $W_2\le cW_1$, $T F_{X,1}f=F_{X,2}f$ defines a bounded map on a dense space by injectivity of $A_1$. Its extension gives $A_2=A_1T^*$. Conversely, if $\ran A_2\subset\ran A_1$, the map $A_1^{-1}A_2$ between the latent spaces is everywhere defined with closed graph. Its bounded adjoint gives such a $T$.

Equality of $K^*$ first gives $B_1=B_2T$ on $\ran F_{X,1}$ and hence everywhere. Equality of the $D_j^*$ similarly gives
\[
          B_2T M_{q_{j,1}}=B_2 M_{q_{j,2}}T .
\]
Cancel $B_2$. Consequently $B_s M_{q_{w,s}}F_{X,s}$ agrees for every word $w$, which identifies the law of $(X,Z,Q)$. Apply \eqref{eq:label} and the determining property of the response coordinates. This last argument is symmetric in the proxies.
\end{proof}

Two genuinely different solutions must therefore have incomparable ranges on \emph{both} sides. If $X,Z$ are known to be independent repetitions of one kernel given $U$, the cross moments directly give $W$. Exchangeability of the observed proxy pair, even conditional on the outcome, is weaker than this design restriction. Proposition~\ref{prop:depth} gives an example.

\subsection{All solutions from a hypothetical repeat}\label{sec:parameter}

We now give a converse to the use of $W$. This is a population characterization on the observation spaces, allowing general admissible ranges. Only $A$ is required to be injective at first. Candidate operators are self-adjoint contractions $W,W_j$ on $L^2(P_X)$ satisfying $0\le W_j\le W\le I$. Use the following tests.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Form the Hilbert space $\mathcal H$ by quotienting out the null space of $\ip{f}{Wg}$ and completing. Write $J$ for the canonical map and $e=J1$. Define $T_j$ by $\ip{Jf}{T_j Jg}=\ip{f}{W_jg}$. Quadratic-form domination makes each $T_j$ a well-defined positive contraction.
\item There must exist a contraction $V:L^2(P_Z)\to\mathcal H$ with
\[
                   V1=e,\qquad J^*V=K,\qquad J^*T_j V=D_j .
\]
It is unique since $J$ has dense range. Also $J^*e=1$, $\|e\|=1$ and $V^*e=1$, by the constant and marginal identities in \eqref{eq:KD}.
\item The $T_j$ commute, and $e$ is cyclic, meaning that the vectors $p(T)e$ for polynomials in finitely many coordinates have dense span. Let $\eta$ be the joint spectral law at $e$. Require it to be supported, in the sense of full measure, on coordinate vectors of actual probability laws of $Y$. For every real polynomial $p$ and nonnegative $f,b$ require
\begin{equation}\label{eq:positive}
    \ip{p(T)^2e}{Jf}\ge0,\qquad \ip{p(T)^2e}{Vb}\ge0 .
\end{equation}
\item Construct the conditional law of $X$ given $Q$ as in the proof below. The map $u(Q)=\mathfrak m(P_{X\mid Q})$ must take values in the specified latent space and be one-to-one on a set of full $\eta$ measure. Any additional support, density or shape restrictions are imposed on the recovered law.
\end{enumerate}

\begin{theorem}[Parameterization]\label{thm:gram}
Passing candidates $(W,(W_j))$ correspond bijectively to the calibrated laws with the given data, separating response and injective $A$. Requiring also injective $B$ amounts to requiring dense range of $V$. In this case $W$ alone indexes all solutions, and distinct passing $W$ are pairwise incomparable up to constant multiples.
\end{theorem}
\begin{proof}
For an admissible law use \eqref{eq:W} and $W_j=F_X^*M_{q_j}F_X$. The isometry $Jf\mapsto F_X f$ is onto after completion, by injectivity of $A$. Take $V=F_Z$ and $T_j=M_{q_j}$. Separation implies cyclicity by polynomial density on the compact cube. The remaining tests follow by conditional independence and calibration.

Conversely, the cyclic spectral representation identifies $\mathcal H$ with $L^2(\eta)$ by $p(T)e\mapsto p$. Indeed the joint law on the countable product is obtained from the consistent finite commuting spectral laws, and the displayed map preserves inner products and has dense range. Thus $e=1$ and the $T_j$ multiply by coordinates. The set of probability vectors used in (iii) is Borel since the determining map on probability laws is a Borel injection between standard Borel spaces.

The inequalities \eqref{eq:positive} imply that $J,V$ preserve positivity. Approximate square roots of nonnegative continuous functions on the cube by polynomials and use uniqueness of finite measures. Both maps preserve constants and integrals. To obtain conditional kernels, embed each observation space as a Borel subset of $[0,1]$. Choose versions on the countable algebra of rational polynomials. Outside a common null set, positivity, rational linearity and preservation of one give a bounded functional in the uniform norm at each point. Extend by continuity and represent by a probability measure. Its marginal, determined on polynomials, implies concentration on the original Borel subset almost surely. Measurability follows first on continuous tests and then on all Borel sets.

Draw $Q$ with law $\eta$ and then draw $X,Z$ independently from these kernels and $Y$ independently from its coordinate law. The equations in (ii) give the required data. With $U=u(Q)$, condition (iv) yields $\sigma(U)=\sigma(Q)$ up to completion and $A=J^*$ in this representation, so $A$ is injective. The two constructions are inverse because all reconstructed conditional laws are unique almost surely.

Finally $B=V^*$, and when $\ran V$ is dense the equations $J^*T_jV=D_j$ fix each $T_j$ on a dense set. Hence $W_j$ is determined. Apply Theorem~\ref{thm:comparison}.
\end{proof}

\begin{example}[Recovering a model from a repeat law]\label{ex:legendre}
Let the latent coordinate $t$ have law $\mu$ on $I$, set $U=\delta t$, and use $e_j=\sqrt{2j+1}\,P_j$. Take
\[
 F(x,t)=\sum_{j\ge0}\alpha_j e_j(x)e_j(t),\qquad
 G(z,t)=\sum_{j\ge0}\beta_j e_j(z)e_j(t),\qquad
 q(t)=\tfrac12+t/8+(t^2-1/3)/32 .
\]
Here $\alpha_0=\beta_0=1$, $\alpha_1=\delta$, $\beta_1=\delta/2$.
For $j\ge2$ take, for example, $\alpha_j=\epsilon e^{-j^2}$ and
$\beta_j=\epsilon e^{-2j^2}$ with $\epsilon>0$ sufficiently small.
The kernels have uniform marginals by orthogonality and are complete
because every Legendre coefficient is present. The tails are entire
and arbitrarily small in $C^2(I^2)$. The leading kernels
$1+3\alpha_1 xt$ and $1+3\beta_1 zt$ have strictly positive minima
and cross determinants, so positivity and strict MLR persist. The response is strictly
increasing. The main data give
\[
 K e_j=k_j e_j,\quad k_j=\alpha_j\beta_j,\qquad
 D_{ij}=\ip{e_i}{D e_j}=\alpha_i\beta_j\int e_i q e_j\,d\mu .
\]
Suppose the candidate repeat law has $We_j=\omega_j e_j$, with
$\omega_0=1$ and all $\omega_j>0$. Starting just from $K,D,W$, use
the orthonormal basis $h_j=Je_j/\sqrt{\omega_j}$ of $\mathcal H$.
The equations in (ii) force
\[
           V e_j=\frac{k_j}{\sqrt{\omega_j}}h_j,\qquad
           \ip{h_i}{T h_j}
              =\frac{D_{ij}\sqrt{\omega_j}}{\sqrt{\omega_i}\,k_j},
\]
where $T$ is the single success operator. Self-adjointness even
determines the only possible diagonal candidate by the recursion
\[
        \frac{\omega_{j+1}}{\omega_j}
           =\frac{D_{j+1,j}k_{j+1}}{D_{j,j+1}k_j}.
\]
The denominators do not vanish. Only the linear term of $q$
contributes to $\int e_j q e_{j+1}\,d\mu$, and its value is
$(j+1)/(8\sqrt{(2j+1)(2j+3)})$ by the Legendre recurrence.
Consequently $\omega_j=\alpha_j^2$.

Identify $h_j$ with $e_j(t)$. The recovered matrix is multiplication
by $q(t)$, whose coefficients are already read from its first column.
The constant is cyclic because $q$ is continuous and one-to-one.
The columns of $J,V$ are $\alpha_j e_j(t),\beta_j e_j(t)$, giving
the conditional laws through all their Legendre moments. Finally
$J(x\mapsto x)=\delta t$ fixes the latent label. The diagonal
restriction here made the calculation explicit. In this example
Theorem~\ref{thm:bridge} also gives uniqueness among general
representations with injective $A$, since $F_Z$ maps polynomial
tests onto all polynomials.
\end{example}

\subsection{A regularized reconstruction}

One can sometimes recover the moments without solving exact bridge equations or enumerating possible $W$. Retain injectivity of $A,B$. For $\lambda>0$ set
\[
 R_\lambda=(KK^*+\lambda I)^{-1}K,\qquad
 S_\lambda=F_X R_\lambda B,\qquad
 J_X=F_X F_X^*,\quad J_Z=F_Z F_Z^* .
\]
Only $R_\lambda$ is needed for computation.

\begin{proposition}\label{prop:filter}
In the class of models satisfying $\sup_{0<\lambda\le1}\|S_\lambda\|<\infty$, the law is identified. For a fixed word $w=(j_1,\ldots,j_k)$ let $f_{0,\lambda}=f$ and $f_{i,\lambda}=R_\lambda D_{j_i}^*f_{i-1,\lambda}$. Then
\[
       K^*f_{k,\lambda}\ \longrightarrow\
                  \EE[q_w(U)f(X)\mid Z]\qquad\text{in }L^2(P_Z).
\]
The bound holds if $J_X,J_Z$ commute or if
$aJ_X^\alpha\le J_Z\le bJ_X^\alpha$ for some positive $a,b,\alpha$.
\end{proposition}
\begin{proof}
Since $K^*=BF_X$, $\ker K^*=\ker F_X$. Thus
\[
 S_\lambda F_X f=F_X(KK^*+\lambda I)^{-1}KK^*f\longrightarrow F_Xf
\]
by spectral calculus. Density of $\ran F_X$ and the uniform bound give strong convergence to the identity. Iterate $F_X f_{i,\lambda}=S_\lambda M_{q_{j_i}}F_X f_{i-1,\lambda}$ and apply $B$. This recovers $(X,Z,Q)$ and hence the full law.

For commuting operators, $(J_XJ_Z+\lambda I)F_X=F_X(KK^*+\lambda I)$ gives $S_\lambda=(J_XJ_Z+\lambda I)^{-1}J_XJ_Z$, a positive contraction. For the power comparison, sandwich by $F_X^*,F_X$ and take the order-preserving power $\theta=1/(1+\alpha)$ to obtain
\[
 a^\theta F_X^*F_X\ \le\ (KK^*)^\theta\ \le\ b^\theta F_X^*F_X.
\]
Order preservation follows by integrating the increasing operator functions $x/(s+x)$ against a positive multiple of $s^{\theta-1}\,ds$. The filter $(KK^*+\lambda I)^{-1}KK^*$ is contractive in the seminorm $\|(KK^*)^{\theta/2}f\|$. By the last display this proves the uniform bound on $\ran F_X$, hence everywhere.
\end{proof}

For example, common latent singular functions suffice, with arbitrary nonzero singular values. This includes standardized Gaussian measurements with nonzero correlations. Conditional expectation sends $\exp(sX-s^2/2)$ to $\exp(s\rho U-s^2\rho^2/2)$ in standardized coordinates, giving the same Hermite basis for both latent operators. The boundedness condition in Proposition~\ref{prop:filter} is a restriction on each candidate in the class.

%% file: repeats.tex
\section{How many readings should a second sample collect?}\label{sec:design}

A repeat of the same instrument supplies exactly the inner product in \eqref{eq:W} when the populations agree. In many designs the auxiliary population differs from the main one. Two readings then supply an inner product in a different space. We first find the threshold for the full continuous class. Section~\ref{sec:polycoverage} gives a second threshold for a smooth subclass that is generic in Section~\ref{sec:generic}.

In an additive error model with a real nonvanishing error characteristic function, \citet[eqs.~(2.1)--(2.3)]{DHM2008} use within-person differences to recover that function from its square. \citet[Section~2]{ZLW2026} apply this argument to pairs from a different population, assuming a common symmetric additive error law conditional on observed covariates. We allow the whole shape of the measurement density to vary with the true value. The information from two readings is then an operator. It is the action of this operator on the main sample's moment functionals that determines the role of population overlap.

Return to the binary interval model. Denote the main and auxiliary laws of $T$ by $\pi$ and $\nu$, respectively. Both are atomless with full support on $I$. They can be mutually singular. The main sample measures $(X,Y,Z)$, and the auxiliary sample measures $r$ independent readings conditional on its own $T$, all using the main $X$ kernel $F$. The samples are independent. We take $F,G$ positive and continuous, complete in both directions for signed measures, and strictly ordered by likelihood ratios. For $s<t$, $K(v,t)/K(v,s)$ is strictly increasing in $v$, $K=F,G$. Require \eqref{eq:cal} and continuous strictly increasing $0<q<1$. These kernels need only be continuous, which permits arbitrary atomless full-support population pairs in the lower bound.

\begin{theorem}[Reading threshold]\label{thm:design}
For each given pair $(\pi,\nu)$ the minimum number of readings per auxiliary subject guaranteeing identification of the main joint law of $(T,X,Y,Z)$ over this class is
\begin{equation}\label{eq:threshold}
 r_{\min}(\pi,\nu)=
 \begin{cases}
  2,&\pi\ll\nu,\quad d\pi/d\nu\in L^2(\nu),\\
  3,&\text{otherwise}.
 \end{cases}
\end{equation}
The lower bounds hold even when both priors are known, with responses differing at any one point designated in advance. In each sufficient design there are estimators, independent of the priors, converging weakly almost surely to the joint law for each fixed model as both sample sizes tend to infinity. For each fixed model the response estimates converge almost surely, uniformly on every compact subinterval of the interior.
\end{theorem}

The first line is a class-wide conclusion under the indicated coverage condition. Particular data may already identify a model without any repeat. A count of two means that each auxiliary subject supplies a pair, with no need for matching across samples. Three readings permit use of just the first conditional moment of the last reading. The consistency assertion is pointwise in the model. Proposition~\ref{prop:nonuniform} shows that even supplying both proxy kernels does not give uniform consistency over the class.

\subsection{Approximating a bridge in the repeat norm}\label{sec:repeatbridge}

For a continuous test $f$ on $X$ the pair supplies the norm
\[
 \|f\|_R^2=\EE_\nu[f(X_1)f(X_2)]
                =\|F_Xf\|_{L^2(\nu)}^2 .
\]
Write $\|\ell\|_{R,*}=\sup_{\|f\|_R\le1}|\ell(f)|$ and put
$\ell_e(f)=\EE_\pi[f(X)e(Y,Z)]$ for bounded $e$. If
$w=d\pi/d\nu\in L^2(\nu)$, then
\begin{equation}\label{eq:dual}
     \|\ell_e\|_{R,*}
       =\|w\,\EE_\pi[e(Y,Z)\mid T]\|_{L^2(\nu)} .
\end{equation}
We need a version that applies even when the two populations are
singular. For a finite signed measure $\lambda$ on $I$ put
$L_\lambda(f)=\int F_X f\,d\lambda$. Then
\begin{equation}\label{eq:signed-cost}
 \|L_\lambda\|_{R,*}^2=
 \begin{cases}
  \displaystyle\int h^2\,d\nu,&\lambda=h\nu,\quad h\in L^2(\nu),\\
  \infty,&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed $F_X C(I)$ is dense in $L^2(\nu)$, since any orthogonal vector
gives a signed measure annihilating $F$. A bounded functional therefore
has a Riesz representative $h$ in $L^2(\nu)$ with the stated norm.
Then $F$ mixes $\lambda$ and $h\nu$ to the same measure. Injectivity
gives equality. Conversely a density $h$ gives exactly this norm by
density of the range. Taking $\lambda=\EE_\pi[e\mid T]\pi$ proves
\eqref{eq:dual}.

Consider the observable error of using $a(Z)$ to replace $Yb(Z)$,
\[
  \Delta(b,a)=\|\ell_{Yb(Z)-a(Z)}\|_{R,*},\qquad a,b\in C(I).
\]
We measure the difference directly because its two terms may each
have infinite dual norm.

\begin{proposition}[Approximate bridges]\label{prop:residual}
The main law and the auxiliary pair law identify the full main joint
law among all models of Theorem~\ref{thm:design} if
\begin{equation}\label{eq:residual}
       \inf_{a\in C(I)}\Delta(b,a)=0\qquad\text{for every }b\in C(I).
\end{equation}
A single procedure attains both almost sure convergence conclusions of
Theorem~\ref{thm:design} at every model satisfying \eqref{eq:residual}.
\end{proposition}
\begin{proof}
Start with $b_0\in C(I)$ and choose $b_1,\ldots,b_k$ successively with
$\Delta(b_{i-1},b_i)<\epsilon/k$. By \eqref{eq:signed-cost}, in every
representation there are $h_i\in L^2(\nu)$ such that
\[
       (qF_Z b_{i-1}-F_Z b_i)\pi=h_i\nu,\qquad
                \|h_i\|_2=\Delta(b_{i-1},b_i).
\]
Multiplying by $q^{k-i}$ and summing gives
\begin{equation}\label{eq:approxbridge}
 \begin{aligned}
 \left|\EE_\pi[f(X)\{b_0(Z)q(T)^k-b_k(Z)\}]\right|
 &=\left|\sum_{i=1}^k\int (F_Xf)q^{k-i}h_i\,d\nu\right|\\
 &\le\|f\|_R\sum_{i=1}^k\Delta(b_{i-1},b_i).
 \end{aligned}
\end{equation}
The same tests work in all representations. Their values of
$\EE_\pi[f(X)b_0(Z)q(T)^k]$ lie within $\epsilon\|f\|_R$ of the
same observable moment $\EE_\pi[f(X)b_k(Z)]$. Product approximation determines the law of $(X,Z,Q)$
for $Q=q(T)$. Calibration and strict increase give
$\delta T=\EE[X\mid Q]$. Conditional independence supplies the
binary response with probability $Q$.

For estimation we reverse the direction. We replace $Yf(X)$
by a test of $X$ with bounded repeat norm, matching its moments
against tests of $Z$. This uses the sample pair to estimate a norm
directly. The approximations on $Z$ then control the error of these
replacements through the same dual inequality.
Sections~\ref{sec:fit}--\ref{sec:lawfit} construct the estimator and prove convergence.
\end{proof}

\paragraph{The two-reading upper bound in Theorem~\ref{thm:design}.}
By separation of finite signed measures, $F_Z C(I)$ is uniformly
dense in $C(I)$. When $w\in L^2(\nu)$, approximate $q F_Z b$ uniformly
by $F_Z a$. Equation~\eqref{eq:dual} bounds the error by
$\|w\|_2\|q F_Z b-F_Z a\|_\infty$, proving \eqref{eq:residual}.
The argument also applies to a bounded response with a continuous,
strictly increasing conditional mean in $[0,1]$ when recovering
$(X,Z,Q,T)$.

\subsection{Why the third reading helps}

Use the auxiliary triple as a separate experiment, with $X_1,X_2$ as proxies and $(1+X_3)/2$ as response. The first two readings themselves give the repeat inner product, and the conditional mean $(1+\delta T)/2$ is known and separates points. The preceding argument with both populations $\nu$ identifies the joint law of $(T,X_1)$ in that population. Continuity and full support give $F$ everywhere. For any event of $(Y,Z)$ in the main population, the corresponding submeasure of $T$ is then determined by the submeasure of $X$, since $F$ separates signed measures. This identifies the main law without a density ratio.

For estimation one must turn an estimated auxiliary joint law into a uniformly consistent estimate of $F$. Stochastic order and calibration yield, with $W_1$ the Wasserstein distance for absolute cost,
\begin{equation}\label{eq:wasser}
                 W_1(F_s,F_t)=\delta |s-t| ,
\end{equation}
where $F_t$ denotes the probability law with density $F(\cdot,t)$. Indeed the increasing likelihood ratio implies stochastic order by the single crossing of the two densities. In the common quantile coupling the difference has a constant sign, and the mean difference is a lower bound for every coupling. This gives the compactness required in Appendix~\ref{sec:designproof}.

\subsection{Can the researcher decide how many readings to collect?}
\label{sec:coverage-test}

\paragraph{A population diagnostic.}
Define the coverage cost $C_*=\|\ell_1\|_{R,*}^2$. Applying
\eqref{eq:signed-cost} to $\lambda=\pi$ gives
\begin{equation}\label{eq:cost}
 C_*=\sup_{0\ne f\in C(I)}
        \frac{(\EE_\pi f(X))^2}{\EE_\nu[f(X_1)f(X_2)]}
    =\begin{cases}
       \int (d\pi/d\nu)^2\,d\nu,&\pi\ll\nu,\\
       \infty,&\text{otherwise}.
      \end{cases}
\end{equation}
The denominator is positive for nonzero $f$ by reverse completeness,
continuity and full support. To illustrate, take $\pi=\mu$ and
$d\nu_\alpha=(1+\alpha)|t|^\alpha d\mu$ for $\alpha\ge0$. The
populations are equivalent for every $\alpha$, but
\[
 C_*=\frac{1}{1+\alpha}\int_0^1 t^{-\alpha}\,dt
     =\begin{cases}(1-\alpha^2)^{-1},&0\le\alpha<1,\\
                    \infty,&\alpha\ge1 .
       \end{cases}
\]
A sufficiently deep deficit of auxiliary subjects near a single
latent value changes the guaranteed number of readings.

\begin{proposition}[Testing coverage]\label{prop:testing}
For every prespecified finite $C\ge1$, the main data and auxiliary pairs
permit a pointwise consistent test of $C_*\le C$ against $C_*>C$.
In contrast, there is no test of $C_*<\infty$ against $C_*=\infty$
consistent at every model, even with direct finite samples of the
latent variables from both populations.
\end{proposition}

\begin{proof}
Take a countable uniformly dense list of nonzero tests in the unit
ball of $C(I)$, starting with one. By homogeneity and continuity the
supremum in \eqref{eq:cost} is unchanged. For the first $n$ tests use
$n$ observations per sample to form empirical means $m_j$ of $f_j(X)$
and $s_j$ of $f_j(X_1)f_j(X_2)$. Given $0<\varepsilon<1$, set
\[
 t_n=\sqrt{\frac{2}{n}\log\frac{4n(n+1)^2}{\varepsilon}},
 \qquad
 \underline C_n=
    \max_{j\le n}\frac{(|m_j|-t_n)_+^2}{(s_j)_++t_n}.
\]
Hoeffding's inequality and a union bound give simultaneous errors
at most $t_n$ except with probability $\varepsilon/(n+1)^2$.
Consequently $\underline C_n\le C_*$ for all $n$ with probability
at least $1-\varepsilon$, and eventually almost surely. Each fixed
ratio converges almost surely to its population value. Taking the
supremum gives $\underline C_n\to C_*$ almost surely, including
divergence when $C_*=\infty$. Rejecting a fixed bound when
$\underline C_n>C$ proves the first claim, including at equality.

For the second claim fix $\pi=\mu$ and all conditional laws, and
vary $v=d\nu/d\mu$ over probability densities positive almost
everywhere. This space is Baire in $L^1(\mu)$. Indeed the probability
densities form a closed set and positivity almost everywhere is the
$G_\delta$ condition $\sup_k\int\min(kv,1)\,d\mu=1$.
Both finiteness and divergence of $\int v^{-1}\,d\mu$ are dense.
Mix in a small uniform component for finiteness. For divergence
replace $v$ by $|t|$ on a small interval about zero and renormalize.
Each finite-sample rejection probability is continuous in $v$ by
total variation, even when the latent draws are observed. Their
pointwise limit cannot be the everywhere discontinuous indicator
of divergence, by the Baire continuity theorem.
\end{proof}

\paragraph{Design with unknown coverage.}
The distinction is between a prespecified bound and the existence of
some finite bound. A researcher can use the lower confidence sequence
to flag violation of a chosen bound. There is no need to decide
finiteness to obtain a consistent design. Before measuring anyone,
partition auxiliary arrivals into successive blocks of lengths
$1,2,4,8,\ldots$. Independently choose one subject uniformly in each
block for a third reading. Retain the triples from completed blocks.
By arrival $N$ their number is $\lfloor\log_2(N+1)\rfloor$.
The retained triples form an i.i.d.\ sequence, so the triple procedure
of Theorem~\ref{thm:design} is strongly consistent even though the
share receiving a third reading tends to zero. Any nested selection
independent of the data with diverging count works the same way.

If coverage fails, even adaptive selection from the observed pairs
cannot give a class-wide consistency guarantee with a bounded number
of third readings. To see this, take the two models from the
two-reading lower bound in Appendix~\ref{sec:designproof}. Couple
their main data, all pairs and the selection randomization identically.
On matching histories the same subject is chosen. The conditional
density of its next reading is a posterior mixture of densities
bounded below by a common $c>0$ relative to $\mu$, so that reading
can be coupled to agree with probability at least $c$. If a budget
of $M$ extra readings holds along a subsequence, the complete
records agree with probability at least $c^M$ along it. Consistency
at a point where the responses differ would give a consistent test
between these two models, contradicting this common mass.

\subsection{Why coverage is sharp}\label{sec:sharp-coverage}

The necessity proof matches both main arrays and the entire repeat Gram matrix. When coverage fails we choose a latent coordinate in which each nonzero linear combination of any finite list of main moment constraints is discontinuous in the auxiliary $L^2$ norm. One can then match those constraints at arbitrarily small norm cost, reserving enough freedom to complete an isometry for the repeat Gram matrix. The construction, the separate one-reading lower bound, and the consistency proofs appear in Appendix~\ref{sec:designproof}.

The threshold can be sharp even for equivalent populations with entire kernels. Take $\pi=\mu$ and give $\nu$ density proportional to
$\operatorname{dist}(t,\{0\}\cup\{2^{-n}:n\ge1\})$ relative to $\mu$. Then $d\pi/d\nu$ is in every $L^p(\nu)$, $1\le p<2$, since each gap of length $l$ contributes a constant times $l^{2-p}$ to its $p$th power integral. Square integrability fails near every isolated zero. A nonzero analytic function cannot vanish at all these points. The construction in Appendix~\ref{sec:designproof} therefore works in the original coordinate and gives entire proxy kernels and responses.

\Needspace{19\baselineskip}
\subsection{A sharp threshold under approximation in derivatives}\label{sec:polycoverage}

Ordinary completeness lets tests of $Z$ approximate continuous
functions of $T$. Approximating their derivatives as well lets us
fit the bridge exactly at a finite list of points and control its
error nearby. This changes the threshold from square integrability
of the density ratio to square integrability after multiplication
by a polynomial.

\begin{theorem}[Coverage after polynomial weighting]\label{thm:polycoverage}
Fix the two priors as in Theorem~\ref{thm:design}. Restrict the true
models to smooth $F,G,q$ with $F_Z C(I)$ dense in $C^r(I)$ for every
integer $r\ge1$. Two readings guarantee identification throughout
this class if and only if
\begin{equation}\label{eq:polycost}
     p\,\pi=h\,\nu\quad\text{for some nonzero real polynomial }p
                       \text{ and some }h\in L^2(\nu).
\end{equation}
The minimum is two when \eqref{eq:polycost} holds and three otherwise.
The minimum is unchanged for the subclass with entire kernels and
responses. The upper bounds allow arbitrary continuous competitors
as in Theorem~\ref{thm:design} and give the almost sure convergence
conclusions there. The lower bounds allow known priors.
\end{theorem}
\begin{proof}
First suppose \eqref{eq:polycost} holds. We may discard factors
bounded away from zero on $I$. Denote the remaining distinct roots
by $t_j$ and their multiplicities by $r_j$. With no roots we have
the first case of \eqref{eq:threshold}, handled by Theorem~\ref{thm:design}. Otherwise put $r=\max_j r_j$. Given $b\in C(I)$,
write $u=qF_Z b$. For each $\eta>0$ there is an $a\in C(I)$ with
\[
 \|u-F_Z a\|_{C^r}<\eta,\qquad
 (u-F_Z a)^{(l)}(t_j)=0\quad(0\le l<r_j).
\]
Indeed the map recording these derivatives is continuous and onto
a finite-dimensional space by polynomial interpolation. Its image on
the dense linear range is the whole space. Correcting a sufficiently
good approximant by a fixed linear right inverse with values in the
range proves the claim.

Taylor's formula near each root and division away from the roots
give $\|(u-F_Z a)/p\|_\infty\le C_p\eta$, using the continuous
extension at the roots. Thus
$(u-F_Z a)\pi=((u-F_Z a)/p)h\nu$, and \eqref{eq:signed-cost} gives
$\Delta(b,a)\le C_p\eta\|h\|_2$. Apply Proposition~\ref{prop:residual}.
For this direction it suffices to add just two assumptions to the
continuous model. We need $q\in C^r(I)$ and $F_Z C(I)$ dense in
$C^r(I)$ as a subspace.

If \eqref{eq:polycost} fails, no nonzero function analytic on a
neighborhood of $I$ can replace $p$ in it. Such a function is the
product of its finitely many zero factors on $I$ and a function
bounded away from zero there. Thus Lemma~\ref{lem:stretch} holds
with $\xi(t)=t$. The two-reading counterexample in
Appendix~\ref{sec:designproof} then has entire kernels and responses.
Its $Z$ coefficient lists span all polynomials, which continuous
Legendre tests extract up to nonzero scales. This gives density at
every derivative order. The one-reading construction in the same
appendix also gives that density. Three readings always suffice by
Theorem~\ref{thm:design}.
\end{proof}

\paragraph{Power-law deficits.}
For $\pi=\mu$ and $d\nu_\alpha=(1+\alpha)|t|^\alpha d\mu$ one can
take $p(t)=t^r$ whenever $\alpha<2r+1$. Matching the derivatives
through order $r-1$ gives $|u(t)-F_Za(t)|\le\eta |t|^r/r!$, hence
\[
  \Delta(b,a)^2\le
    \frac{\eta^2}{(r!)^2(1+\alpha)(2r+1-\alpha)} .
\]
At $\alpha=1$ first derivatives suffice, with no lower bound on
$q'$. The same interpolation handles finitely many locations of low
coverage. In the analytic example of Section~\ref{sec:sharp-coverage}
a polynomial would need to vanish at infinitely many points, so
three readings remain necessary for a guarantee.

\Needspace{16\baselineskip}
\begin{corollary}[Generic recovery with a pair]\label{cor:genericpair}
Take either fixed-uniform-prior space in Section~\ref{sec:generic}
with strict MLR on both kernels. On one comeager set the main law
has the local alternatives of Theorem~\ref{thm:generic} with $L=H$
and no repeat summaries. On that same set, for every atomless
full-support auxiliary prior, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The polynomial condition \eqref{eq:polycost} holds with $\pi=\mu$.
\item There is a nonzero pair $(b,a)\in C(I)^2$ with $\Delta(b,a)<\infty$.
\item The approximate bridge condition \eqref{eq:residual} holds.
\end{enumerate}
Whenever they hold, adding the $X$ pair law identifies the full main
joint law, and the infimum in \eqref{eq:residual} is unattained for
every nonzero $b$. In particular this recovery holds simultaneously
for every finite $\alpha\ge0$ in the power family.
\end{corollary}
\begin{proof}
For every positive integer $r$, rational polynomial $p$ and positive
integer $m$, the condition $\|F_Z b-p\|_{C^r}<1/m$ for some
$b\in C(I)$ is open. For fixed $b$ this follows by continuity, using
Cauchy estimates in the entire topology. For density apply
Lemma~\ref{lem:both} with the ordinary Legendre basis. At a fresh
$Z$ index $j$, insert $s_j(p+\lambda v)$ as in its list extension,
taking $\lambda$ small enough in $C^r$ while keeping the finite
independence conditions. The test $(2j+1)P_j/s_j$ extracts
$p+\lambda v$ exactly. Completing both kernels as in that lemma
preserves this coefficient, the strict inequalities and completeness.
Rational polynomials are dense in $C^r$ by approximating the highest
derivative and integrating. Take the countable intersection and apply
the upper bound in Theorem~\ref{thm:polycoverage}. This proves
(i) $\Rightarrow$ (iii), and (iii) $\Rightarrow$ (ii) follows by
taking $b=1$.

Intersect also with the comeager sets of Theorem~\ref{thm:generic}
and Corollary~\ref{cor:graph}. If $\Delta(b,a)=0$, then
$\EE[Yb(Z)-a(Z)\mid X]=0$. Thus $(-a,b)$ annihilates the observable
graph with output on $Z$, under integration against the reference
measure. Density of that graph forces $a=b=0$. This is precisely
where approximate bridges give information beyond the exact
equations of Section~\ref{sec:bridge}.

For (ii) $\Rightarrow$ (i), we show in Appendix~\ref{sec:noflat}
that, on a further comeager set, every nonzero test pair has residual
$qF_Z b-F_Z a$ with only finitely many zeros, all of finite order.
It is therefore a polynomial times a continuous function bounded
away from zero. If $\Delta(b,a)<\infty$, \eqref{eq:signed-cost}
gives \eqref{eq:polycost} by division by this function. None of the
comeager sets used here depends on the auxiliary prior.
\end{proof}

Thus outside \eqref{eq:polycost} every nonzero pair generically has
infinite error. This converse concerns the bridge criterion. The
necessity assertion for identification in Theorem~\ref{thm:polycoverage}
is a class-wide lower bound proved by two distinct representations.

\subsection{Transferring the repeat law by centering}\label{sec:transfer}

Without derivative approximation, one finite error can still
yield a new repeat law. Write $J_c=\Delta(1,c)^2=\|\ell_{Y-c}\|_{R,*}^2$
for $c\in[0,1]$. If $C_*=\infty$, at most one $c$ has finite $J_c$,
since the difference of two such functionals would make $\ell_1$ bounded.

\begin{proposition}[Transferring repeats between proxies]\label{prop:transfer}
Suppose $0<J_c<\infty$. The main law and the $X$ pair law determine
a repeat law for $Z$ in a population with latent distribution $\tau$.
Its repeat norm on $g\in C(I)$ is
\begin{equation}\label{eq:transfer}
 \|g\|_{R_Z}^2
   =\frac{\|\ell_{(Y-c)g(Z)}\|_{R,*}^2}{J_c}
   =\int (F_Zg)^2\,d\tau .
\end{equation}
If $g\mapsto\EE_\pi[g(Z)]$ is bounded in this norm, the full main
joint law is identified.
\end{proposition}
\begin{proof}
Apply \eqref{eq:signed-cost} to $(q-c)\pi$ to obtain
$(q-c)\pi=h\nu$ with $\int h^2\,d\nu=J_c$. Set $\tau=h^2\nu/J_c$.
Conditional independence gives
$\ell_{(Y-c)g(Z)}=L_{(F_Z g)h\nu}$, so another application of
\eqref{eq:signed-cost} gives \eqref{eq:transfer}.
Polarization recovers every cross moment
of the pair. Since $q$ is strictly increasing and $\pi$ atomless,
$\{q=c\}$ is $\pi$-null. Consequently $\pi\ll\nu$, and for
$w=d\pi/d\nu$ we have $h=w(q-c)$ and $\pi\ll\tau$.
Thus $\tau$ is atomless with full support.

With the repeat norm from \eqref{eq:transfer}, the dual cost of the
main $Z$ marginal is observable by \eqref{eq:cost} with the proxy
roles exchanged. It equals
\begin{equation}\label{eq:secondcost}
        \int (d\pi/d\tau)^2\,d\tau
          =J_c\int_{\{w>0,\ q\ne c\}} \frac{d\nu}{(q-c)^2}.
\end{equation}
If this cost is finite, the two-reading argument in Section~\ref{sec:repeatbridge} starting with
tests on $X$ and using the $Z$ repeat norm recovers $(Z,X,q(T))$.
Calibration still gives $\delta T=\EE[X\mid q(T)]$. Both the
transferred law and the finiteness test depend only on the common
data, so every admissible competitor gives the same reconstruction.
\end{proof}

\begin{corollary}[A local deficit of auxiliary observations]\label{cor:localcost}
Return to $d\nu_\alpha=(1+\alpha)|t|^\alpha\,d\mu$.
Let $\pi=\mu$, $\nu=\nu_\alpha$, $1\le\alpha<3$, and suppose $q$
is Lipschitz near zero. The main law and the auxiliary pair law
identify $q(0)$ among continuous models with priors $(\mu,\nu_{\alpha'})$,
$\alpha'\ge1$. There is a strongly consistent estimator of $q(0)$
which does not use $\alpha$.

If also $|q(t)-q(0)|\ge b|t|$ near zero for some $b>0$, then among
\emph{all} models of Theorem~\ref{thm:design}, allowing both priors
to vary, the same data identify $q(0)$ at $\alpha=1$ and the full
main joint law at $1<\alpha<3$.
\end{corollary}
\begin{proof}
By \eqref{eq:signed-cost},
\begin{equation}\label{eq:center}
           J_c=\frac{1}{1+\alpha}
              \int |q(t)-c|^2 |t|^{-\alpha}\,d\mu(t).
\end{equation}
This diverges for $c\ne q(0)$ by continuity. At $c=q(0)$ the
integrand is $O(|t|^{2-\alpha})$ near zero, so $J_c$ is finite.
Any continuous competitor in the stated prior family must have this
same value at zero, by the divergence argument. See
Appendix~\ref{sec:pointestimate} for the estimator. The construction
in Lemma~\ref{lem:stretch} allows the response to approach its central
value more slowly than linearly, which explains the role of continuity
alone in the lower bound.

For $\nu_\alpha$ and $c=q(0)$ we have $J_c>0$ by strict increase.
Under the lower slope bound the integrand in \eqref{eq:secondcost},
expressed relative to $\mu$, is $O(|t|^{\alpha-2})$ near zero. Away from zero the denominator stays positive.
Proposition~\ref{prop:transfer} now gives full identification for $1<\alpha<3$. For example, at
$\alpha=2$ with $q(t)=1/2+t/8+t^2/32$, the new population has density
proportional to $(4+t)^2$ relative to $\mu$. The deficit disappears.

\paragraph{The endpoint.}
At $\alpha=1$ the cost in \eqref{eq:secondcost} is infinite by the
Lipschitz upper bound. Write $\rho$ for the measure on the right,
$d\rho=J_c\ind_{\{w>0,\ q\ne c\}}(q-c)^{-2}\,d\nu$, with density
set to zero off the indicated set. In the same repeat norm for $Z$,
the squared dual norm of $g\mapsto\EE_\pi[g(Z)X]$ is
$\delta^2\int t^2\,d\rho$ by calibration and \eqref{eq:signed-cost}.
This is finite by the lower slope bound. Thus in every competing
representation $\rho$ has infinite mass but finite second moment.
Every neighborhood of zero must have infinite mass, forcing
$q(0)=c$ by continuity.
\end{proof}

%% file: implications.tex
\Needspace{10\baselineskip}
\section{Implications for existing models}\label{sec:applications}

A failure of a general uniqueness argument raises two distinct questions about its applications. Do the additional assumptions exclude competing representations? If they do, can one recover the specific target without the general argument? Table~\ref{tab:applications} summarizes the results. The applications appendix gives the constructions, the correspondence with the original variables and the proofs of the sufficient conditions.

\begin{table}[htbp]
\caption{Identification claims examined in the applications appendix}\label{tab:applications}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}p{.325\linewidth} X r@{}}
\toprule
Model and result & Conclusion for the specified target & Section\\
\midrule
\citet{CHS2010}, Theorem 2
& Three calibrated measurements can leave even the fourth moment of the factor undetermined. & \ref{app:chs}\\
\citet{AB2016}, Proposition 2.1
& The general three-period claim fails. Polynomial moment restrictions give a separate positive result. &\ref{app:panel}\\
\citet{CCH2010}, Theorem 2.1
& A full-space right inverse and dense range have different implications. The dense-range version admits a counterexample. &\ref{app:cch}\\
\citet{HuShum2012}, Theorem 1 and corollaries
& Stationary models can have the same law for the entire observed process and different hidden transitions. &\ref{app:dynamic}\\
\citet{HSS2022}, Theorem 2.1
& An independent additive disturbance permits a direct deconvolution proof. &\ref{app:hss}\\
\citet{Schennach2013}, Theorem 3.1
& A bounded design admits ambiguity even with known errors. A support and tail condition restores identification. &\ref{app:berkson}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{How much of the factor distribution can change?}
In the skill measurement model of \citet{CHS2010}, the distribution of
a factor is a target in its own right. To see why three observations
might leave a particular moment undetermined, suppose all three means
are calibrated to $U$. For distinct measurements $Z_i$, conditional
independence gives
\[
       \EE[Z_1]=\EE[U],\qquad \EE[Z_1Z_2]=\EE[U^2],\qquad
       \EE[Z_1Z_2Z_3]=\EE[U^3].
\]
Repeating an index in the product introduces an unknown conditional
second moment of that measurement. Lemma~\ref{app:prior} shows that
the full distribution of the three measurements need not resolve the
fourth moment. For $U=\delta T$, the two factor laws are induced by
$d\mu$ and $(1+P_4/2)d\mu$ on $T$, and the fourth moments of $U$
differ by $4\delta^4/315$. Both systems are complete. The additive
specification used for the empirical analysis discussed by
\citet[p.~896]{CHS2010} has a separate identification argument.

\Needspace{14\baselineskip}
\paragraph{Can a longer panel distinguish the states?}
In the model of \citet{HuShum2012}, the data may include a long
sequence of observations on the same individual. One might expect
later observations to distinguish states left unresolved by four
periods. Theorem~\ref{app:all} constructs two strictly stationary
models with the same law for every finite observation window. The
hidden state is scalar and continuous. At a fixed location within
each of three disjoint state intervals, all posterior probability
vectors over the intervals, as the observed past varies, lie in a
two-dimensional linear space. The direction orthogonal to that space
allows a change in the transition whose effect averages to zero for every
observed history. In a second comparison even the one-step observation
kernel and stationary distribution are held fixed. The extra
completeness condition in \eqref{app:past} rules out precisely such
unseen directions. Proposition~\ref{app:dynpositive} combines it with
observable bridges to recover the transition.

\paragraph{Which additional assumptions matter?}
The other applications use three distinct sources of information.
Polynomial conditional moments in a panel can make an entire sequence
of bridge equations solvable by finite matrices. In a two-sample
model it is the ability to transfer tests across four observed
densities that permits recovery. Finally, independent additive disturbances can provide information absent from a general three-measurement experiment. The relevant operations are Fourier division and identification of a common location shift. In the Berkson case the available translations are limited by the support of the design. This issue persists even if the three error laws are supplied. These examples make the role of the design explicit, just as a genuine repetition supplies the missing inner product in \eqref{eq:W}.

%% file: finite.tex
\section{Matching finite collections and additional readings}\label{sec:finite}

\subsection{Sufficiency in the compatibility criterion}\label{sec:targetproof}

We first record a finite interpolation fact that allows constraints such as $\int f g\,d\nu=c$ to remain exact when a new column is introduced.

\begin{lemma}\label{lem:interp}
Let $D$ be a finite-dimensional subspace of $C(I)$ and $r_1,\ldots,r_b$ independent continuous functions. Impose finitely many consistent integral constraints on a polynomial $p$, given by atomless signed measures. Within that affine space the choices for which $pr_1,\ldots,pr_b$ are independent modulo $D$ are uniformly dense. Any continuous solution of the constraints can be approximated by such polynomials.
\end{lemma}
\begin{proof}
Choose disjoint evaluation sets on which a basis of $D$ and the list of $r_i$, respectively, have invertible evaluation matrices. After dropping dependent constraints, the integral functionals together with point evaluations at these sets are independent on polynomials by the uniqueness of measures and uniform approximation. One may thus set $p$ to zero on the first set and one on the second. This makes the block evaluation matrix invertible. On a line to this particular solution its determinant has only finitely many zeros. For continuous solutions first approximate by polynomials and correct the finitely many integral errors with a fixed linear right inverse.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:targets}]
Assume the conditions for the HS class. Put $V_s=J_s W$. Its elements have integral zero under $\nu_s$, since $M_s$ is common and $W$ is generated by relations of the various targets. Also
\[
              V_s\cap\spn(1,t)=0 .
\]
Indeed if $J_sw=J_se$ with $w\in W$ and $e\in E$, then $e\in W\cap E$. Choose a common subset of the response coordinates forming a basis $r_{s,1},\ldots,r_{s,b}$ of their span in each model. This is possible because $L_s$ is common, which also gives common coefficients for restoring all remaining coordinates.

Start polynomial lists with $f_{0,s}=1,f_{1,s}=t,g_{0,s}=1$. The invariants are
\begin{enumerate}[label=(\roman*)]
\item all vector integrals $\int f_{i,s}g_{j,s}q_s\,d\nu_s$ agree across $s$,
\item the functions $g_{j,s}r_{s,l}$ are independent and $g_{j,s}\perp V_s$,
\item the $f_{i,s}r_{s,l}$ for $i\ge2$ are independent modulo $\ran J_s$.
\end{enumerate}
Initially these follow from equality of $M_s$, zero means of $V_s$ and the choice of basis.

When adding an $f$, let a designated model choose first. Against the old $g$ columns times the response basis the pairing map is onto in every model by (ii). Use Lemma~\ref{lem:interp} for (iii), adjoining the previous products to $\ran J_s$ in that lemma. When adding a $g$, the leader imposes orthogonality to its $V_s$. Its desired integrals against the first two rows give a linear functional on $(a,b)$ vanishing on $W$. Consequently the requested low integrals annihilate every $R_s$ and are attainable on every side. Any resulting solution is automatically orthogonal to $V_s$. Condition (iii) gives freedom to fit all remaining rows, and Lemma~\ref{lem:interp} maintains (ii).

Cycle through models and sides, asking the leader to approximate a countable dense sequence at all rational tolerances. The approximation spaces on the two sides are $C(I)$ and
\[
        C_s^0=\{g\in C(I):\ip{g}{v}_{\nu_s}=0\quad(v\in V_s)\},
\]
respectively. Thus the $f$ span is uniformly dense in $C(I)$ and the $g$ span is uniformly dense in $C_s^0$. Both lists are independent. Moreover the $f$ list is independent modulo $V_s$. For a relation, first use (iii) and the fact that $1$ is in the response span, then use $V_s\cap\spn(1,t)=0$.

Encode as in Lemma~\ref{lem:tail}. Use $1+3\delta xt$ on the calibrated side. A sufficiently small $C^2$ tail gives strict MLR since for this leading kernel
$F F_{xt}-F_x F_t=3\delta>0$. All scales are common across the finitely many models. The resulting observable law is common by (i). The annihilator of $C_s^0$ among finite measures consists exactly of $v\,d\nu_s$ with $v\in V_s$, by factoring a functional through the finite list of constraints. Hence $\ker A_{Z,s}=V_s$.

On the $X$ side include a basis of $V_s$ in every prefix when computing the coordinate constants in Lemma~\ref{lem:tail}. If $\EE[b(X)\mid T]$ belongs to $V_s$, subtract that element before applying the tail bound. All Legendre moments of $b$ vanish. Thus $\EE[b(X)\mid Z]=0$ implies $b=0$, giving the required HS injectivity. Ordinary tail control gives the other reverse injectivity. If all $R_s$ agree, then so do their restrictions $L_s$, $W\cap E=0$, and $V_s=0$ for every $s$. This proves sufficiency for the two-proxy class as well.
\end{proof}

\subsection{Finitely many complete measurements}

\begin{proof}[Proof of Theorem~\ref{thm:many}]
Choose $\alpha_j>0$ linearly independent over $\mathbb Q$ together with $1$ and set $w_j=e^{\alpha_j t}$. Write $q_1=1/2+e^t/16$ and $q_2=q_1+p$ for a small nonzero polynomial perturbation to be chosen. Each measurement has a list of latent functions in each model. Our matching requirement is equality of the integral of every product formed by taking one entry from each list, including the constant option.

The response list starts with $1,q_s$ and draws further entries from $q_s\R[q_s]$. For (i), each proxy list starts with $1,t,\ldots,t^\ell$ and draws further entries from $w_j\R[w_j]$. For (ii), proxy one starts with $1,t$ and extends in $t\R[t]$, and each other proxy starts with $1,w_j$ and extends in $w_j\R[w_j]$. Choose $p$ orthogonal to every product of the initial proxy entries, a finite set of constraints. Shrink it to preserve $0<q_s<1$, $q_s'>0$. This matches the initial arrays.

The variables $t,q_s,w_1,\ldots,w_d$ are algebraically independent. For $t,e^t,w_1,\ldots,w_d$ this follows by grouping the terms of an exponential polynomial and comparing the largest exponent as $t\to\infty$. The substitution giving $q_s$ is invertible over the polynomial ring in $t$. Keep the selected functions within each extension space independent, counting any initial entries already in that space.

When extending one list in (ii), all products of the other lists are independent by tensoring independent polynomials in distinct indeterminates. In (i) first merge duplicates from products of the initial powers of $t$. Each extension entry in $w_j$ has zero constant coefficient in that variable. Thus distinct subsets of proxies using extension entries have disjoint monomial supports in the $w_j$. Within each subset independence follows as in (ii), with one additional factor $t^a$ indexed by total initial degree. All duplicate relations are the same in both models.

Every extension space is dense in $L^2(\mu)$. For $q_s$ and $w_j$ use injectivity, a positive lower bound and polynomial approximation. For $t\R[t]$, orthogonality of $h$ implies $th=0$. Consequently the finite pairing maps against the independent products are surjective with infinite-dimensional kernels. Take turns inserting the lowest missing positive power of the corresponding indeterminate on the leading side and matching the required integrals on the other. With the constant included each resulting list spans a uniformly dense space.

Encode each list by Legendre polynomials with common scales across the models. For the proxies in (i) also use the same scales through $\ell$. A leading term $1+avh_1(t)$ with $a>0$ small and $h_1'>0$ has positive cross determinant $a h_1'$. Use $a=1/4$ for calibrated proxies, and keep the remaining terms sufficiently small in $C^2$. The response means are common positive multiples of $q_s$. Orthogonality fixes the claimed proxy moments. Equality of all product integrals gives the same joint density.

For (ii), in Lemma~\ref{lem:tail} take $D_n$ simultaneously for the latent product lists of all groups, with each index at most $n$. The products are independent by the same argument. For a group kernel the sum of absolute sup norms outside the rectangular truncation is bounded by
$K_d\sum_{i>n}2^{-i-4}/D_{i-1}$, by singling out one tail factor and summing the other factors absolutely. The tail proof extracts all tensor Legendre moments of an annihilating measure on the group. They determine that measure. In the latent direction, marginalizing to a single member proves injectivity. Composition through the latent variable proves the claim for disjoint groups.
\end{proof}

\subsection{How many moments do finitely many bridges give?}

\begin{proposition}\label{prop:depth}
Let $r_X,r_Z\ge0$ and $m\ge1$ be integers. Observe two complete proxies and $m$ conditionally independent binary responses with common success probability $q$. Suppose there are known bounded tests $b_{V,k}$ with
$\EE[b_{V,k}(V)\mid T]=q(T)^k$ for $0\le k\le r_V$, $V=X,Z$, and $b_{V,0}=1$. Then the moments of $q(T)$ through $N=r_X+r_Z+m$ are identified. The next moment can differ even with a uniform prior, strict MLR, entire kernels, both proxies calibrated and the tests common to both models. When $r_X=r_Z$ one can also require the two proxies to share a kernel in one model and to have different kernels in the other.
\end{proposition}
\begin{proof}
The moment of order $a+b+c$ equals
$\EE[b_{X,a}(X)b_{Z,b}(Z)\prod_{j=1}^cY_j]$
for the permitted indices. For sharpness, fix any $\ell\ge1$ and let $q_1=1/2+e^t/16$. Choose a small polynomial $p$ with $q_2=q_1+p$ preserving all
\[
          \int t^a q_s^b\,d\mu\quad(0\le a\le 2\ell,\ 1\le b\le N)
\]
and changing $\int q_s^{N+1}\,d\mu$. The differential at zero, including the last moment, is given by pairing against $b t^a q_1^{b-1}$ and $(N+1)q_1^N$. Transcendence gives independence. Choose finitely many polynomial directions making this differential square and invertible, then use the inverse function theorem to change only the last coordinate. Strict inequalities survive.

Start each proxy list with $1,t,\ldots,t^\ell,q_s,\ldots,q_s^{r_V}$. Append only polynomials in $t$. Match the integrals of products of two entries times $q_s^k$, $0\le k\le m$. The initial equalities follow from the selected moments. When adding a column, multiply the other list by $1,q_s,\ldots,q_s^m$ and merge duplicate pure powers. The remaining list is independent by collecting powers of $q_s$ and using independence of the polynomial entries. Thus the construction of Lemma~\ref{lem:paired} works with these constraints. Scale the two lists as above starting with $1+vt/4$. If index $i$ represents $q_s^k$, the test $(2i+1)P_i/a_i$ works in both models. The probability of each binary vector is a polynomial in $q_s$ of degree at most $m$, giving equality of the data.

For equal depths keep one common list $h$ in the first model and two lists $f,g$ in the second. Add one entry to all three at each step. When $h$ leads, fit the new $f$ against the old $g$ using the new $h$ against the old $h$. Then fit the new $g$ against all $f$, including the new entry. The last required vector includes the integrals of the square of the new $h$ times $q_1^k$, which are now known. When $f$ leads, first fit $h$ against its old list and then fit $g$ as above. Interchange $f,g$ when $g$ leads. These are the same surjective linear systems. Use common scales for both proxies. If the second model also used a single kernel, the two $W$ operators in Theorem~\ref{thm:comparison} would both be the observed proxy cross operator. This contradicts the different moments. The result follows even though the data are exchangeable in the proxies conditional on any binary vector.
\end{proof}

%% file: category.tex
\section{Realizing nearby data and responses}\label{sec:category}

The proof of Lemma~\ref{lem:interior} separates finite constraints from
the infinite arrays of observed coefficients. First we choose coordinates
in which every prescribed summary depends on a finite square. Outside
the square we need to match \emph{every} entry of two arrays, with
control of how far the kernels move. We do this under a finite
independence condition at each stage. Approximation then restores
completeness and gives the required statement about the image closure.
We also use these constructions to classify fixed responses and to
prove density of identified models.

\subsection{Coordinates and finite independence}

On each observation interval take the functionals
$h\mapsto\int a h\,d\mu$ for all the single-variable tests $a$ on that
side in the prescribed summaries. Include mass on both sides, the
first moment on the $X$ side, and both tests of each repeat moment on the
$X$ side. After removing dependencies, denote the vector of functionals
by $\Lambda$. Its restriction to polynomials is onto by uniform density
and finite dimensionality. Choose a polynomial right inverse $J$.
Fix a common $N_0\ge2$ above all degrees used by the two right inverses.
With $S_0$ the Legendre projection through degree $N_0$, put
\[
 \Pi=S_0+J\Lambda(1-S_0),\qquad
 E_i=\begin{cases}
      P_i,&i\le N_0,\\
      P_i-\Pi P_i,&i>N_0 .
     \end{cases}
\]
Here $1-S_0$ denotes the complementary projection. Then $\Pi$ projects
onto the polynomials of degree at most $N_0$, $\Lambda\Pi=\Lambda$, and
$\Lambda E_i=0$ at all higher indices. Write
\[
 F(x,t)=\sum_i E_i^X(x)f_i(t),\qquad
 G(z,t)=\sum_j E_j^Z(z)g_j(t).
\]
The high coefficients are the ordinary Legendre coefficients. The
low polynomial on each side is obtained by applying $\Pi$ to the
kernel in its observation variable. Normalization and calibration give
$f_0=g_0=1$ and $f_1=3\delta t$. The functions $f_i,g_j$ include their
amplitudes. The coefficient arrays of the two observed densities in
the product basis are
\begin{equation}\label{eq:arrays}
       C_{ij}=\ip{f_i}{g_j}_\nu,\qquad
       D_{ij}=\ip{f_i}{qg_j}_\nu .
\end{equation}
The first density is that of $(X,Z)$, the second the subdensity at $Y=1$.
For the repeat summaries we retain the entire low Gram matrix
$\Gamma=(\ip{f_i}{f_j}_\nu)_{i,j\le N_0}$. All prescribed summaries are
linear in the entries of these arrays through $N_0$.

\paragraph{Seminorms and coefficient estimates.}
For an integer $R\ge2$ and functions of one or two variables write
$p_R$ for the supremum on the closed complex polydisc of radius $R$
in the entire case. In the smooth case take the maximum of the uniform
norms of all derivatives of total order at most $R$ on the real box.
These increasing families define the two topologies. In particular
$p_R$ controls the strict inequalities on the real box, by Cauchy's
estimates in the entire case. For products in the same variables
$p_R(hu)\le 2^R p_R(h)p_R(u)$, and for separate variables the factor
$2^R$ can be dropped.

Set $L_R=2R+1$. For either observation basis,
\begin{equation}\label{eq:obsbounds}
 p_R(E_i)\le c_R
 \begin{cases}
 L_R^i &\text{in the entire case},\\
 (i+1)^{2R} &\text{in the smooth case}.
 \end{cases}
\end{equation}
The same estimates for $P_i$ with $c_R=1$ follow from the three-term
recurrence and repeated Markov inequalities, respectively. The
corrections $\Pi P_i$ are uniformly bounded in each $p_R$ because
$\Pi$ is bounded on $C(I)$ and its range has fixed finite degree.

If $h_{ij}$ are the product-basis coefficients of a data density $h$,
then for integers $R'\ge2$ and $m\ge1$ we have
\begin{align}
 |h_{ij}| &\le c_{R'}(i+1)(j+1) (R')^{-i-j} p_{R'}(h)
                 &&\text{in the entire case},\label{eq:entirecoeff}\\
 |h_{ij}| &\le c_m(i+1)^{1-2m}(j+1)^{1-2m}p_{4m}(h)
                 &&\text{in the smooth case}.\label{eq:smoothcoeff}
\end{align}
Indeed the ordinary coefficient functional at $i$ has norm at most
$2i+1$ on $C(I)$ and kills all powers below $i$. Apply it to the
Taylor series, whose coefficients are bounded by Cauchy's estimate,
and sum the geometric tails in both variables. In the smooth case
apply $-\partial_v((1-v^2)\partial_v)$ $m$ times in each high-index
variable. Integration by parts gives the factor $[i(i+1)]^{-m}$ in
the first variable and the corresponding factor in the second, with
no boundary terms. The resulting differential operator has order at
most $4m$. Low coefficient functionals are bounded on $C(I)$, so
finitely many low indices are covered by increasing the constants.
These bounds apply to signed densities as well.

The same one-variable arguments give convergence of the kernel
expansions in every $p_R$. For a latent disc of radius $R$ one may use
any observation radius $R'>L_R$ in the coefficient estimate, bounding
the kernel on the polydisc of radius $R'$. For derivatives in the
latent variable up to order $R$ use the kernel seminorm $p_{2m+R}$
with $m>R+1$.
Together with \eqref{eq:obsbounds} this gives absolute convergence.
The sums represent the original functions by Legendre completeness
on the real interval and the definition of $\Pi$. In particular the
coefficient functionals are continuous, and the data expansions
converge in the corresponding topology by
\eqref{eq:entirecoeff}--\eqref{eq:smoothcoeff}.

\paragraph{An auxiliary model space.}
Replace the two completeness conditions on each kernel by the requirement
that for every $n$ the lists
\begin{equation}\label{eq:doubled}
        (f_i,qf_i)_{i=0}^n,\qquad (g_j,qg_j)_{j=0}^n
\end{equation}
are each linearly independent. Call the resulting space $\mathcal X$,
retaining the other conditions including any specified slice. Each
finite independence condition is open by the Gram determinant. By
duality, separation of measures in one variable is equivalent to uniform
density in $C(I)$ of the span of the kernel sections in that variable.
Approximating rational polynomials to all positive rational tolerances
expresses this as a countable intersection of open conditions.
The equality restrictions are closed and the strict inequalities open.
Thus $\mathcal X,\mathcal M$ and the corresponding fixed-response kernel
spaces are $G_\delta$ subsets of separable Fr\'echet spaces and are Polish.

\begin{lemma}[Completeness and finite independence]\label{lem:both}
The intersection $\mathcal X\cap\mathcal M$ is dense and comeager in
each of the two spaces. The same is true if we also require for
$K=F,G$ and finite signed measures $\xi_0,\xi_1$ on $I$ that
\begin{equation}\label{eq:doublemeasure}
 \int K(v,t)\,d\xi_0(v)+q(t)\int K(v,t)\,d\xi_1(v)=0
 \quad(t\in I)\quad\Longrightarrow\quad \xi_0=\xi_1=0 .
\end{equation}
For a starting point in $\mathcal X$, the approximations can keep
$\nu$ and $q$ fixed.
\end{lemma}
\begin{proof}
Truncate both kernels at $N\ge N_0$ large enough to preserve the
strict inequalities and stay inside a given ambient neighborhood.
All specified summaries are unchanged. Starting in $\mathcal X$, we
already have \eqref{eq:doubled} through $N$. Starting in $\mathcal M$,
each undoubled list is independent. Indeed the coefficient functionals
on $C(I)$ are finite signed measures biorthogonal to the $E_i$.
A dependence would give a nonzero measure annihilating the kernel.

\paragraph{Obtaining independence of the two doubled lists.}
In the latter case perturb $q$ by a small polynomial preserving
$\int f_i g_j q\,d\nu$ for all $i,j\le N$. Choose two disjoint sets
of $N+1$ points on each of which the evaluation matrix of the $f_i$ is
invertible, and two more such sets for the $g_j$. Independence gives
invertible evaluations, and continuity permits avoiding finitely many
points. There exists a polynomial perturbation preserving the specified
integrals and setting the new response to zero on each first set and
one on each second set. Indeed, point evaluations are independent
modulo the integral constraints, which are absolutely continuous
measures. This remains true on polynomials by uniform density. At this
endpoint each doubled evaluation matrix is block triangular after
ordering the columns, with invertible diagonal blocks. On the line to
it, arbitrarily small perturbations avoid the finitely many determinant
zeros and preserve the strict inequalities.

\paragraph{Extending and scaling the lists.}
Extend each list so that its span approximates every rational polynomial
to every positive rational tolerance. Given the span $D$ of an old
doubled list, choose a polynomial $p$ vanishing on an invertible
evaluation set for $D$ and equal to one at two further points. Then
$p,qp$ are independent modulo $D$, by strict monotonicity of $q$.
For a desired polynomial $h$, appending $h+\lambda p$ and its product
with $q$ preserves independence for arbitrarily small $\lambda$.
Indeed on the chosen points the determinant has nonzero coefficient
of $\lambda^2$. This argument works with any continuous $h$ as well.

For either list write $h_i$ for the final coefficient, including a
positive scale chosen at insertion when $i>N$. Scaling preserves the
span. After each index $n\ge N$ choose nondecreasing $D_n\ge1$ so that
\[
 \max_{i\le n} \max(|a_i|,|b_i|)
 \le D_n\left\|\sum_{i\le n}(a_i+b_iq)h_i\right\|_{\infty,I}.
\]
Choose the next scale to ensure
\[
 \|E_{n+1}\|_{\infty,I}\big(\|h_{n+1}\|_{\infty,I}
       +\|qh_{n+1}\|_{\infty,I}\big)\le 2^{-n}/D_n .
\]
Also make the terms $E_i\otimes h_i$ summably small in each $p_R$,
by bounding the $i$th term in $p_i$ and in the prescribed neighborhood
seminorm by $\varepsilon 2^{-i}$. This gives convergence in either
topology. Every appended term vanishes under the finite observation
functionals.

In \eqref{eq:doublemeasure} put $a_i=\int E_i\,d\xi_0$ and
$b_i=\int E_i\,d\xi_1$. The displayed coordinate bound at $n$,
applied to the negative of the remaining tail, is at most
$2^{1-n}(\|\xi_0\|_{\rm TV}+\|\xi_1\|_{\rm TV})$.
Thus all coefficients vanish. The $E_i$ span the polynomials, proving
\eqref{eq:doublemeasure} and hence completeness in the observation
variable. For a measure annihilating the kernel in the latent variable,
apply the coefficient functionals in the observation variable. The
measure annihilates all $h_i$ and thus vanishes by density of their span.

Finally \eqref{eq:doublemeasure} is equivalent by duality to density of
the span of $(K(\cdot,t),q(t)K(\cdot,t))$, $t\in I$, in $C(I)^2$.
As above this is a $G_\delta$ condition. The density just proved now
gives both comeagerness assertions.
\end{proof}

\subsection{Matching a prescribed tail}\label{sec:tailfit}

Fix $N\ge N_0$ and $\nu=\rho\mu$, with $\rho,q\in\mathcal E$. Suppose
the two lists of functions in $\mathcal E$ through $N$ satisfy
\eqref{eq:doubled} and match the square $i,j\le N$ of
\eqref{eq:arrays}. We extend the lists in the order
\[
              f_{N+1},g_{N+1}, f_{N+2},g_{N+2},\ldots .
\]
The two entries to be fitted for each pair of indices explain the
doubling in \eqref{eq:doubled}. For a finite column list $B$ in
$L^2(\nu)$ let $\sigma_{\min}(B)=\inf_{\|\lambda\|_2=1}\|B\lambda\|_{L^2(\nu)}$,
where $B\lambda$ is the indicated linear combination. We first construct
new columns orthogonal to the old ones. We then correct the
pairings with a summable loss in $\sigma_{\min}$. Finally we choose the scales so
that the resulting series converge in the original function spaces.

Use fixed bounds
\begin{equation}\label{eq:uniformtarget}
  0<\rho_-\le\rho\le\rho_+,\qquad 0<q<1,\qquad q'\ge b>0
                   \quad\text{on }I .
\end{equation}
They apply also to the uniform prior.

\begin{lemma}[Uniform conditioning of a new polynomial pair]\label{lem:conditionpair}
When inserting a coefficient of index $i>N$, put $d_i=10(i+1)$.
There is a polynomial $e$ of degree at most $d_i$ such that $e,qe$
are orthogonal to all columns in both existing doubled lists and
\[
 \sigma_{\min}(e,qe)\ge \sigma_*:=\frac{b\rho_-}{4\rho_+}.
\]
For every $R\ge2$ the same $e$ satisfies
\begin{equation}\label{eq:directionbound}
 p_R(e)\le A_R(i):=\rho_-^{-1/2}(d_i+1)^3
 \begin{cases}
 L_R^{d_i} &\text{in the entire case},\\
 (d_i+1)^{2R} &\text{in the smooth case}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Set $d=d_i$. There are at most $2i+1$ old undoubled columns in total.
Orthogonality of $p,qp$ to both doubled lists imposes at most
$4(2i+1)<d+1$ homogeneous linear equations on polynomials of degree
at most $d$. Take a solution $p$ of unit $L^2(\nu)$ norm. Expanding
in the $\mu$-orthonormal polynomials $\sqrt{2j+1}\,P_j$ and using
Cauchy--Schwarz gives
\[
 \|p\|_{\infty,I}
 \le \|p\|_{L^2(\mu)}\left(\sum_{j=0}^d (2j+1)\right)^{1/2}
 \le (d+1)\rho_-^{-1/2}.
\]
Put $a=\int qp^2\,d\nu$ and $c=b\rho_-/(2\rho_+)$.
The interval where $|q-a|\le c/(d+1)^2$ has length at most
$2c/[b(d+1)^2]$. Since $\mu(dt)=dt/2$, its mass under $p^2\,d\nu$ is
at most $c\rho_+/(b\rho_-)=1/2$. Consequently
\[
 \det\Gr(p,qp)=\int(q-a)^2p^2\,d\nu
        \ge \frac{c^2}{2(d+1)^4}.
\]
The trace is at most two, so $\sigma_{\min}(p,qp)\ge c/[2(d+1)^2]$.
Take $e=(d+1)^2p$. The same Legendre expansion with
$p_R(P_j)\le L_R^j$ or $p_R(P_j)\le(j+1)^{2R}$ gives
\eqref{eq:directionbound}.
\end{proof}

\Needspace{17\baselineskip}
For the next step let $a_i=1$ through $N$ and $a_i>0$ thereafter.
The normalized coefficients are $f_i/a_i$ and $g_i/a_i$. Let $\sigma_k$
denote the smaller of the two least singular values of the normalized
doubled lists after $k$ insertions, including the case $k=0$ of the
initial square. Every shorter initial list has least singular value
at least $\sigma_0$, by restricting the coefficient vectors.
Fix $2\sigma\le\min(\sigma_0,\sigma_*)$ with $\sigma>0$ and put
$K_N=\sqrt{2(N+2)}$.

\begin{lemma}[Exact matching after normalization]\label{lem:normalized}
Suppose the scales and the two arrays satisfy
\begin{equation}\label{eq:scalebudget}
 A:=\sum_{i>N}a_i\le\min\left(1,\frac{\sigma^2}{2\sqrt{2}K_N}\right),
 \qquad
 \max(|C_{ij}|,|D_{ij}|)\le (a_i a_j)^2\quad(\max(i,j)>N).
\end{equation}
There is an extension matching all of \eqref{eq:arrays}. At insertion
$k$ of index $i_k=N+\lceil k/2\rceil$, the new normalized coefficient
has the form
\begin{equation}\label{eq:smallcorrection}
 u=e+B\lambda,\qquad
 \|\lambda\|_2\le K_N\sigma^{-2}a_{i_k},
\end{equation}
where $e$ is as in Lemma~\ref{lem:conditionpair} and $B$ is the opposite
normalized doubled list just before this insertion. Every prefix satisfies
\begin{equation}\label{eq:cumulativesingular}
 \sigma_k\ge 2\sigma-\frac{\sqrt{2}K_N}{\sigma}
                   \sum_{r=1}^k a_{i_r}\ \ge\ \sigma .
\end{equation}
\end{lemma}

\begin{proof}
At an insertion of $f_i$ we require $B^*u=y$, with entries
$(C_{ij},D_{ij})/(a_i a_j)$ for the old $g_j$. At an insertion of
$g_i$ use $(C_{ji},D_{ji})/(a_i a_j)$ for the old $f_j$.
Each entry is bounded in absolute value by $a_i a_j$. Hence
\[
 \|y\|_2^2\le 2a_i^2\left(N+1+\sum_{j>N}a_j^2\right)
                 \le K_N^2 a_i^2 .
\]
Suppose \eqref{eq:cumulativesingular} holds before this insertion.
It holds initially by choice of $\sigma$. Since $\sigma_{\min}(B)\ge\sigma$ and
$B^*e=0$, take
\[
 \lambda=(B^*B)^{-1}y,\qquad
 \|B\lambda\|_{L^2(\nu)}^2
      =y^\top(B^*B)^{-1}y\le K_N^2\sigma^{-2}a_i^2 .
\]
Since $\|(B^*B)^{-1}\|\le\sigma^{-2}$, this proves
\eqref{eq:smallcorrection} and $B^*u=y$.

Appending $(e,qe)$ to its own side first gives least singular value at
least $\min(\sigma_{k-1},\sigma_*)$ by orthogonality. Replacing that pair by
$(u,qu)$ changes the column operator by at most
$\sqrt{2}\|B\lambda\|_{L^2(\nu)}$ in operator norm, since $|q|\le1$.
The opposite list stays fixed. Thus
\[
 \sigma_k\ge\min(\sigma_{k-1},\sigma_*)-\sqrt{2}K_N a_{i_k}/\sigma .
\]
This gives the first inequality of \eqref{eq:cumulativesingular}
by induction, and the second follows since $\sum_{r=1}^k a_{i_r}\le 2A$.
Restoring the scales leaves a minimum singular value at least
$\sigma\min_{j\le i_k}a_j$ on both finite lists.
Each entry is assigned exactly once, when its later coefficient is
inserted. In particular the insertion of $g_i$ fixes the diagonal pair.
\end{proof}

We now give a continuous seminorm on data tails for each kernel
seminorm $p_R$. For $i>N$ put
\[
 t_i=\sup_{j\ge0}\max(|C_{ij}|,|D_{ij}|,|C_{ji}|,|D_{ji}|).
\]
Define the weights
\[
 w_R(i)=
 \begin{cases}
 B_R^i,\quad B_R=2^4 L_R^{11} &\text{in the entire case},\\
 (i+1)^{b_R},\quad b_R=4R+4 &\text{in the smooth case},
 \end{cases}
\]
and the seminorm
\begin{equation}\label{eq:tailweights}
 \tau_{N,R}(C,D)=\sum_{i>N}(i+1)^4 w_R(i)^4 t_i .
\end{equation}
The powers in $w_R$ account for the growth of the latent and
observation columns together. The fourth power in $\tau_{N,R}$ will
permit a fourth root in the scales.

\begin{lemma}[Convergence and uniform control of the tails]\label{lem:extend}
Fix $R\ge2$ and $\varepsilon>0$. Suppose the two data densities are
in the chosen function space. If $\tau_{N,R}(C,D)$ is sufficiently
small, the matched finite square extends to lists satisfying
\eqref{eq:arrays} and \eqref{eq:doubled} at all indices. Both kernel
series converge in every defining seminorm, and the sum of the
$p_R$ seminorms of the two added tails is below $\varepsilon$.
The threshold can be chosen uniformly for fixed bases, $N,R,\varepsilon$,
the bounds \eqref{eq:uniformtarget}, a common $\sigma$ as above, and
an upper bound on
\begin{equation}\label{eq:prefixbudget}
 p_R(q)+\sum_{i\le N}\big(p_R(f_i)+p_R(g_i)\big).
\end{equation}
These bounds hold on a neighborhood of any admissible matched prefix
with \eqref{eq:doubled}, including when $\rho,q$ vary.
\end{lemma}
\begin{proof}
First $\tau_{N,R}$ is continuous. In its definition bound the supremum
by the sum over $j$ of the four absolute values. In the entire case
use \eqref{eq:entirecoeff} with $R'=2B_R^4$, so the $i$ sum is bounded
by a constant times $\sum_i(i+1)^5 2^{-i}$. In the smooth case use
\eqref{eq:smoothcoeff} with any integer $m>2b_R+3$. The exponent in
the $i$ sum is $4b_R+5-2m<-1$. The other index is summable in both
estimates. Thus data seminorms $p_{R'}$ or $p_{4m}$, respectively, suffice
on the two densities with their finite squares removed.

Take $a_i=t_i^{1/4}+\eta e^{-i^2}$ for $i>N$, with $\eta>0$.
For every order or radius $r\ge2$, H\"older's inequality gives
\begin{equation}\label{eq:holder}
 \sum_{i>N} w_r(i)a_i\le
    \left(\sum_{i>N}(i+1)^{-4/3}\right)^{3/4}\tau_{N,r}(C,D)^{1/4}
       +\eta\sum_{i>N}w_r(i)e^{-i^2}.
\end{equation}
This is finite for every $r$. By making it small just at $r=R$, we
obtain the bound on $A$ in \eqref{eq:scalebudget}. When both indices
are new, the entries are bounded by $\sqrt{t_i t_j}\le(a_i a_j)^2$.
When only $i$ is new the bound is $t_i\le a_i^4\le a_i^2$, and likewise
for $j$. Hence Lemma~\ref{lem:normalized} applies.

To estimate the resulting series, fix any $r\ge2$ and let $U_k$ be
the sum of $p_r$ over both \emph{undoubled normalized} lists after $k$
insertions. The columns of $B$ in \eqref{eq:smallcorrection} are
old normalized functions and their products with $q$. Thus
\[
 p_r(u)\le A_r(i_k)+M_r a_{i_k}U_{k-1},\qquad
 M_r=K_N\sigma^{-2}(1+2^r p_r(q)).
\]
Adding $U_{k-1}$ and iterating, bound the product of the factors
$1+M_r a_{i_j}$ by $\exp(M_r\sum_{j\le k}a_{i_j})\le\exp(2M_r A)$.
This gives
\[
 U_k\le \exp(2M_r A)\left(U_0+2\sum_{N<i\le i_k}A_r(i)\right)
 \le \exp(2M_r)\big(U_0+2(i_k+1)A_r(i_k)\big).
\]
Both insertions of index $i$ therefore satisfy
\[
           p_r(E_i\otimes u)\le C_r w_r(i).
\]
Indeed, multiply the bound for $U_k$ by \eqref{eq:obsbounds}.
In the entire case \eqref{eq:directionbound} gives growth at most
a constant times $(i+1)^4 L_r^{11i}$, using $d_i=10(i+1)$ and
absorbing $L_r^{10}$ in the constant. Use $(i+1)^4\le 2^{4i}$.
In the smooth case the exponent is $2r+1+(2r+3)=4r+4$.
The constant $C_r$ depends only on the bases, $r,N,\rho_-,\sigma$,
$p_r(q)$ and $U_0$ at this $r$.

Restoring $a_i$ now gives absolute convergence in every $p_r$
by \eqref{eq:holder}. In particular the two kernel expansions yield
the prescribed data densities, by \eqref{eq:arrays} and coefficient
uniqueness. At $r=R$, take a common $C_R$ from \eqref{eq:prefixbudget}.
Choose $\eta$ and then the threshold on $\tau_{N,R}$ so that the
right side of \eqref{eq:holder} at $R$ is below both the budget for $A$
and $\varepsilon/(2C_R)$. No bounds at any higher $r$ are needed
uniformly. Finally the initial least singular values vary continuously
by the finite Gram matrices. Choosing all bounds with strict slack at
the center gives a neighborhood where they hold simultaneously.
\end{proof}

\subsection{The joint map}\label{sec:lift}

The data coordinates are $C,D$ and, for repeat summaries, the symmetric
matrix $\Gamma$. Give the arrays the topology of their two densities.
We use the closed affine space $\mathcal D$ given by the following
equations, allowing signed densities in the ambient space.
\begin{itemize}
\item Require $C_{00}=1$. Set $s_1=C_{10}/(3\delta)$, $s_2=D_{00}$
and $s_3=D_{10}/(3\delta)$. With uniform prior require $s_1=0$.
\item If $\Gamma$ is present, require $\Gamma_{i0}=C_{i0}$ for
$i\le N_0$. Put $s_4=\Gamma_{11}/(3\delta)^2$. With uniform prior
require $s_4=1/3$.
\item On a slice impose its prescribed numerical values. They are
linear restrictions involving only indices at most $N_0$.
\end{itemize}

For uniform prior take $\mathcal T=H$ and $\theta=\Pi_H q$.
With unknown prior and no $\Gamma$ use \eqref{eq:coords}.
With unknown prior and $\Gamma$ take $\mathcal T=H_2\times H$ and
$\theta=(\Pi_{H_2}\rho,\Pi_H q)$. Here $\Pi_{H_2}$ subtracts the
$L^2(\mu)$ projection onto $1,t,t^2$, recovered from $1,s_1,s_4$.
At fixed data the changes in $\Pi_{H_2}\rho$ and $\Pi_H\rho$ coincide.
In every case, having recovered $\nu$, write $h=\Pi_Hq$ and solve
\[
 \Gr_\nu(1,t)\begin{pmatrix}\alpha\\\beta\end{pmatrix}
    =\begin{pmatrix}s_2-\ip{1}{h}_\nu\\s_3-\ip{t}{h}_\nu\end{pmatrix},
       \qquad q=h+\alpha+\beta t .
\]
The Gram matrix is positive definite at every admissible prior.
The data and target map \eqref{eq:Phi} is continuous by integration
on the real latent interval. These formulas give continuous recovery of
$\nu,q$ on a neighborhood of any admissible data and target.

\begin{proof}[Proof of Lemma~\ref{lem:interior}]
Choose $m\in O$ satisfying \eqref{eq:doubled} by Lemma~\ref{lem:both}.
Choose $R\ge2$ and $\varepsilon>0$ so that any change with the sum of
the $p_R$ seminorms of the differences below $3\varepsilon$
preserves the strict inequalities and stays in an ambient open set
defining $O$. Truncate both kernels through a common $N\ge N_0$ at
cost less than $\varepsilon$. This preserves the slice and $\Gamma$.
The center of our desired open set in $\mathcal D\times\mathcal T$
consists of the same target and the data with both arrays set to zero
outside the square through $N$.

\paragraph{Adjusting the finite square.}
Take nearby $(d,\theta)$ and recover $\rho,q$ as above. Work throughout
in the new $L^2(\nu)$. The fixed functions $f_0=1$, $f_1=3\delta t$
and $g_0=1$ give $C_{00},D_{00},C_{10},D_{10}$ and, if required, the
$2\times2$ Gram block of $f_0,f_1$ by the moment coordinates.

If $\Gamma$ is present, prescribe the orthogonal projections $v_i$
of $f_i$, $2\le i\le N_0$, onto $S=\spn(1,t,q)$ by their pairings
\[
   \big(\ip{f_i}{1}_\nu,\ip{f_i}{t}_\nu,\ip{f_i}{q}_\nu\big)
     =\big(\Gamma_{i0},\Gamma_{i1}/(3\delta),D_{i0}\big).
\]
The three functions are independent by \eqref{eq:doubled} at the center
and hence nearby. The required Gram matrix of the residuals is
$A=(\Gamma_{ij}-\ip{v_i}{v_j}_\nu)_{2\le i,j\le N_0}$. Project the
original $f_i$ onto the new $S^\perp$, obtaining $r_i$ with Gram matrix
$B$. At the center $A=B$ is positive definite since the original $f_i$,
$2\le i\le N_0$, are independent modulo $S$ by \eqref{eq:doubled}.
Both matrices stay positive definite nearby. Set
\[
           f_i=v_i+\sum_{j=2}^{N_0}(A^{1/2}B^{-1/2})_{ij}\,r_j.
\]
This gives the required Gram matrix, continuously and with no change
at the center.

Correct all remaining $f_i$, $2\le i\le N$, in the span of $1,q$ to
fit $C_{i0},D_{i0}$. For $1\le j\le N$ correct $g_j$ in the span of
$(f_i,qf_i)_{i\le N}$ to fit the two columns $C_{\cdot j},D_{\cdot j}$
through $N$. In each step multiply the vector of discrepancies by the
inverse Gram matrix of the indicated list. The corrections tend to zero
at the center. Thus both finite doubled lists remain independent.

\paragraph{Matching all remaining entries.}
Shrink the neighborhood so that the change in the target functions
and the truncated kernels costs less than $\varepsilon$ in total in
$p_R$. By continuity of the finite construction we may fix common bounds
\eqref{eq:uniformtarget}, \eqref{eq:prefixbudget} and a common $\sigma>0$
for these prefixes. Lemma~\ref{lem:extend} now gives one threshold
on $\tau_{N,R}$ for the whole neighborhood. This continuous seminorm
vanishes at the center. Shrink once more to obtain an open product
neighborhood on which the two added tails cost less than $\varepsilon$.
Their indices preserve the normalization, calibration and low Gram matrix.

Each point of this product neighborhood is now realized in $\mathcal X$
in the chosen ambient open set. By Lemma~\ref{lem:both} approximate this
realization within the slice, keeping its $\rho,q$ fixed, by members of
$\mathcal M\cap\mathcal X$. Eventually they lie in $O$. Continuity
places the entire neighborhood in $\overline{\Phi(O)}$.
\end{proof}

\subsection{Fixing the true curve}\label{sec:fixedproof}

We take $\nu=\mu$ and allow recorded repeat summaries, with their
values determined by the true kernels. There are no prescribed numerical
slices here. The curves in the table of Theorem~\ref{thm:fixed}(i)
are identified by \eqref{eq:condrel} as shown in Section~\ref{sec:generic}.
For every other $q_0$ the four columns $1,t,q_0,tq_0$ are independent.
This is exactly the independence needed at the start of the $f$ list.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}(ii)]
Let $\mathcal T_0$ be the relatively open subset of $q_0+H$ of admissible
$q$ with $1,t,q,tq$ independent. Fix $s_2,s_3$ in $\mathcal D$ at the
values for $q_0$, giving $\mathcal D_0$. For each $q\in\mathcal T_0$
write $d_q:\mathcal K\to\mathcal D_0$ for the data map.

\paragraph{A common open set of data for nearby curves.}
At each fixed $q\in\mathcal T_0$ the pairs in $\mathcal K$ satisfying
\eqref{eq:doubled} are dense. Truncate far enough. The fixed columns
$f_0,f_1$ give four independent functions, and $g_0$ gives two.
Perturb the remaining finite columns successively by the evaluation
argument of Lemma~\ref{lem:both}, then complete the tails as there.
This is possible since the low kernel coefficients other than
$f_0,f_1,g_0$ may vary. The same construction gives density with
\eqref{eq:doublemeasure} imposed as well.

Given nonempty open $V\subset\mathcal K$ and $q\in\mathcal T_0$,
choose such a pair in $V$ and truncate. The proof in
Section~\ref{sec:lift} supplies an open rectangle $J\times W$ about
the truncated data and $q$ in $\mathcal D_0\times\mathcal T_0$ with
\begin{equation}\label{eq:uniformfixed}
              J\subset\overline{d_{\bar q}(V)}
                        \qquad\text{for every }\bar q\in W .
\end{equation}
Indeed, $s_2,s_3$ are constant throughout this product, the estimates
of Lemma~\ref{lem:extend} are uniform on a neighborhood, and the final
approximation by complete kernels in Lemma~\ref{lem:both} keeps
$\bar q$ fixed. In particular every $d_q$ satisfies the hypothesis
of Lemma~\ref{lem:category}.

Let $R_V$ be the union of all open rectangles satisfying
\eqref{eq:uniformfixed}. For each nonempty open $V'\subset V$ do the
construction at $q_0$ inside $V'$. The resulting rectangle
$J'\times W'$ is contained in $R_V$, with $q_0\in W'$ and
$J'\cap d_{q_0}(V')\ne\varnothing$ by \eqref{eq:uniformfixed} for $V'$.
Hence
\begin{equation}\label{eq:trueinterior}
          \{k\in V:(d_{q_0}(k),q_0)\in R_V\}
              \quad\text{is open dense in }V .
\end{equation}

\paragraph{Realization at the true data.}
Put $\mathcal S=\mathcal T_0\cap(q_0+L)$, an open subset of the
closed affine space $q_0+L$. The map
\[
 \mathcal K\times\mathcal S\longrightarrow\mathcal D_0\times\mathcal S,
                   \qquad (k,q)\longmapsto(d_q(k),q)
\]
satisfies Lemma~\ref{lem:category}. Indeed in any open product we
can use \eqref{eq:uniformfixed} centered at a curve in its second
factor and restrict $W$ to that factor. Moreover the closure of the
image of $V\times\mathcal S$ contains the open set
$R_V\cap(\mathcal D_0\times\mathcal S)$. The lemma thus gives
realizations with kernels in $\mathcal K_0\cap V$ on a comeager
part of this open set. By the section argument of
Section~\ref{sec:generic}, for generic $d\in\mathcal D_0$ such
realizations exist for a comeager set of curves in the open section
$\{q\in\mathcal S:(d,q)\in R_V\}$.

For each preassigned $\bar q\in\mathcal T_0$, the open set
$\{d:(d,\bar q)\in R_V\}$ lies in the interior of
$\overline{d_{\bar q}(V)}$. Apply Lemma~\ref{lem:category} directly
to $d_{\bar q}$ to get realizability in $\mathcal K_0\cap V$ for
generic data in this open set. We may do this for countably many
curves at once, including all $q_n\in\mathcal T_0$ in the theorem
and any preassigned countable family in $\mathcal S$.

Pull these generic data conditions back by $d_{q_0}$ using
Lemma~\ref{lem:category}. Intersect with $\mathcal K_0$ and impose
\eqref{eq:trueinterior} whenever $k\in V$, simultaneously over a
countable base of $V$. At each remaining true pair $k\in V$ the
response section of $R_V$ at $d_{q_0}(k)$ is a neighborhood of $q_0$
in $\mathcal T_0$. Its intersection with $\mathcal S$ gives the
claimed local conclusion after translation by $-q_0$. The full section
contains every sufficiently large $q_n$ since these curves converge
to $q_0$ preserving the two moments. Taking $V$ and the response
neighborhood small enough proves both assertions in any given model
neighborhood. Since $L$ is nonzero, the section contains realizable
alternatives distinct from $q_0$, completing the classification in (i).
\end{proof}

\begin{proof}[Proof of the known-response assertion of Theorem~\ref{thm:fixed}]
Fix any admissible $q$ and put
\[
 H_q=\{w\in\mathcal E:\ip{w}{1}_\mu=\ip{w}{q}_\mu=0\}.
\]
For a nonempty finite index set $J\subset\{i:i>N_0\}$ consider the
coefficients $f_i=(2i+1)\EE[P_i(X)\mid T]$, $i\in J$. At fixed data
and $q$, their changes lie in $H_q^J$ by $C_{i0},D_{i0}$. We show
that for generic kernel pairs the changes attainable in every kernel
neighborhood are comeager in a neighborhood of zero in $H_q^J$.

\paragraph{The dependent initial columns.}
The rank of $1,t,q,tq$ is four or three. In the latter case keep
$f_0,f_1$ and just one of $qf_0,qf_1$ to give an independent sublist
spanning all four. This is possible since $q$ is nonconstant, and
for affine $q$ one keeps $qf_1$. Use this reduced list in
\eqref{eq:doubled}, retaining both columns for each $i\ge2$ and all
columns on the $g$ side. Its independence is dense at fixed $q$ by
the same successive perturbations. When completing the tails for
density, use the coordinate bound in Lemma~\ref{lem:both} on the
undoubled lists to obtain ordinary completeness. Indeed, only the
moments $\int E_i\,d\xi_0$ need to vanish in the observation direction.

Use the data space $\mathcal D_0$ with $s_2,s_3$ now given by $q$.
For every relation $a+bt=(c+dt)q$ impose
\begin{equation}\label{eq:rowrelation}
    aC_{0j}+\frac{b}{3\delta}C_{1j}=cD_{0j}
       +\frac{d}{3\delta}D_{1j}\qquad(j\ge0).
\end{equation}
If $\Gamma$ is present and $q=A+Bt$, impose also
$D_{i0}=A C_{i0}+B\Gamma_{i1}/(3\delta)$ for $i\le N_0$.
These equations follow from \eqref{eq:arrays}. They define a closed
affine subspace preserved by square truncation through any $N\ge N_0$.

\paragraph{Free coefficients at fixed response.}
Take as target the projections of $(f_i)_{i\in J}$ onto $H_q^J$,
subtracting the $L^2(\mu)$ projections onto $1,q$. Truncate at
$N\ge\max J$. For nearby data and target values, recover the $f_i$
for $i\in J$ by adding back those two-dimensional projections using
$C_{i0},D_{i0}$. Adjust the remaining $f_i$ as in
Section~\ref{sec:lift}. For affine $q$ the low Gram step uses
$S=\spn(1,t)$, with the required $q$ pairings ensured by the extra
equations. Otherwise it uses $S=\spn(1,t,q)$ as before. Independence
modulo $S$ holds in either case by the reduced list condition.

When fitting any $g_j$, solve only for the independent rows.
Equation~\eqref{eq:rowrelation} gives the omitted pairing. This applies
also to every tail step. The deletion removes a coordinate of $y$ and
the corresponding column of $B$ in Lemma~\ref{lem:normalized}. The
retained initial columns are independent and every later insertion
still adds a pair, so the bounds in Lemmas~\ref{lem:conditionpair}--%
\ref{lem:extend} apply unchanged. Approximating the resulting lists
by complete ones at fixed $q$ proves the image-closure assertion of
Lemma~\ref{lem:interior} for this data space and target $H_q^J$.
The translation argument for \eqref{eq:amb} gives the claim, since
changes in the projections at fixed data equal changes in the coefficients.
The index sets $J$ are countable in number, so the conclusions hold
simultaneously. Already one coefficient permits an infinite-dimensional
span of changes, since a comeager subset of an open set in $H_q$
is dense there.
\end{proof}

\subsection{Inserting exact bridges}\label{sec:denseproof}

\begin{proof}[Proof of Theorem~\ref{thm:dense}]
Keep the observation coordinates of Section~\ref{sec:category}, with
$\nu=\mu$. We first preserve a finite square exactly while replacing
the retained kernel coefficients by polynomials. The new response will
be transcendental over $\R(t)$, so that we can insert all its powers as
additional independent coefficients of the proxy.

Truncate an admissible model through a sufficiently large $N\ge N_0$
and denote the retained coefficients by $f_i^0,g_j^0$. Each of the
two lists is independent by completeness, as in Lemma~\ref{lem:both}.
We will preserve both arrays in \eqref{eq:arrays} through $N$ and
the $X$ Gram matrix through $N$.

For any finite list of continuous integral functionals one can
approximate a function in $\mathcal E$ by polynomials with exactly
its integrals. In the smooth case approximate the highest derivative
in a prescribed seminorm and integrate with matching initial values.
In the entire case use Taylor polynomials. Then correct the discrepancies
by a polynomial right inverse on the finite-dimensional image.
For independent functionals the same correcting directions work for
nearby lists by continuity of matrix inversion.

\paragraph{Preserving the finite square.}
Choose $\alpha\ne0$ and apply this approximation to $q-\alpha e^t$
with weights $f_i^0g_j^0$ for $i,j\le N$. Add back $\alpha e^t$
and use the polynomial perturbation from Lemma~\ref{lem:both} preserving
these integrals. This gives a response $q^\sharp$ arbitrarily close to
$q$ for which $(f_i^0,q^\sharp f_i^0)_{i\le N}$ is independent.

With $q^\sharp$ chosen, approximate the $f_i^0$ by polynomials $f_i$,
keeping $1,3\delta t$ and the Gram matrix fixed. To do this, preserve
the projections onto $1,t$ and correct the residual Gram by the
square-root change of basis in Section~\ref{sec:lift}. The residuals
for $i\ge2$ were independent, so this change tends to the identity.
Adjust $q^\sharp$ by a small polynomial to obtain $q_*$ satisfying
\[
        \ip{f_i}{q_*}_\mu=\ip{f_i^0}{q^\sharp}_\mu
                    \qquad(i\le N).
\]
The discrepancy tends to zero and the correcting directions may be
chosen at the independent list $(f_i^0)_{i\le N}$. We still have
$q_*=p+\alpha e^t$ for a polynomial $p$, with
$(f_i,q_*f_i)_{i\le N}$ independent. The column $g_0=1$ is now fitted.

Finally approximate $g_j^0$, $1\le j\le N$, by polynomials $g_j$
with the prescribed pairings $C_{ij},D_{ij}$ against $f_i,q_*f_i$.
The correcting directions chosen at $(f_i^0,q^\sharp f_i^0)_{i\le N}$
work for sufficiently close approximations, and the corrections tend
to zero as $f_i\to f_i^0$, $q_*\to q^\sharp$ and the preliminary
approximations to $g_j^0$ converge. Thus we can keep both undoubled
lists independent and make all changes arbitrarily small.

\paragraph{Realizing the bridges.}
The function $e^t$ is transcendental over $\R(t)$, by comparing
growth of the highest exponential in a putative polynomial relation.
The same holds for $q_*$. On each side adjoin $q_*^n$ for all
$n\ge1$ to the polynomial list and extend this independent set to a
countable algebraic basis of $\R[t,q_*]$. Enumerate the new elements
at indices above $N$. The span contains all polynomials. Scale each
added term as in Lemma~\ref{lem:both}, using the coordinate bounds on
the undoubled lists. This ensures completeness in both directions
and keeps the model in the desired neighborhood. All prescribed
summaries are unchanged.

If the new coefficient on the $Z$ side at index $j>N$ is
$g_j=a_j q_*^n$, then $b_n=(2j+1)P_j/a_j$ satisfies
$\EE[b_n(Z)\mid T]=q_*^n$. Indeed $P_j$ is orthogonal to every
low correction $\Pi P_i$. Taking $b_0=1$ gives the observable equations
$\EE[b_{n+1}(Z)-Yb_n(Z)\mid X]=0$ for every $n\ge0$. These bounded
tests supply the iterated bridges of Theorem~\ref{thm:bridge} using the
main data alone, which proves the asserted uniqueness.
\end{proof}

\subsection{Zeros of smooth residuals}\label{sec:noflat}

We prove the generic zero property used in
Corollary~\ref{cor:genericpair}. It must hold simultaneously for all
test pairs. We allow finite signed measures $\xi_0,\xi_1$ in their
place, so that we can use compactness. Write
\[
 u(t)=\int G(z,t)\,d\xi_0(z)+q(t)\int G(z,t)\,d\xi_1(z).
\]
A flat zero is a point of $I$ where all derivatives, including order
zero, vanish. We show that generically no nonzero measure pair has
a flat zero. This gives the required result with
$d\xi_0=-a\,d\mu$ and $d\xi_1=b\,d\mu$. Every zero of finite order
is isolated, including at an endpoint, so the zero set is finite by
compactness.

Bound the sum of the variation norms by an integer and prescribe
$\int z^j\,d\xi_l(z)=1$ for one $j\ge0$ and $l\in\{0,1\}$. This is
a weak-star compact set of pairs. The countably many such sets cover
all nonzero pairs up to scaling by polynomial density. For each set,
the existence of a pair and a point in $I$ giving a flat zero is
closed in the model space. Indeed each derivative evaluation is
jointly continuous in the model, the pair and the point, by uniform
derivative convergence and the variation bound. Projection over
the two compact factors preserves closedness.

In the entire space, \eqref{eq:doublemeasure} for $G$ excludes every
such zero by analyticity. Models with this property are dense by
Lemma~\ref{lem:both}. They are also dense in the smooth space here,
where no numerical summaries are fixed. To see this, first obtain
the independence in \eqref{eq:doubled} by that lemma and truncate
in the ordinary Legendre basis. Approximate $q$ and the finitely many
free coefficient functions by polynomials in a sufficiently high
$C^r$ norm, keeping $f_0,f_1,g_0$ fixed. The strict inequalities
and independence of the two finite lists persist. Complete the lists
by the construction of Lemma~\ref{lem:both}, choosing every new
polynomial term summably small both on increasing complex polydiscs
and in the required real seminorm. The resulting entire models have
\eqref{eq:doublemeasure} and lie in the prescribed smooth neighborhood.
This proves density of each open condition and completes the proof.

%% file: design.tex
\section{Proofs for the auxiliary sample}\label{sec:designproof}

\subsection{Two readings without square-integrable coverage}

We prove the lower bound in the second line of Theorem~\ref{thm:design}. Here $T$ has law $\pi$ in the main population and $\nu$ in the auxiliary population. We will match, across two models $s=1,2$, all entries of
\begin{equation}\label{eq:twoarrays}
 \int f_{i,s}g_{j,s}q_s^l\,d\pi\quad(l=0,1),\qquad
 \int f_{i,s} f_{k,s}\,d\nu .
\end{equation}
As in Lemma~\ref{lem:paired}, the lists will be scaled after they have been constructed. The second array constrains the lengths as well as the inner products of the $f$ columns.

\begin{lemma}\label{lem:stretch}
If the first line of \eqref{eq:threshold} fails, there is an increasing homeomorphism $\xi:I\to I$ such that for every real analytic $a$ on a neighborhood of $I$, with $a|_I\not\equiv0$,
\[
                    a(\xi(t))\,d\pi(t)\ne h(t)\,d\nu(t)
                  \qquad\text{for all }h\in L^2(\nu).
\]
One can take $\xi$ either to be the identity or to fail a Lipschitz bound at some point.
\end{lemma}
\begin{proof}
If $\pi$ has a nonzero singular part relative to $\nu$, take the identity. This part is atomless, and $a$ has only finitely many zeros on $I$.

Otherwise put $w=d\pi/d\nu$. By compactness some $t_*$ has infinite $w^2\,d\nu$ mass in every neighborhood. On at least one side each punctured one-sided neighborhood has infinite mass. Take successively disjoint intervals $J_n$ on that side, at distances strictly between zero and $2^{-n}$ from $t_*$, with
$\int_{J_n} w^2\,d\nu\ge 2^{n^2}$. First take the outer radius smaller than the previous inner radius and then decrease the inner radius by monotone convergence. Send the inner endpoints to distance $c/n$ from $\xi(t_*)$ on the same side, with $c>0$ small, and interpolate linearly in order, fixing $t_*$ and the endpoints of $I$. This defines the required homeomorphism, which is not Lipschitz at $t_*$. If $a$ vanishes to order $k$ at $\xi(t_*)$, taking $k=0$ for a nonzero value, then $|a\circ\xi|\ge c_a n^{-k}$ on $J_n$ eventually. The resulting squared integral diverges.
\end{proof}

Fix $t_0\in I$. Let $q_s=Q_s\circ\xi$, with
$Q_1(y)=1/2+e^y/16$ and $Q_2=Q_1+\epsilon p$ for a polynomial $p$ satisfying
\[
      \int t^i \xi(t)^j p(\xi(t))\,d\pi(t)=0
                 \quad(0\le i,j\le1),\qquad p(\xi(t_0))=1 .
\]
Point evaluation is independent of the atomless integral constraints. For small nonzero $\epsilon$ the two functions $Q_s$ have derivative bounded below by a positive constant and values in $(0,1)$. They are nonrational in $y$. The $q_s$ are also nonrational in $t$. In the nonidentity case a continuous rational function on the compact interval, after removing any removable singularities, would be Lipschitz and so would its composition with $Q_s^{-1}$.

Start the $f$ lists with $1,t$ and the $g$ lists with $1,\xi$. These entries satisfy \eqref{eq:twoarrays}. Keep $f$ polynomial in $t$ and $g$ polynomial in $\xi$, with each list independent.

\paragraph{Adding an $f$ column.}
Let one model add its lowest missing power of $t$. In the receiving model consider the finite map on polynomials
\[
                 Lp=\left(\int p\,g_j q_s^l\,d\pi\right)_{j,l},
\]
where $j$ ranges over all old $g$ columns and $l$ takes the values zero and one. If $b$ denotes the output dimension, then
\begin{equation}\label{eq:graphnorm}
        \{(p,Lp):p\in\R[t]\}\ \text{is dense in }L^2(\nu)\oplus\R^b .
\end{equation}
An orthogonal vector $(h,c)$ gives the measure identity
$h\nu+(\sum c_{jl}g_j q_s^l)\pi=0$ by polynomial density. For $c\ne0$ the parenthesized combination is a nonzero analytic function of $\xi$, by nonrationality of $Q_s$ and independence of the $g$ list. Lemma~\ref{lem:stretch} rules this out, and $h$ must also vanish.

Transport the orthogonal projection of the proposed column onto the old $f$ span to the receiving span by the isometry of the old Gram matrices. Denote the resulting vector by $v$. It has the required old inner products and norm strictly smaller than the desired new norm $r$. By \eqref{eq:graphnorm} we can approximate $v$ while approximating the required main moments. The combined map of old inner products and main moments onto the finite vector of constraints is surjective, since the image of the dense graph under this continuous surjection is a dense linear subspace. Use a fixed polynomial right inverse to correct the errors exactly, with norm still below $r$. Along any nonzero polynomial in the common null space the norm tends to infinity, so we can reach $r$. The distance from the old span is now $(r^2-\|v\|_2^2)^{1/2}>0$.

\paragraph{Adding a $g$ column.}
Here only the pairings under $\pi$ with $f_i,q_s f_i$ are required. These functions are independent by nonrationality in $t$. Polynomials in $\xi$ are uniformly dense, so the constraints can be solved and the old span avoided. Alternate leaders and sides as in Lemma~\ref{lem:paired}. The lists eventually contain in their span all polynomials in the respective coordinates.

Use Lemma~\ref{lem:tail} with common coefficients in each pair of lists and leading terms $1+xt/4$ and $1+z\xi(t)/4$. Bound the remaining $C^2$ norms in $(x,t)$ and $(z,\xi)$ by a sufficiently small sum. This preserves strict MLR in these coordinates, hence strict likelihood ratio order in $t$. Both kernels are continuous and complete in both directions. Equation~\eqref{eq:twoarrays} gives equality of the full main and pair laws, yet $q_1(t_0)\ne q_2(t_0)$. When \eqref{eq:polycost} fails, we take $\xi(t)=t$ directly
and choose the scales summably small on increasing complex polydiscs.
This gives the entire examples in Theorem~\ref{thm:polycoverage}.

\subsection{One reading for arbitrary populations}

We now need only the first array in \eqref{eq:twoarrays} and equality of $\int f_i\,d\nu$. Start with $1,t$ and $1,e^{at}$, and set $q_1=e^{bt}/(2e^b)$, choosing $a,b>0$ with $0,a,b,a+b$ distinct. When $\nu\ne\pi$, arrange that
\[
     \nu\notin\spn\{\pi,e^{at}\pi,e^{bt}\pi,e^{(a+b)t}\pi\}.
\]
Two choices with disjoint sets of positive exponents give spaces intersecting only in $\R\pi$, by independence of exponentials and full support. At least one works. Use a small nonzero polynomial perturbation $q_2-q_1$ orthogonal under $\pi$ to $1,t,e^{at},te^{at}$ and nonzero at $t_0$. Keep the four initial measures $g_j\pi,q_sg_j\pi$ and, if different, $\nu$ independent. This is an open finite condition, as witnessed by finitely many test integrals.

Add polynomial $f$ columns by matching these measures for the current $g$ list. Add polynomial $g$ columns by matching $f_i,q_s f_i$, which are independent. Also keep $g\pi,q_sg\pi$ independent modulo the old measures. For this use the interpolation argument of Appendix~\ref{sec:targetproof} with $1,q_s$. If $\nu$ has a continuous density relative to $\pi$, include that density among the old functions. Otherwise it is already independent of every span of continuous weights times $\pi$. On the leading side take a rational polynomial plus an arbitrarily
small polynomial perturbation as in Lemma~\ref{lem:both}. The
perturbation can be made small in any prescribed $C^r$ norm, since
only finitely many determinant zeros must be avoided. Cycle through
the polynomials, derivative orders and rational tolerances. Thus the
spans on both sides are dense in every $C^r(I)$. The same scaling works with $1+\alpha z e^{at}$ as the leading $Z$ kernel, $\alpha>0$ small. This time both kernels and responses can be entire. The auxiliary single-reading marginal agrees by construction.

\subsection{Estimating mixed moments with a repeat pair}\label{sec:fit}

We prove the estimation assertion of Proposition~\ref{prop:residual}.
Trying to minimize the dual error in \eqref{eq:residual} from a
sample would require control of a supremum that can be infinite.
Instead we reverse the roles of the tests. We take successive steps
on $X$, where the pair directly measures the norm of each test.
The bridges on $Z$ will be used only to prove convergence.

Write $Q=q(T)$. This proof also allows a $[0,1]$-valued response
with conditional mean $Q$, as required in the triple design.
For continuous $h$ let $B_0 h$ and $B_1 h$ be signed measures on $Z$,
\[
   (B_lh)(b)=\EE_\pi[h(X)Y^l b(Z)],\qquad l=0,1 .
\]
Fix a polynomial $f$ with $\|f\|_\infty\le1$ and an integer $k\ge1$.
Starting with $h_0=f$, consider the loss
\begin{equation}\label{eq:chainloss}
  \sum_{i=1}^k\left\{
   \|B_0h_i-B_1h_{i-1}\|_{\rm TV}
       +(\|h_i\|_R^2-1)_+\right\},
\end{equation}
where the variation norm is the total mass of the variation measure.
Its infimum over rational polynomials $h_1,\ldots,h_k$ is zero.
Indeed $F_X C(I)$ is uniformly dense in $C(I)$ by separation of
finite signed measures, and rational polynomials are dense in the
input space. Approximate $q^i F_X f$ uniformly by $F_X h_i$ for
each $i$. This makes each variation term small by conditional
independence, and $\|q^i F_X f\|_{L^2(\nu)}\le1$.

\paragraph{Why every good fit works.}
Along any sequence of chains with loss tending to zero, for every
$b\in C(I)$,
\begin{equation}\label{eq:recmoments}
     (B_0h_i)(b)\longrightarrow
          \EE_\pi[f(X)Q^i b(Z)]\qquad (0\le i\le k).
\end{equation}
The assertion holds at zero. Given it at $i-1$, choose a fixed
$a\in C(I)$ with $\Delta(b,a)<\epsilon$ by \eqref{eq:residual}.
Then
\[
 |(B_1h_{i-1})(b)-(B_0h_{i-1})(a)|
                  \le \|h_{i-1}\|_R\,\epsilon .
\]
The analogous difference between the two target moments is at most
$\epsilon$ by \eqref{eq:signed-cost}, pairing the residual density
with $q^{i-1}F_X f$. The norms on the right have limit superior at
most one. The variation term in \eqref{eq:chainloss} and the induction
hypothesis at $a$ therefore bound the limiting upper error at $b$ by
$2\epsilon$. This proves \eqref{eq:recmoments}.

\paragraph{Estimating the variation terms.}
Use $n$ observations per sample, taking the smaller available size.
From the first $n$ rational polynomials in a fixed enumeration retain
those with $\|h\|_\infty+\operatorname{Lip}(h)\le n^{1/16}$, including
zero. Every fixed polynomial in the list is eventually retained.
Partition $I$ into $d=\lceil n^{1/8}\rceil$ equal intervals. Replace
the variation norm by the sum of the absolute empirical masses on
the intervals, and replace $\|h\|_R^2$ by the empirical repeat product
mean. Minimize this finite loss over the retained lists, breaking ties
by enumeration. The bounds below include the fixed $h_0=f$ for all sufficiently
large $n$.

There are two approximation errors. First, the density of $B_lh$
relative to the marginal law of $Z$ is
$\EE_\pi[(F_X h)(T)q(T)^l\mid Z=z]$. Its variation as a function of
$z$ is at most $2\delta\operatorname{Lip}(h)+\|h\|_\infty$.
Indeed \eqref{eq:wasser} makes $F_X h$ Lipschitz with constant
$\delta\operatorname{Lip}(h)$, and $q$ is increasing with values in $[0,1]$.
Conditioning on $Z=z$ preserves the variation bound. The posterior
laws of $T$ are stochastically increasing by the likelihood ratio
order of $G$, so in a common quantile coupling each path is
nondecreasing. Integrating the variation bound along these paths
gives the assertion. For a signed density on any bin, the gap between
its integrated absolute value and the absolute value of its integral
is at most its oscillation times the bin probability. The $Z$ density
is bounded. Summing the gaps for a difference of two measures gives
a uniform error $O(n^{1/16}/d)$ for the population bin sums.

Second, Hoeffding's inequality and a union bound give errors at most
$n^{-1/4}$ eventually almost surely for all $O(nd)$ empirical bin
masses and repeat means. The summands are bounded by $O(n^{1/8})$
even for products, giving summable error probabilities. The total
sampling error for fixed $k$ is $O(kd n^{-1/4})$. Thus the empirical
loss converges uniformly to its population counterpart on the growing
lists. Comparison with any fixed chain proves that the chosen chain
has population loss tending to zero almost surely.

Finally use the empirical average of $h_k(X)b(Z)$ for each fixed
polynomial $b$ in the unit ball. The same concentration bound over
the retained $h_k$ justifies reuse of the main sample. For $k=0$ use
the ordinary sample average. Taking countable dense polynomial lists
of $f,b$ gives simultaneous almost sure convergence in
\eqref{eq:recmoments}. The finite search proves existence. It can
be expensive, and the approximation argument gives no uniform rate.

\subsection{From moments to laws and curves}\label{sec:lawfit}

Fit a probability law on the compact space of $(X,Z,Q,T)\in I^2\times[0,1]\times I$. Require its $(X,Z,Q)$ moments to agree with the limits in \eqref{eq:recmoments} and impose
\begin{equation}\label{eq:orderfit}
 \EE[(X-\delta T)Q^k]=0\quad(k\ge0),\qquad
 \EE[(-(Q-Q')(T-T'))_+]=0 ,
\end{equation}
where primes denote an independent copy. These functionals are continuous in the weak topology. The moments determine $(X,Z,Q)$ by polynomial and product approximation. The last equality forces monotone support of $(Q,T)$, since a strict inversion of two support points persists on open sets. There are at most countably many $Q$ values with more than one possible $T$ in this support. The open intervals between the extremes of different vertical sections are disjoint. Since $Q$ is atomless, $T$ is a function of $Q$ almost surely. The other equalities therefore fix $T=\EE[X\mid Q]/\delta$. The true law is the unique solution.

For an explicit minimum-distance implementation enumerate all equations. Truncate each absolute residual at one and weight the $j$th by $2^{-j}$. Use the first $n$ equations with available estimates, omitting unavailable terms, and minimize over the first $n$ members of a fixed countable dense set of probability laws. Every fixed equation is eventually included, and summability gives uniform convergence of the random loss to the continuous population loss. Compactness and uniqueness imply almost sure weak convergence. Drawing a Bernoulli variable with probability $Q$ gives the desired binary main law.

For the triple design split the auxiliary observations into two independent groups of diverging size, using the first group for the pair and the second for the transformed triple in Section~\ref{sec:design}. By \eqref{eq:recmoments} estimate the law of $(X_1,X_2,Q)$ with $Q=(1+\delta T)/2$. Here $T$ is obtained by an affine transformation, so the resulting marginal estimate of $(T,X_1)$ converges weakly almost surely. One may fit $Q$ directly on its known compact range.

By \eqref{eq:wasser}, $t\mapsto F_t$ belongs to the compact class of $\delta$-Lipschitz maps from $I$ into the probability measures on $I$ with distance $W_1$, in the uniform metric. Compactness follows by Arzel\`a--Ascoli. Let $\widehat\nu$ be the estimated $T$ marginal. For each candidate map $H$ compare $\widehat\nu(dt)H_t(dx)$ with the estimated joint law by a metric for weak convergence, and minimize up to a vanishing tolerance. Joint continuity of this map of $(\nu,H)$ and compactness give uniform convergence of the loss. At the population minimum the conditional law equals $F_t$ almost everywhere under $\nu$, hence everywhere by continuity and full support. Thus $\widehat F\to F$ uniformly in $W_1$.

Finally, for each candidate law of $(T,Y,Z)$ on the compact product, generate $X$ with $\widehat F$ and compare the resulting observed law with the empirical main law. This loss also converges uniformly by joint continuity and compactness. The population minimum is unique by the signed-measure argument of Section~\ref{sec:design}. Both optimizations can again use finite prefixes of dense lists. This proves almost sure weak consistency for the main joint law in the triple design.

To recover $q$ in either design, minimize $\int(y-h(t))^2$ under the estimated $(T,Y)$ law over growing finite prefixes of all nondecreasing step functions with rational breakpoints and rational heights in $[0,1]$. From every subsequence Helly selection gives a further subsequence converging at the continuity points of a monotone limit. Monotonicity gives the same convergence along any sequence of arguments tending to such a point. The limiting $T$ law is atomless. A coupling realizing weak convergence almost surely and dominated convergence therefore give convergence of the subsequence risks to the limit risk. Comparison with every fixed rational step function shows this risk equals the risk of $q$. Full support and continuity of $q$ force equality throughout the interior. Monotonicity then upgrades convergence to uniform convergence on each compact interior subinterval. This completes the estimation proofs for Theorem~\ref{thm:design} and Proposition~\ref{prop:residual}.

\subsection{An estimator at the point of low coverage}\label{sec:pointestimate}

In Corollary~\ref{cor:localcost} let $c=q(0)$. The tests that
witness the divergence of $C_*$ in Proposition~\ref{prop:testing}
also estimate $c$. Use the empirical means $m_j,s_j$ and $t_n$
from that proof and let $y_j$ be the corresponding main sample
mean of $Y f_j(X)$. Choose the first maximizing index $j$ for
$\underline C_n$. Estimate $c$ by $y_j/m_j$ clipped to $[0,1]$,
using zero when the denominator vanishes.

The additional $n$ means have errors at most $t_n$ eventually
almost surely by the same summable bound. Hence, almost surely, for all large $n$
and all $j\le n$,
\[
       |y_j-cm_j|
           \le \sqrt{J_c}\,\|f_j\|_R+2t_n
           \le \sqrt{J_c}\sqrt{(s_j)_++t_n}+2t_n .
\]
At the maximizing index $|m_j|\ge
\sqrt{\underline C_n}\sqrt{(s_j)_++t_n}$ and
$\underline C_n\to\infty$ almost surely. Consequently the absolute
error is eventually bounded by
$(\sqrt{J_c}+2\sqrt{t_n})/\sqrt{\underline C_n}$, which tends to
zero. This proves the estimation assertion of
Corollary~\ref{cor:localcost}.

\subsection{A limit on uniform consistency}

\begin{proposition}\label{prop:nonuniform}
Even with both priors uniform and the proxy kernels known, no
estimator of $q(1/2)$ is uniformly consistent over the class of
Theorem~\ref{thm:design}, regardless of the auxiliary sample size.
This holds even when $F=G$ and the kernels and responses are entire.
\end{proposition}
\begin{proof}
For small $\epsilon>0$ take
\[
 \begin{gathered}
 F_\epsilon(x,t)=G_\epsilon(x,t)
    =1+xt/4+\epsilon\sum_{j\ge2}e^{-j^2}P_j(x)P_j(t),\\
 q_0(t)=\tfrac12+t/8,\qquad q_1(t)=q_0(t)+P_3(t)/64 .
 \end{gathered}
\]
The coefficients are all nonzero, so Legendre orthogonality gives
completeness in both directions. The tail is entire and $O(\epsilon)$
in $C^2$ on the box. The leading kernel has cross determinant $1/4$,
and the tail preserves calibration. Both responses take values in
$(0,1)$ and $q_1'\ge13/128$. At $\epsilon=0$ the product of the two
kernels has degree at most two in $t$ and hence is orthogonal to
$P_3$. The observable main densities for the two curves therefore
differ uniformly by $O(\epsilon)$, and the auxiliary laws coincide.

Take $\epsilon=n^{-2}$ for $n$ main observations, supplying the
same kernels to the estimator in both experiments. The total
variation distance between the data laws is $O(n\epsilon)=o(1)$,
while $|q_1(1/2)-q_0(1/2)|=7/1024$. A uniformly consistent estimate
would distinguish the two experiments by thresholding at the midpoint,
contradicting the total variation bound.
\end{proof}

%% file: applications.tex
\section{Latent factors and static panels}\label{app:three}

The first two applications use three conditionally independent measurements.
In both, one of the targets is the latent distribution itself. We therefore
vary that distribution while keeping all three measurements calibrated.

\begin{lemma}[A change in the fourth moment]\label{app:prior}
There are two models with $U=\delta T$, $T\in I$, and three continuous
measurements $Z_1,Z_2,Z_3$ in $I$, independent given $U$, such that
\[
 \EE[Z_j\mid U]=U,\qquad
 d\mu_1=d\mu,\qquad d\mu_2=(1+P_4/2)\,d\mu,
\]
where $\mu_s$ is the law of $T$ in model $s$. The joint densities including
$T$ are analytic and bounded above and away from zero on their supports.
All conditional density operators between distinct members of
$(U,Z_1,Z_2,Z_3)$ are injective on $L^1$. The observable laws agree, yet
$\EE_2 U^4-\EE_1 U^4=4\delta^4/315$.
\end{lemma}

\begin{proof}
Use the construction of Theorem~\ref{thm:many} with three calibrated lists.
Start each list with $1,t$. The products to be matched have degree at most
three, so all initial integrals agree by orthogonality. For list $j$ take
the further entries in $w_j\R[w_j]$, with $w_j=\exp(\alpha_j t)$ and the
three positive $\alpha_j$ linearly independent over $\mathbb Q$.
When extending this list, the products of entries of the other two lists
are independent after merging the two copies of $t$ arising from
$1\cdot t=t\cdot 1$. Indeed $t,w_1,w_2,w_3$ are algebraically independent
by independence of exponential polynomials. Products using different
subsets of the $w_j$ have disjoint monomial supports, and the selected
entries in each $w_j\R[w_j]$ are kept linearly independent.

Take the integrals in each model against its own $\mu_s$. Both measures
have full support, and $w_j\R[w_j]$ is uniformly dense in $C(I)$ since
$w_j$ is one-to-one and bounded away from zero. Thus the finite pairing
map against the distinct products is onto and has infinite-dimensional
kernel. Alternately inserting missing powers in each list and matching in
the other model gives equality for all triple products and a dense span
in each list. Apply Lemma~\ref{lem:tail} with initial kernel
$1+vt/4$ and common coefficients across models for each measurement.
Integration of the three kernels proves equality of observable densities.
Orthogonality gives calibration. The two injectivities in the lemma
pass to the conditional operators by Bayes' rule and composition, since
all marginal densities are bounded above and away from zero. Finally
$t^4-(8/35)P_4(t)$ has degree at most three and $\int P_4^2\,d\mu=1/9$.
\end{proof}

\subsection{The general measurement model for skills}\label{app:chs}

Theorem~2 of \citet*[pp.~894--896 and supplementary Appendix~A3.2]{CHS2010}
claims identification of the law of the factor $\theta$ in their (3.7).
Set $\theta=U$ in Lemma~\ref{app:prior}. Take $M=3$ and let
$a_j(\theta,\varepsilon_j)$ be the conditional quantile of $Z_j$ at an
independent uniform rank $\varepsilon_j$. The density bounds and conditional
independence give (i) and (ii). For (iii), if
$\EE[h(Z_1)\mid Z_2]=0$ for a bounded $h$, then
$L_{Z_2\mid Z_1}(h f_{Z_1})=0$. Hence $h=0$ almost surely.
The same argument with $L_{Z_1\mid U}$ gives bounded completeness of
$U\mid Z_1$. Distinct means of $Z_3$ at distinct factor values give (iv),
and the conditional mean of $Z_1$ gives (v). For factors of any fixed
finite dimension one can take independent coordinate copies. The product
operators remain injective by applying scalar injectivity successively
and using Fubini's theorem. The fourth moment of a factor coordinate
changes in all these examples.

A sufficient addition to (i)--(v) is the iterated bridge condition of
Theorem~\ref{thm:bridge} with bounded tests, taking
$(X,Y,Z)=(Z_1,Z_3,Z_2)$. In \eqref{eq:bridge} start with bounded
functions and intersect each $L^1$ closure with the bounded functions.
Then (iii) supplies bounded completeness for every cancellation in
the proof, and (iv)--(v) give separation and calibration.
The authors note on p.~896 that their separate Theorem~1 on additive
measurements suffices for their empirical analysis.

\subsection{Three periods with a scalar individual effect}\label{app:panel}

In equations (2.1)--(2.2) of \citet{AB2016}, take the covariate path
$X=(X_1,X_2,X_3)$ to be a uniform random permutation of $(1,2,3)$.
Independently draw $\eta=U$ by applying its model-specific quantile
$Q_\eta$ to a uniform rank. At time $j$, set
$Y_j=Q_Y(X_j,\eta,R_j)$, where $Q_Y(k,\eta,\cdot)$ is the conditional
quantile of measurement $Z_k$ in Lemma~\ref{app:prior}.
The $R_j$ are mutually independent uniform ranks independent of $(X,\eta)$.
Positive densities make the quantiles strictly increasing.
This gives Assumptions~2.1 and 2.2 and the joint conditional
independence in (2.10).

For each path, Assumption~2.3(a) holds by the density bounds,
(b) by separation of the third-period means and (c) by calibration of
the second-period mean. The injectivities in (d) are those of
$L_{Y_2\mid\eta,x}$ and $L_{Y_1\mid Y_2,x}$ from the lemma.
Every path merely permutes the same observable triple, while
$f_{\eta\mid X=x}$ changes for every path. This contradicts the
nonparametric conclusion of Proposition~2.1 of \citet[p.~C68]{AB2016}.

The affine quantiles in their Example~2.2 permit a different identification
argument. We give it conditional on a covariate path and suppress $x$.
At each order a finite system of observed moments implements
multiplication by a latent affine function.

\begin{proposition}[Polynomial conditional moments]\label{app:mom}
Suppose (2.10) holds and the law of $\eta$ has infinite support and is
determined by its moments. Assume all moments of $\eta,Y_1,Y_2,Y_3$ exist,
and suppose
\[
 \EE[Y_j^n\mid\eta]=p_{jn}(\eta),\quad \deg p_{jn}=n
       \quad(j=1,2,\ n\ge0),\qquad
 \EE[Y_3\mid\eta]=q(\eta)
\]
with $q$ affine of nonzero slope. Given a known calibration
$\Psi(\Law(Y_2\mid\eta))=\eta$, the three conditional outcome laws and
the law of $\eta$ in Proposition~2.1 of \citet{AB2016} are identified.
\end{proposition}

\begin{proof}
For every $m$ the matrix $(\EE[Y_2^iY_1^j])_{0\le i,j\le m}$ is the
cross Gram matrix of two bases of the polynomials of degree at most $m$
in $L^2(P_\eta)$. It is nonsingular by infinite support.
Starting from $b_0=1$, solve for a polynomial $b_{n+1}$ of degree
at most $n+1$ by
\[
 \EE[Y_2^i b_{n+1}(Y_1)]=\EE[Y_2^iY_3 b_n(Y_1)]
                    \qquad (0\le i\le n+1).
\]
By conditional independence, the polynomial
$\EE[b_{n+1}(Y_1)\mid\eta]-q(\eta)\EE[b_n(Y_1)\mid\eta]$
has degree at most $n+1$ and is orthogonal to the whole space of
such polynomials. Thus $\EE[b_n(Y_1)\mid\eta]=q(\eta)^n$ for all $n$.

For any event $A$ of $Y_2$, the moments
$\EE[\ind_A b_n(Y_1)]$ give the moments of the submeasure of
$\Law(q(\eta))$ cut out by $A$. The marginal is determinate by affine
invariance. So is each submeasure, since adding the original complementary
submeasure to any alternative would reproduce all marginal moments.
We have recovered $(Y_2,q(\eta))$ in law. As $q$ is one-to-one, applying
$\Psi$ to the conditional law of $Y_2$ given $q(\eta)$ recovers $\eta$
and hence also the $p_{2n}$. For any event $B$ of $(Y_1,Y_3)$ the moments
$\EE[\ind_B Y_2^n]=\EE[\ind_B p_{2n}(\eta)]$ now give all ordinary
moments of the corresponding submeasure of $P_\eta$. The same argument
recovers $(Y_1,Y_3,\eta)$ in law, completing the proof.
\end{proof}

For a valid conditional quantile $a_j(\tau)+b_j(\tau)\eta$, the leading
coefficient of the $n$th conditional moment is
$\int_0^1 b_j(\tau)^n\,d\tau$. Thus the degree conditions amount to
nonvanishing of these integrals for $j=1,2$, with just $n=1$ required
for $j=3$. Here the coefficients have all needed moments, as one sees
by evaluating the quantile at two distinct effect values where all
conditional moments are finite. In Example~2.2 the slope is common across
periods. Under (2.12), the conditional mean is $\tilde x_j^\top\bar\beta+\eta$,
where $\tilde x_j$ excludes the constant. Differencing over time identifies
$\bar\beta$ under the within-group rank condition of Appendix~A, providing
$\Psi$ by subtraction of the second-period offset.

The two exponential tails for $\eta$ in Appendix~D imply moment
determinacy and support unbounded in both directions. For such a path,
two affine quantiles at ranks $\tau<\tau'$ can be ordered almost surely
only if their slopes coincide. Consequently the slope is constant in rank
and equals one in Example~2.2 under (2.12). In the interaction specification
of footnote~6 the slope may depend on the covariate. The proposition applies
path by path with nonzero slopes and a known calibration.

\section{Two samples and a bridge across four densities}\label{app:slices}

\subsection{The two interpretations of a right inverse}\label{app:cch}

In \citet*[Theorem~2.1]{CCH2010} the primary and auxiliary samples each
give the law of a proxy $X$, a discrete covariate $W$ and an outcome $Y$.
The proxy kernel depends on the sample and the latent regressor $U$.
The outcome kernel given $(U,W)$ is common to both samples.
Within a sample $X$ is independent of $(Y,W)$ given $U$.
The authors impose a right inverse in Assumption~A.1 and explain it by
injectivity of an adjoint. The distinction affects the result.

\begin{proposition}\label{app:cchresult}
On the Lebesgue $L^2$ spaces in Appendix~A1 of \citet{CCH2010}, no
continuous proxy admits the everywhere-defined right inverse in
Assumption~A.1(i). If A.1 is read as injectivity of the adjoints in
both samples, there are models satisfying Assumptions~2.1--2.6 and
this reading of A.1 with different common outcome kernels and different
auxiliary latent laws for the same data.
\end{proposition}

\begin{proof}
Fix a primary-sample covariate value $w$. With Lebesgue measure on the
supports, the operator in A.1(i) is
\[
 C:L^2(\mathcal Y)\longrightarrow L^2(\mathcal X),\qquad
 (Ch)(x)=\int f_{X,Y\mid W}(x,y\mid w)h(y)\,dy .
\]
A positive linear map defined on this entire domain is bounded.
Otherwise we could choose $h_n\ge0$ with $\norm{h_n}_2\le 2^{-n}$
and $\norm{Ch_n}_2\ge n$, while $C(\sum_n h_n)$ dominates all $Ch_n$.
A right inverse on all of $L^2(\mathcal X)$ would make $C$ surjective,
so the open mapping theorem would bound $C^*$ below.

Choose $B\subseteq\mathcal X$ of finite positive measure, and put
$r_n(x)=\ind_B(x)\sin(nx)$. Then $\norm{r_n}_2^2\to |B|/2$, whereas
$C^*r_n(y)\to0$ almost everywhere by the Riemann--Lebesgue lemma
applied in $x$. Indeed the adjoint acts by the transposed kernel, and
$C^*\ind_B\in L^2(\mathcal Y)$ both certifies integrability on $B$ for
almost every $y$ and dominates $|C^*r_n|$. Dominated convergence gives
$\norm{C^*r_n}_2\to0$, a contradiction. This argument needs only the
primary operator. On compact supports with bounded observed density,
compactness of the Hilbert--Schmidt operator already suffices.

For the second assertion use the two models $s=1,2$ of
Theorem~\ref{thm:counter}, with $\norm{G_s-1}_\infty\le 1/16$.
In each sample choose $W=1,2$ with equal probabilities. Both proxy
densities are $F_s(x,t)$ at $U=\delta t$. In either sample take the
outcome densities, relative to $\mu$, to be
\[
 g_{1,s}(y\mid t)=G_s(y,t),\qquad
 g_{2,s}(y\mid t)=\tfrac12\{G_s(y,t)+H(y)\},\qquad H(y)=1+y/2 .
\]
Write $\bar q=\int q_s\,d\mu$, common to the models. The conditional
densities of $T$ relative to $\mu$ are
\[
\begin{array}{c|cc}
                  & W=1 & W=2 \\ \hline
 \text{primary}   & 1 & 1 \\
 \text{auxiliary} & 1 & q_s/\bar q .
\end{array}
\]
Generate the proxy and outcome independently given $(T,W)$.
All four conditional densities of $(X,Y)$ agree between models by
\eqref{eq:subdens} and its marginal in $X$.

The joint densities are positive, bounded and continuous in the
continuous variables, and the proxy has the required independence
(2.1--2.2). At each $t$ the common outcome law varies across columns
by the uniform bound on $G_s-1$ (2.3). The auxiliary proxy operator is
injective on bounded inputs (2.4(i)) and calibrated by the mean (2.6).
The likelihood ratio in (1) of \citet{CCH2010} is $q_s/\bar q$ or its
reciprocal, bounded and strictly monotone (2.5).

For 2.4(ii) under the adjoint reading, passing from $g_{1,s}$ to
$g_{2,s}$ postcomposes the latent-to-outcome density map with
\[
 l\longmapsto \tfrac12\left(l+H\int l\,d\mu\right).
\]
Its bounded inverse on $L^2(\mu)$ sends $l$ to $2l-H\int l\,d\mu$.
Each observed operator is the product of the proxy density map, a
strictly positive boundedly invertible weight, and the transpose of the
outcome density map. Each factor and its adjoint are injective.
The constant changes from normalized length to Lebesgue measure preserve
these properties. Thus the operators have dense range. Appendix~A1
prints the auxiliary domain as $L^p(\mathcal Y)$ without specifying
$p$. In the compact example, even restricting the input to bounded
functions gives dense range in $L^2$, by approximation in $L^2$.
The obstruction to a full right inverse used only the primary map.

The auxiliary latent laws in column 2 differ. If the common outcome
kernels agreed across models, the column-2 outcome marginal in the
auxiliary sample and injectivity of that outcome density map would
force equality of these latent laws. Hence the structural outcome kernel
also changes.
\end{proof}

\subsection{Recovery from four slices}

For use here and in the dynamic model, suppose we observe slices of a
density of the form
\begin{equation}\label{app:form}
 C_{ij}(x,y)=\int f_i(x\mid u)d_{ij}(u)g_j(y\mid u)\,du .
\end{equation}
The two kernels are normalized conditional densities, and $d_{ij}$
are positive integrable weights on a common latent support.
The displayed differentials denote fixed reference measures.
A slice acts on a bounded function of $y$ by integration in $y$.
For continuous indices assume the selected slices are determined
by the observable law, for instance by continuity on the interior
of the support. We require the factorization at all slices used,
including those with a selected index held fixed. Conclusions for
varying indices are up to null sets.

Write
\[
 (A_i l)(x)=\int f_i(x\mid u)l(u)\,du,\qquad
 (G_j h)(u)=\int h(y)g_j(y\mid u)\,dy.
\]
Assume each $A_i$ is injective on $L^1$ and one row $i_0$ has a known
calibration $\Psi(f_{i_0}(\cdot\mid u))=u$. Fix a column $j_0$.
Suppose that for a countable set of index pairs the functions
\begin{equation}\label{app:ratios}
 k_{ij}(u)=\frac{d_{ij}(u)d_{i_0j_0}(u)}
                  {d_{ij_0}(u)d_{i_0j}(u)}
\end{equation}
are each bounded and jointly separate latent points on a set of full
measure. Use the same anchors, calibration and selected index pairs
throughout the candidate class.

\begin{proposition}[Four slices]\label{app:four}
For every finite sequence of the selected pairs assume one can start
at $h=1$ and solve successively for bounded $c,h'$ in
\begin{equation}\label{app:bridges}
 C_{i_0 j}c=C_{i_0 j_0}h,\qquad
 C_{i j_0}h'=C_{ij}c ,
\end{equation}
using $h'$ for the next $h$. Then the slices determine all the kernels
$f_i,g_j$ and weights $d_{ij}$ in \eqref{app:form}.
If the weights are bounded, injectivity of $A_i$ on bounded integrable
inputs suffices.
\end{proposition}

\begin{proof}
Cancel $A_{i_0}$ and $A_i$ in turn. This gives
\[
 d_{i_0j}G_jc=d_{i_0j_0}G_{j_0}h,\qquad
 G_{j_0}h'=k_{ij}G_{j_0}h .
\]
Consequently $G_{j_0}$ of the final solution is the prescribed monomial
in $k=(k_{ij})$, since $G_{j_0}1=1$. Applying $C_{\ell j_0}$ to that
solution and integrating over any event in $x$ yields the corresponding
moment of $k$ for the row measure
$f_\ell(x\mid u)d_{\ell j_0}(u)\,dx\,du$ restricted to the event.
The empty sequence gives its mass. Every finite set of coordinates of
$k$ has bounded support, so polynomial approximation determines the joint
measure of $(x,k)$ in each row. Countably many coordinates suffice by
uniqueness on cylinder sets.

Since $k$ is a Borel injection on a full-measure set, conditioning on
$k$ there is equivalent to conditioning on $u$. Calibration of the
conditional law in row $i_0$ therefore gives $u$ as a function of $k$.
All rows have equivalent $k$ marginals by positivity of the weights.
The same function recovers $u$ in every row, identifying $f_\ell$ and
$d_{\ell j_0}$ by disintegration. Finally, $C_{\ell j}1=A_\ell d_{\ell j}$
identifies each remaining weight, and testing $C_{\ell j}$ on a
countable determining class identifies $d_{\ell j}G_j h$ and hence $g_j$.
All cancellations use integrable inputs, bounded when the weights are.
\end{proof}

In the two-sample problem take samples as rows, covariate values as
columns, and $d_{ij}$ as the conditional latent densities. Calibrate
the auxiliary row. For a fixed base column, ratios for any other pair
of columns are quotients of the corresponding base-column ratios.
With bounded base-column ratios separating the latent points, both
proxy maps injective and \eqref{app:bridges} solvable as specified,
Proposition~\ref{app:four} recovers all five families of densities in
Theorem~2.1 of \citet{CCH2010}.

\section{Dynamic models with a continuous hidden state}\label{app:dynamic}

Write $U_n=X_n^*$ for the hidden state of \citet{HuShum2012}, $W_n$
for the observations and $V_n$ for a known scalar function of $W_n$.
Their identification argument has two steps. Lemma~3 seeks the law of
$V_{n+1}$ given $(W_n,U_n)$ from four periods. Lemma~2 uses such laws
to recover the transition of $(W_n,U_n)$. The next result separates
the two steps.

\begin{theorem}[Equality of the entire observed process]\label{app:all}
There are two strictly stationary models satisfying Assumptions~1--5
of \citet{HuShum2012} with scalar continuous $U_n$ and continuous
$W_n=(V_n,A_n)$. All finite-dimensional laws of the observed process
agree. Each of the following quantities differs on a set of positive measure.
\begin{enumerate}[label=(\roman*)]
\item $\Law(V_{n+1}\mid W_n,U_n)$, the target of Lemma~3,
\item $\Law(W_{n+1},U_{n+1}\mid W_n,U_n)$, the target of Theorem~1
and Corollary~2,
\item $\Law(W_n,U_n)$, the target of Corollaries~1 and~3.
\end{enumerate}
A second pair of models satisfies the same assumptions and agrees on
the observed process, (i) and (iii), while differing in (ii).
\end{theorem}

\begin{proof}
The state lies in three disjoint intervals. At each fixed coordinate
within an interval, the posterior probabilities of the three intervals
lie in a common two-dimensional space as the observed history varies.
We first change both those probabilities and the dynamics so that their observable
mixtures stay fixed. We then exploit the remaining direction in three
dimensions to vary the transition alone.

\paragraph{Coordinates and kernels.}
Use $v=\tanh V$, $a=\tanh A$ with reference law $\mu$ in each coordinate,
corresponding to density $\rho(x)=\tfrac12\operatorname{sech}^2 x$ on
the real line. Write
\[
 \beta=\tfrac14,\quad \kappa=\tfrac1{16},\quad
 \sigma=\beta\kappa/15,\quad
 u=\sigma\xi,\qquad \xi=t+3c,\quad t\in I,\quad c\in\{-1,0,1\}.
\]
The scalar $u$ determines both $t$ and $c$. For $t$ use reference
probability $\nu(dt)=\tfrac34(1-t^2)\,dt$. Let $Q_m$ be its degree-$m$
orthogonal polynomials with positive leading coefficient and uniform
norm one, so $Q_0=1$, $Q_1(t)=t$ and $\int t^2\,d\nu=1/5$.
Keep $P_m$ for the Legendre polynomials of $\mu$. Define
\begin{align*}
 p(v\mid t)&=1+\beta vt+\sum_{m\ge2} b_m P_m(v)Q_m(t),\\
 H_c(s\mid t)&=1+\kappa\xi s+\sum_{m\ge2} d_m \xi^m Q_m(s).
\end{align*}
Take $b_m,d_m>0$ with $\sum_{m\ge2} b_m<1/4$ and
$\sum_{m\ge2}4^m d_m<1/4$. A further bound on $d_m$ will be given
below. These are strictly positive continuous densities relative to
$\mu(dv)$ and $\nu(ds)$.

Index rows and columns by $-1,0,1$ in that order. Regard $H$ and $r$
as column vectors, and the interval probabilities $\pi$ as a row.
With $\gamma=1/8$ and $\epsilon=1/4$, set
\[
 \pi=(1/3,1/3,1/3),\qquad r_c(t)=c+\gamma(3c^2-2)t .
\]
For the second model put
\[
 M=\begin{pmatrix}1&0&0\\ 1/8&3/4&1/8\\ 0&0&1\end{pmatrix},
 \qquad \widetilde H=MH,\qquad
 \widetilde\pi=(5/18,4/9,5/18),
\]
\[
 \widetilde r(t)=
 \big(-6/5+8\gamma t/5,\,-2\gamma t,\,6/5+8\gamma t/5\big)^\top .
\]
Each model's $r_c(t)$ separates all three intervals and is one-to-one
within each, with absolute value below $3/2$. Direct multiplication gives
\begin{equation}\label{app:mix}
 \pi r=\widetilde\pi\widetilde r=0,\qquad
 \widetilde\pi M=\pi,\qquad
 \widetilde\pi\operatorname{diag}(\widetilde r)M
       =\pi\operatorname{diag}(r).
\end{equation}

\paragraph{Transition and normalization.}
From $(t,c,v,a)$ draw $(s,j,v',a')$ by
\begin{equation}\label{app:transition}
 H_c(s\mid t)\,\nu(ds)\,\pi_j\,p(v'\mid s)\,\mu(dv')\,
               [1+\epsilon aa'r_j(s)]\,\mu(da') .
\end{equation}
Use the tilded parameters in the second model. The bracket is strictly
positive and integrates to one in $a'$. Given the next state and the
current observations, the next observations are independent of the
current state. This verifies limited feedback along with the first-order
Markov property in Assumption~1. The transition is time invariant
(Assumption~5). Integrating first against $p$ and then against $H$ gives
\[
 \EE[\tanh V_{n+1}\mid W_n,U_n=u]
       =(\beta/3)(\kappa/5)\xi=u .
\]
The stochastic matrix $M$ fixes the column $(-1,0,1)^\top$ and hence
also $(t+3c)_c$. The same known functional therefore fixes the labels
in both models, as required in Assumption~4.

For Assumption~3, take second coordinates $a,a'$ at time $n$ and
$b,b'$ at time $n-1$, all in transformed coordinates. In (11) of
\citet{HuShum2012}, the $p$ terms and Jacobians cancel, leaving
\[
 \frac{(1+abx)(1+a'b'x)}{(1+a'bx)(1+ab'x)},\qquad
 x=\epsilon r_c(t).
\]
The individual factors are uniformly bounded above and away from zero.
The numerator of the derivative in $x$, over the squared denominator,
is $(a-a')(b-b')(1-aa'bb'x^2)$. Thus distinct $a,a'$ and distinct
$b,b'$ give strict monotonicity in $x$, separating every pair of states.
These choices are possible in every neighborhood. The injectivity
required on those neighborhoods will hold everywhere.

\paragraph{Stationarity and equality of all observation laws.}
For $|z|\le\epsilon$ put
\[
 B_z(s\mid t)=\sum_c\pi_c(1+z r_c(t))H_c(s\mid t).
\]
By \eqref{app:mix}, these probability kernels coincide in both models.
Choose an invariant law $\lambda\,d\nu$ for $B_0$. Such a law exists
by compactness and continuity, taking a weak limit of Ces\`aro averages
of the iterated laws. Invariance and the positive continuous kernel give
a continuous density $\lambda$ bounded above and away from zero.
Start the first model with law
\begin{equation}\label{app:start}
 \lambda(t)\,\nu(dt)\,\pi_c\,p(v\mid t)\,\mu(dv)\,\mu(da)
\end{equation}
and the second with $\widetilde\pi$ in place of $\pi$.
This law is invariant. Integrating out the old $a$ removes the tilt in
\eqref{app:transition}, and averaging over the old $c$ gives $B_0$.
The full finite-window densities in the original Euclidean coordinates
are bounded and continuous. The factor $1-t^2$ from $\nu$ makes the
latent density vanish at interval endpoints, allowing extension by zero.

Write $(t_n,c_n)$ for the coordinates of $U_n$. Given $t_1,\ldots,t_n$
and the observations through time $n$, the probabilities of $c_n$ are
\begin{equation}\label{app:post}
           \pi_c(1+\epsilon a_{n-1}a_n r_c(t_n))
\end{equation}
after the first date, and $\pi_c$ at the first date. Indeed these are
the only factors involving the new interval in \eqref{app:transition},
and their sum is one. The same probabilities apply given just $t_n$
and the observations through $n$. After summing out the interval indices,
$t_1$ has law $\lambda\,d\nu$, each observation has kernel
$p(v_n\mid t_n)\,\mu(dv_n)\,\mu(da_n)$ given $t_n$ and the past, and
$t_{n+1}$ has kernel $B_{\epsilon a_{n-1}a_n}$ given $t_1,\ldots,t_n$ and the
observations through $n$, with $B_0$ at the first step.
All ingredients are common to the two models. This proves equality
for every finite observation window.

The stationary interval probabilities are different. On the middle
interval the matrix $M$ increases the coefficient of $d_2 Q_2(s)$ in
$H$ by $9/4$, since it replaces $t^2$ by
$[(t-3)^2+6t^2+(t+3)^2]/8$. Integration against $p$ transfers this
change to the $P_2(v')$ coefficient, with multiplier
$b_2\int Q_2^2\,d\nu>0$. Both the next observation kernel and the full
transition therefore change.

\paragraph{The three injectivities.}
Let $\mathcal P$ send a test $h(v)$ to $\int p(v\mid t)h(v)\,d\mu(v)$,
and write $\mathcal P^*$ for integration in the reverse direction
against $\nu$. Both are injective on $L^1$ by orthogonality, nonzero
coefficients and polynomial density. For the test operator of $B_z$
we need a single choice of coefficients giving injectivity for every $z$.

Put $d_0=1$, $d_1=\kappa$ and
\[
 q_{m,z}(t)=\tfrac13\sum_{c=-1}^1(1+z r_c(t))(t+3c)^m .
\]
The operator then acts by
\[
 (\mathcal B_z h)(t)
  =\int B_z(s\mid t)h(s)\,d\nu(s)
  =\sum_{m\ge0} d_m q_{m,z}(t)\int Q_m h\,d\nu .
\]
Each $q_{m,z}$ is monic of degree $m$. In the terms of degrees $m+1$
and $m$, all corrections cancel by
$\sum c=\sum(3c^2-2)=\sum c(3c^2-2)=0$.
Also $\norm{q_{m,z}}_\infty\le4^m$ by positivity of the weights.
By continuity of the finite triangular changes of basis for
$|z|\le\epsilon$, there are nondecreasing constants $D_n\ge1$ with
\[
 \max_{m\le n}|e_m|
 \le D_n\left\|\sum_{m=0}^n e_m q_{m,z}\right\|_\infty .
\]
Require $4^m d_m\le 2^{-m-4}/D_{m-1}$ for $m\ge2$.
If $\mathcal B_z h=0$ for $h\in L^1(\nu)$, the corresponding continuous
series vanishes everywhere. For $n\ge1$,
\[
 \max_{m\le n}\left|d_m\int Q_m h\,d\nu\right|
 \le D_n\norm{h}_1\sum_{m>n}4^m d_m
 \le \norm{h}_1\sum_{m>n}2^{-m-4}.
\]
Sending $n$ to infinity gives every moment zero and proves injectivity.

For Assumption~2(ii), the density map from $U_n$ to $V_{n+1}$ at
fixed $W_n$ mixes first through $H$ and then through $p$.
The latter map is injective. If the mixture through $H$ vanishes,
extracting its $Q_m$ coefficients shows that the input signed measure
integrates every $\xi^m$ to zero. Polynomial density on the compact
union of intervals forces this measure to vanish. In the second model
mixing first applies $M^\top$ to the three input densities in $t$,
an invertible change since the Jacobians on all intervals are the same.

For 2(i) and (iii), label four consecutive dates $1,2,3,4$. Let $D_i'$
multiply by $p(v_i\mid t)$ and $D_\lambda$ by $\lambda$.
The joint density operators from tests of $V_4$ to densities in $V_1$
at fixed $w_2,w_3$, and from tests of $V_3$ to densities in $V_1$ at
fixed $w_2$, respectively, are in transformed coordinates
\[
 \mathcal P^*D_\lambda \mathcal B_0 D_2'\mathcal B_0 D_3'
             \mathcal B_{\epsilon a_2a_3}\mathcal P,\qquad
 \mathcal P^*D_\lambda \mathcal B_0 D_2'\mathcal B_0\mathcal P .
\]
Indeed the first transition is $B_0$, and integrating over $a_1$
averages $B_{\epsilon a_1a_2}$ to $B_0$. Each factor is injective.
These verifications apply to every fixed observation value.
An input in any Lebesgue $L^p$ on the observation line, $1\le p\le
\infty$, belongs after substitution to $L^1(\mu)$ since $\rho$ is
bounded and integrable. The output density gains a strictly positive
factor $\rho$, and the fixed coordinates contribute positive constants.
On the compact state support every Lebesgue $L^p$ input is integrable.
This establishes the required operator statements on the original spaces.

\paragraph{A change in the transition alone.}
Work now in the first model. For each $t$ let $e(t,\cdot)$ be the cross
product of $\pi$ and $\pi\operatorname{diag}(r(t))$, viewed as vectors
in $\R^3$. It is bounded, continuous and nonzero at every $t$.
In \eqref{app:transition} replace $H_c(s\mid t)$ by
\begin{equation}\label{app:perturb}
           H_c(s\mid t)+\theta e(t,c)e(s,j)
\end{equation}
for sufficiently small $\theta\ne0$. This is positive. On summing over
$j$ with weight $\pi_j[1+\epsilon aa'r_j(s)]$, the new term vanishes.
Thus the transition is normalized and even the full next observation
kernel given the current state and observations stays fixed.
The conditional observation law given the new state and old observations
is unchanged, preserving limited feedback and Assumption~3.

Averaging over $c$ in \eqref{app:start} kills the perturbation, so the
same starting law is stationary. Moreover \eqref{app:post} annihilates
$e(t_n,\cdot)$ for every observed history. By induction, at each date
the two models give the same joint law of the current state and the
observations to date. Indeed, under that common law the perturbation
averages to zero conditional on the history and $t_n$, giving the same
prediction for the next state and observations. All three injectivities
and the calibration therefore persist. The perturbation is nonzero on
a positive-measure set, proving the last assertion.
\end{proof}

\subsection{Recovering the transition}\label{app:dynamicrepair}

The two inverse operations in (35) and (44) of \citet{HuShum2012}
require separate controls. For example, fix $W_{n-1}=j$. Write $J$
for the density operator from tests of $V_{n-2}$ to densities in
$U_{n-1}$ at $j$, and $F$ for the forward density operator with kernel
$f_{V_n\mid W_{n-1},U_{n-1}}$. Assumption~2(iii) tests injectivity of
the reverse integral operator of $FJ$. In Hilbert space notation this
is injectivity of $J^*F^*$. The unobserved part of the transition
in \eqref{app:perturb} lies in a direction annihilated by $J^*$.
In particular the function $e$ in that construction has zero conditional
expectation even given the entire observed history up to its date.
Equation (35) applies an inverse of $FJ$ to outputs of $F$.
In our example, on Lebesgue $L^2$ spaces, $e\ne0$ lies in
$(\ran J)^\perp$, so $Fe\notin\ran(FJ)$ by injectivity of $F$.
The supplemental material, Section~2, (8)--(10), invokes HS Lemma~1
for right cancellation. On these spaces injectivity of $J^*F^*$
gives density of $\ran(FJ)$ even though the preimage needed in (35)
is missing. Equation (44) also composes quotients of density operators
before using a spectral decomposition.

Here are sufficient conditions retaining the original window lengths.
Take Assumption~1 and apply Proposition~\ref{app:four} with
\[
 i=w_n,\quad j=w_{n-1},\quad x=v_{n+1},\quad
 y=v_{n-2},\quad u=u_n .
\]
In particular take
\[
 \begin{aligned}
 f_i(x\mid u)&=f_{V_{n+1}\mid W_n,U_n}(x\mid i,u),\\
 g_j(y\mid u)&=f_{V_{n-2}\mid W_{n-1},U_n}(y\mid j,u),\\
 d_{ij}(u)&=f_{W_n,W_{n-1},U_n}(i,j,u).
 \end{aligned}
\]
The Markov property gives the first kernel. Limited feedback and the
Markov property allow us to omit $W_n$ from the conditioning variables
of the second. Thus \eqref{app:form} holds, as in (7) and Lemma~1 of
\citet{HuShum2012}. The $k_{ij}$ are precisely cross ratios of the type
in their (11), since $f_{W_{n-1},U_n}$ cancels.
In addition to the four-slice hypotheses with $L^1$ injectivity,
require that for every bounded $h$,
\begin{equation}\label{app:past}
 \EE[h(U_{n-1},W_{n-1})\mid W_{n-1},V_{n-2}]=0
 \quad\Longrightarrow\quad h(U_{n-1},W_{n-1})=0\quad\text{a.s.}
\end{equation}

\begin{proposition}\label{app:dynpositive}
Under these conditions the four dates $n-2,\ldots,n+1$ identify
$f_{V_{n+1}\mid W_n,U_n}$.
If the four-slice hypotheses also hold one date earlier, five dates
$n-3,\ldots,n+1$ identify the transition out of date $n-1$ and the
law of $(W_{n-1},U_{n-1})$. For time-invariant transitions with the
same choice of $V$ and common supports with positive densities, the
four dates suffice and also identify the law of $(W_{n-2},U_{n-2})$.
\end{proposition}

\begin{proof}
Proposition~\ref{app:four} gives the first claim and the joint law of
$(W_n,U_n,W_{n-1},V_{n-2})$. The preceding window or time invariance
gives $f_{V_n\mid W_{n-1},U_{n-1}}$. Its forward injectivity uniquely
recovers the joint density of $(U_{n-1},W_{n-1},V_{n-2})$ from that of
$(V_n,W_{n-1},V_{n-2})$, by mixing at fixed $(W_{n-1},V_{n-2})$.
For an event $E$ of $(W_n,U_n)$, write
$h_E=\PP(E\mid U_{n-1},W_{n-1})$. By the Markov property,
\[
 \EE[h_E\mid W_{n-1},V_{n-2}]=\PP(E\mid W_{n-1},V_{n-2}).
\]
The conditional expectation operator on the left and the right side
are now known. Condition~\eqref{app:past} identifies $h_E$.
A countable determining class gives the transition.
Under time invariance one further mixture inversion, from
$(V_{n-1},W_{n-2})$, gives the initial joint law at $n-2$.
\end{proof}

\begin{example}[A continuous stationary model satisfying both conditions]
Use the same $\mu,\nu,P_m,Q_m$ as in Theorem~\ref{app:all}.
Let $S_n$ be a reversible chain stationary under $\nu$, with transition
density relative to $\nu$ given by
\[
 R(s,t)=1+\sum_{m\ge1}r_mQ_m(s)Q_m(t).
\]
Use transformed observations $(v_n,a_n,d_n)=(\tanh V_n,\tanh A_n,\tanh D_n)$
for $W_n=(V_n,A_n,D_n)$. Given $S_n=t$ and the past with $a_{n-1}=b$,
give them the density relative to $\mu^{\otimes 3}$
\[
 p_d(v\mid t)(1+\epsilon bat),\qquad
 p_d(v\mid t)=1+d^2\sum_{m\ge1}\beta_m P_m(v)Q_m(t).
\]
Take positive $r_m,\beta_m$ with each sum less than $1/2$ and
$0<\epsilon<1/2$. The state evolves autonomously. Start with $a_1$
uniform independent of the state path and all $(v_n,d_n)$.
The transitions in $a$ preserve uniform probability for each state path.
Thus every $a_n$ is marginally uniform conditional on the path and the
$(v_n,d_n)$, and the model is strictly stationary.

Use $R$ also as a test operator, and let $\bar P$ integrate tests of
$v$ against the kernel averaged in $d$. Put $K=R\bar P$.
Each of $R,\bar P$ and their transposes is injective on $L^1$ and
maps polynomials of degree at most $m$ bijectively onto that space for
each $m$, by the orthogonal expansions. The future test map is $K$,
independent of $i$, giving the calibration
$U_n=\EE[\tanh V_{n+1}\mid W_n,S_n]=r_1\beta_1 S_n/45$.
Here the factor $1/45$ is the product of the second moments of $v,d,t$.
As above the first-order Markov and limited feedback assumptions hold.

Work in the transformed observation coordinates and take $\nu$ as
reference measure in the state coordinate $t$. For
$j=(v_-,b,d_-)$ put $m_j(t)=p_{d_-}(v_-\mid t)$.
Reversibility and conditional uniformity of $b$ give
\[
 G_j h=\frac{R[m_j Kh]}{R m_j},\qquad
 d_{ij}(t)=p_d(v\mid t)(1+\epsilon bat)(R m_j)(t),
 \qquad i=(v,a,d).
\]
Indeed $S_{n-1}$ given $S_n=t,j$ has density proportional to
$R(t,\cdot)m_j$, and the past test at $S_{n-1}$ has expectation $Kh$.
All multipliers are bounded above and away from zero. Thus $G_j$
and its transpose are injective. The operators in Assumption~2(i)
and (iii) act respectively as $G_j^*d_{ij}K$ and $K^*m_jK$, with
densities in the middle acting by multiplication. Condition~\eqref{app:past}
uses injectivity of $K^*m_j$. Assumption~2(ii) follows from injectivity
of $K^*$, as an integrable state density can equally be expressed relative
to $\nu$. The original observation coordinates are handled as in
Theorem~\ref{app:all}. The cross-ratio calculation there with $x=\epsilon t$
also verifies Assumption~3.

Choose two columns with $d_-=0$ and second coordinates $0,b\ne0$,
and two rows with second coordinates $0,a\ne0$ and the other coordinates
unchanged. The zero second coordinates give the anchors. These slices
are determined by continuity, and $m_j=1$ on the selected columns.
Their $G_j$ coincide with $R^2\bar P$. The ratio is
$1+\epsilon abt$, which separates states. Starting with a polynomial
$h$, take $c=h$ in \eqref{app:bridges} and solve
$G_{j_0}h'=(1+\epsilon abt)G_{j_0}h$ in polynomials. Bijectivity at
each degree gives bounded solutions for every iteration.
\end{example}

\section{Independent additive disturbances}\label{app:deconv}

The last two applications have an additional way of learning a latent
signal. An independent additive disturbance introduces a common factor
in Fourier transforms. An auxiliary observation may suffice to determine
that factor, including when its distribution is unknown. We adapt the
complex-zero argument of \citet*[Theorem~1 and its proof in the preprint
version]{GLL2022}. Since the auxiliary variable is observed, bounded
tests of it replace analytic continuation in its coordinates.

\begin{lemma}[Deconvolution with an auxiliary observation]\label{app:fourier}
Let $Y=S+\eta$ with $S\in\R^k$, and suppose $\eta$ is independent
of $(S,D)$. Assume $S$ is bounded, or more generally that for each
$v\in\R^k$ there are $C_v<\infty$ and $\rho_v<2$ with
\[
 \EE\exp(r|v^\top S|)\le C_v\exp(C_v r^{\rho_v})\qquad(r\ge1).
\]
Suppose also that
\begin{equation}\label{app:nonzero}
 \EE[\exp(izv^\top S)\mid D]\ \text{is not identically zero}
          \qquad(v\in\R^k,\ z\in\mathbb C).
\end{equation}
Then $\Law(Y,D)$ determines $\Law(S,D)$ and $\Law(\eta)$ up to
opposite translations of $S$ and $\eta$.
\end{lemma}

\begin{proof}
Fix $v$ and write $F_b(z)=\EE[b(D)e^{izv^\top S}]$ for bounded
measurable $b$. These functions are entire of order less than two by
the moment bound. Use tildes for a second representation. On a real
neighborhood of zero the error characteristic functions are nonzero.
Comparing the observable transforms for $b$ and $1$ and then using
analytic continuation gives
\begin{equation}\label{app:cross}
 F_b\widetilde F_1=\widetilde F_b F_1
                      \qquad\text{on }\mathbb C .
\end{equation}
At a zero $z_0$ of $F_1$, condition~\eqref{app:nonzero} gives a $b$
with $F_b(z_0)\ne0$. Thus $\widetilde F_1$ has a zero there of at
least the same multiplicity. Interchanging models gives identical
zeros including multiplicity. Hadamard factorization for order less
than two gives $\widetilde F_1/F_1=e^{az}$, since the factors for
the zeros cancel, the remaining polynomial in the exponent has
degree at most one, and both functions equal one at zero.
Differentiation there gives $a=iv^\top(\EE\widetilde S-\EE S)$.
Equation~\eqref{app:cross} gives the same multiplier for every $F_b$.

Varying $v$ identifies the joint distribution with $D$ up to the
single vector shift $\EE\widetilde S-\EE S$. Division on real lines
recovers the oppositely shifted error characteristic function except
at isolated zeros of $F_1$, where continuity completes the argument.
\end{proof}

\subsection{Monotone regression with a mismeasured regressor}\label{app:hss}

\begin{corollary}\label{app:monotone}
The identification conclusion of \citet*[Theorem~2.1]{HSS2022} holds
when the density operators and the calibration functional are
interpreted on almost-everywhere equivalence classes of densities.
One may omit Assumption~2.2(iii) and the second injectivity in
Assumption~2.3(ii).
\end{corollary}

\begin{proof}
Write $U=X^*$, $S=m_0(U)$ and $D=X$ in Lemma~\ref{app:fourier}.
Independence of $\eta$ and $U$ in 2.2(i) and $X\perp Y\mid U$ in
2.3(i) imply $\eta\perp (U,X)$, since $\eta=Y-m_0(U)$.
The signal is bounded by 2.4. If \eqref{app:nonzero} failed, the
operator $L_{X\mid U}$ would annihilate
\[
                 u\longmapsto f_U(u)e^{izv m_0(u)} .
\]
This is nonzero and belongs to Lebesgue $L^2$ by boundedness and
integrability of $f_U$ in 2.1. The first injectivity in 2.3(ii),
applied to real and imaginary parts, rules this out.
The zero mean in 2.2(ii) fixes the shift, so the lemma recovers
$(S,X)$ in law and the error distribution. By strict monotonicity
in 2.4, conditioning on $S$ gives the same information as conditioning
on $U$. The known functional in 2.3(iii) gives $U=G(\Law(X\mid S))$.
We have thus recovered $m_0,f_\eta,f_{X\mid U}$ and $f_U$.
\end{proof}

For example, the mean depends only on the law. A normalization using
a pointwise maximizer of a density requires specifying a version,
as when the density has a continuous version with a unique mode.
If the density equation and injectivity are both imposed pointwise in
$x$, the same comparison uses
$F^{[x]}(z)=\int f_{X\mid U}(x\mid u)f_U(u)e^{izv m_0(u)}\,du$
in \eqref{app:cross} in place of $F_b$, keeping $F_1$ as the marginal
transform. The bounded kernel makes these entire for every $x$,
and pointwise injectivity supplies an $x$ with $F^{[x]}(z_0)\ne0$.
The argument follows the deconvolution approach already given on
p.~272 and in Appendix~A of \citet{HSS2022}. In case 4(c) on
pp.~283--284, equality of finite zeros and multiplicities still allows
$e^{az}$, whose reciprocal can have an essential singularity at infinity.
Factorization and centering resolve this step without the spectral
argument of Appendix~B.

\subsection{Berkson error and the support of the design}\label{app:berkson}

In \citet[Theorem~3.1]{Schennach2013} the model is
\[
         U=X+E,\qquad Y=g(U)+\eta,\qquad Z=h(U)+\zeta .
\]
Here $X,E,\eta,\zeta$ are mutually independent and the three errors
have fixed location normalizations (Assumptions~2.1--2.2). Besides
density bounds (3.1), the assumptions require nowhere vanishing
characteristic functions of $E,\zeta$ (3.2), injectivity of $g,h$
(3.3) and continuity of $h$ (3.4). The design support determines
which translations of the input error can be observed.

\begin{proposition}[A bounded design]\label{app:flow}
Under these assumptions two distinct pairs of smooth regression
functions can yield identical conditional densities of $(Y,Z)$ given
$X$ at every design point and the same observable joint density,
even with all three error laws known.
\end{proposition}

\begin{proof}
Let $X$ be uniform on $[-1,1]^2$ and let all six error coordinates
be independent standard Laplace variables, independent of $X$.
They are centered and have characteristic function $(1+\xi^2)^{-1}$
in each coordinate. On $D=(2,3)^2$ the conditional density of $U$ is
\[
 f_{U\mid X}(u\mid x)=\tfrac14 e^{x_1+x_2}w(u),\qquad
 w(u)=e^{-u_1-u_2}.
\]
All design points therefore give proportional densities on $D$.

Take nonconstant $\psi\in C_c^\infty(D)$ and the smooth compactly
supported vector field $V=w^{-1}(\partial_2\psi,-\partial_1\psi)$,
extended by zero. Denote its flow by $T_s$. Since
$\operatorname{div}(wV)=0$, differentiating $w(T_su)\det DT_s(u)$
in $s$ gives zero, so this expression equals $w(u)$.
For small nonzero $s$, the diffeomorphism
$T=T_s$ moves an open set in $D$ and fixes the complement of $D$.
It preserves every law of $U$ given $X=x$ in the design.
Take $g=h=\mathrm{id}$ in one model and $g=h=T$ in the other.
The two signal pairs have identical conditional laws. Adding the same
independent noises gives equality in both (3.1) and (3.2) of the theorem.

For the density bounds, with $H=\mathrm{id}$ or $T$ the joint density
on its product support is proportional to
\[
 \exp\{-\norm{u-x}_1-\norm{y-H(u)}_1-\norm{z-H(u)}_1\}.
\]
Its logarithm is globally Lipschitz there. Fixing any subset of
coordinates, integrate in the others over a box of radius one around
any point, intersected with the support. The volume has a uniform
positive lower bound and the integrand is at least a fixed positive
multiple of its value at the point. This bounds every conditional
density given all remaining coordinates. The normalizing integrals
are finite by first integrating any free $y,z$ coordinates and then
using the decay in $u-x$ and boundedness of $x$. Conditional averaging
gives the bounds with fewer conditioning coordinates and the marginal
bounds. This verifies Assumption~3.1.
\end{proof}

After (A.13) of \citet{Schennach2013}, integration over the design
support uses $\int_{\mathcal X} f_E(u-x)\,dx=1$.
On the box $D$ in the example, this integral is a constant multiple
of $w(u)$. The flow preserves precisely that weighted measure.

\begin{proposition}[A sufficient design and tail condition]\label{app:full}
Retain the assumptions of \citet[Theorem~3.1]{Schennach2013}.
Suppose the support of $X$ is all of $\R^{n_x}$ and, at one common
design point $x_0$, $g(x_0+E)$ satisfies the moment bound of
Lemma~\ref{app:fourier} in each candidate model. In particular bounded
$g$ suffices. The observable conditional law identifies both regressions
and all three error laws.
\end{proposition}

\begin{proof}
The conditional expectation of any bounded observation test is continuous
in $x$ by continuity of translations of $f_E$ in $L^1$, so the joint data
also determine the conditional laws everywhere. At $x_0$ apply
Lemma~\ref{app:fourier} with $S=g(U)$ and auxiliary observation $Z$.
If \eqref{app:nonzero} failed, Fourier transformation in $Z$ and
cancellation of the nonvanishing characteristic function of $\zeta$
would make the pushforward under $h$ of
$e^{izv^\top g(u)}P_{U\mid x_0}(du)$ zero. This contradicts injectivity
of $h$ and measurability of its inverse on its image.
Centering identifies $\eta$ and the joint law of $(S,Z)$ at $x_0$.
Given $S$, the variable $h(U)$ is fixed by injectivity of $g$, so the
centered law of $\zeta$ follows from $Z\mid S$.

At every $x$, deconvolution in $Z$ now gives the joint law of
$(Y,h(U))$ conditional on $x$. For two candidates define
$T=\widetilde h^{-1}\circ h$ where possible, extending measurably
elsewhere. Equality of the instrument signal laws gives
$T(x+E)\stackrel{d}{=}x+\widetilde E$ for every $x$.
For any real vector $\xi$ it follows that
\[
 \int \left(e^{i\xi^\top T(u)}
      -\frac{\varphi_{\widetilde E}(\xi)}{\varphi_E(\xi)}
          e^{i\xi^\top u}\right)f_E(u-x)\,du=0
               \qquad\text{for all }x .
\]
By Wiener's translation theorem, translates of $f_E$ span a dense
subspace of $L^1(\R^{n_x})$ since $\varphi_E$ has no zeros.
The bounded expression in parentheses vanishes almost everywhere.
Taking a countable dense set of frequencies shows $T(u)-u$ is constant
almost everywhere. The errors $E$ and $\widetilde E$ then differ by
this translation, which centering sets to zero. This identifies $h$
and recovers $(Y,U)$ given $x$. Finally $Y\mid U$ determines $g$ by
the normalization of $\eta$.
\end{proof}